\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,booktabs,array,enumitem,xcolor,needspace}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns,calc,positioning,decorations.pathreplacing}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\hypersetup{pdftitle={Metric Facility Location at the Approximation Threshold},pdfauthor={Mohammad Hajiaghayi, Mohammad Mahdian, Vahab Mirrokni},pdfsubject={Approximation algorithms for facility location}}
\makeatletter
\g@addto@macro\normalsize{%
 \@setfontsize\normalsize\@xipt{13.2pt}% 11pt article: 10.95pt type, 13.2pt baseline
 \abovedisplayskip=8pt plus 2pt minus 2pt
 \belowdisplayskip=8pt plus 2pt minus 2pt
 \abovedisplayshortskip=3pt plus 1pt minus 1pt
 \belowdisplayshortskip=5pt plus 2pt minus 1pt
}
\normalsize
\renewcommand\section{\@startsection{section}{1}{\z@}%
 {-2.2ex plus -.7ex minus -.3ex}{.9ex plus .2ex}{\normalfont\large\bfseries}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}%
 {-1.8ex plus -.6ex minus -.2ex}{.7ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\subsubsection{\@startsection{subsubsection}{3}{\z@}%
 {-1.5ex plus -.5ex minus -.2ex}{.5ex plus .2ex}{\normalfont\normalsize\bfseries}}
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}%
 {1.4ex plus .5ex minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\renewcommand\@maketitle{%
 \newpage
 \begingroup
 \centering
 {\LARGE\@title\par}
 \vskip .75em
 {\normalsize\lineskip .4em
  \begin{tabular}[t]{c}\@author\end{tabular}\par}
 \ifx\@date\@empty\else\vskip .5em {\normalsize\@date\par}\fi
 \endgroup
 \par\vskip .8em
}
\makeatother
\renewenvironment{abstract}{%
 \par\addvspace{.5\baselineskip}\normalfont\normalsize
 \begin{list}{}{%
  \setlength{\leftmargin}{.05\textwidth}%
  \setlength{\rightmargin}{\leftmargin}%
  \setlength{\labelwidth}{0pt}\setlength{\labelsep}{0pt}%
  \setlength{\itemindent}{0pt}\setlength{\listparindent}{0pt}%
  \setlength{\topsep}{0pt}\setlength{\partopsep}{0pt}%
  \setlength{\parsep}{0pt}%
 }%
 \item\relax
 {\centering\bfseries\abstractname\par}%
 \nobreak\vspace{.35\baselineskip}\noindent\ignorespaces
}{\par\end{list}\addvspace{.8\baselineskip}}
\newtheoremstyle{compactplain}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\itshape}{}{\bfseries}{.}{.5em}{}
\newtheoremstyle{compactremark}
 {6pt plus 2pt minus 2pt}{6pt plus 2pt minus 2pt}
 {\normalfont}{}{\itshape}{.}{.5em}{}
\theoremstyle{compactplain}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\DeclareMathOperator{\OPT}{OPT}
\DeclareMathOperator{\LP}{LP}
\newcommand{\E}{\mathbb E}
\newcommand{\cost}{\operatorname{cost}}

\newcommand{\ybar}{{\bar y}}
\usepackage[breakable,skins]{tcolorbox}
\newcounter{algorithm}
\makeatletter
\newtcolorbox[use counter*=algorithm]{pseudocode}[1]{
    before upper={\setlength{\parindent}{0pt}\protected@edef\@currentlabel{\p@algorithm\thealgorithm}},
    nameref={#1},
    enhanced,breakable,lines before break=8,
    title={Algorithm \thealgorithm. #1},
    title after break={Algorithm \thealgorithm. #1 (continued)},
    fonttitle=\normalfont\bfseries,fontupper=\normalfont,
    colback=white,colbacktitle=white,coltitle=black,colframe=black,
    boxrule=0pt,leftrule=0pt,rightrule=0pt,toprule=.5pt,bottomrule=.5pt,
    frame hidden,
    overlay={\draw[black,line width=.5pt]
      ([yshift=-.25pt]frame.north west)--([yshift=-.25pt]frame.north east);},
    borderline south={.5pt}{0pt}{black},
    arc=0pt,outer arc=0pt,boxsep=0pt,
    left=0pt,right=0pt,top=4pt,bottom=4pt,
    lefttitle=0pt,righttitle=0pt,toptitle=4pt,bottomtitle=3pt,titlerule=0pt,
    before skip=7pt plus 2pt minus 1pt,after skip=7pt plus 2pt minus 1pt}
\makeatother
\setlist[enumerate]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}
\setlist[itemize]{itemsep=1.5pt plus .5pt minus .5pt,topsep=4pt plus 1pt minus 1pt,parsep=.5pt,partopsep=1pt}

\newenvironment{procedure}[2]{\begin{pseudocode}{#1}\label{#2}}{\end{pseudocode}}
\newcommand{\astar}{\alpha_*}
\newcommand{\pref}{\mathcal{P}}
\newcommand{\wtotal}{W_{\mathrm{grid}}}
\newcommand{\one}{\mathbf{1}}

\crefname{algorithm}{Algorithm}{Algorithms}
\crefname{theorem}{Theorem}{Theorems}
\crefname{lemma}{Lemma}{Lemmas}
\crefname{corollary}{Corollary}{Corollaries}
\crefname{definition}{Definition}{Definitions}
\crefname{figure}{Figure}{Figures}
\crefname{table}{Table}{Tables}
\crefname{section}{Section}{Sections}
\crefname{appendix}{Appendix}{Appendices}
\definecolor{inkblue}{RGB}{29,66,110}
\definecolor{lightblue}{RGB}{209,226,244}
\definecolor{warmgray}{RGB}{221,222,224}
\title{Metric Facility Location at the Approximation Threshold}
\author{Mohammad Hajiaghayi\thanks{Google and University of Maryland, College Park.}
  \and
  Mohammad Mahdian\thanks{Google.}
  \and
  Vahab Mirrokni\thanks{Google.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We give a randomized combinatorial algorithm for metric uncapacitated
facility location that attains the approximation threshold of Guha
and Khuller in quadratic expected time. Let \(m\) be the number of
facilities, \(n\) the number of clients, and \(\alpha_*\) the unique
root of \(\alpha_*=1+2e^{-\alpha_*}\). This equation defines the
threshold, approximately \(1.463\). In \(O(m^2+mn)\) expected time,
the algorithm returns a solution whose expected cost is at most
\(\alpha_*-1/(750\sqrt m)\) times the optimum of the standard linear
program. We count rational arithmetic, distance queries, comparisons,
array accesses and independent fair bits. This improves the \(O(m^2n)\) expected time of the first
version of this paper. The worst-case dependence on \(m+n\) is optimal for
arbitrary metrics given by distance queries with explicit client
assignments. The dependence of the improvement on \(m\) is also tight
for the relaxation.

The algorithm optimizes a relaxation with only a constant number of
distance levels per client. Splitting an assignment between two levels
preserves its mean distance but can make a cheaper reassignment possible.
We show that every such saving is paid for by an improvement in the
rounding analysis. A randomized algorithm for a covering problem with
penalties then gives the required accuracy. We also give a deterministic
combinatorial algorithm with the same approximation guarantee in
\(O((m+n)^{3.372})\) time. Its rounding procedure evaluates all
possible next openings together by matrix multiplication.
\end{abstract}

\section{Introduction}\label{sec:introduction}

How much computation does it take to obtain the best possible
approximation for metric facility location? Two lower bounds suggest a
precise target. Guha and Khuller~\cite{GK98,GK99} identified a barrier
at about \(1.463\) for the approximation factor. In a general metric,
even a fixed constant approximation can require a quadratic number of
distance queries~\cite{Thorup03,BCIS05}. We attain the two bounds
simultaneously, up to a constant in the running time.

In metric uncapacitated facility location we are given \(m\) facilities
with nonnegative opening costs and \(n\) clients in a common metric.
We pay to open a set of facilities and connect each client to a nearest
open facility. The objective is the sum of the opening costs and the
connection distances. Let \(\alpha_*\) denote the positive solution of
\begin{equation}\label{eq:threshold-definition}
                 \alpha_*=1+2e^{-\alpha_*}.
\end{equation}
This equation defines a unique number since its left side increases
from zero to infinity and its right side decreases from three to one.
No deterministic polynomial-time algorithm can achieve a fixed factor strictly below
\(\alpha_*\) under the standard hardness assumption of
Guha and Khuller~\cite{GK99}. Their examples also give an unconditional
obstruction to improving this constant using the standard linear
programming (LP) relaxation.

For a positive integer \(k\), the \(k\)-median problem permits
at most \(k\) open facilities. A recent advance on this problem by OpenAI~\cite{OAI26}, building on
Byrka et al.~\cite{BGH26Clustering,BGH26}, implies, for every fixed positive accuracy \(\varepsilon\), a factor
\(\alpha_*+\varepsilon\) for facility location.
The first version of this paper removed the additive loss and gave a
combinatorial algorithm taking \(O(m^2n)\) expected time. Its faster
variant needs \(O(m^2+mn/\varepsilon^2)\) expected time for a factor
\(\alpha_*+\varepsilon\). The distinction matters even when the desired
improvement is only of order \(1/\sqrt m\). At that accuracy the faster
variant can again spend order \(m\) full passes over the distance table.

\paragraph{Main result.}
Our new algorithm uses \(O(m^2+mn)\) expected time and achieves a
factor of \(\alpha_*-1/(750\sqrt m)\) against the LP in expectation.
It includes finding the fractional solution and returning the client
assignments. If the two sets have comparable sizes, this saves a
factor of order \(m\) over our previous algorithm at the threshold.
The constants in our time bound are large. Our result concerns the
asymptotic cost of attaining the threshold.

\paragraph{The idea.}
The fractional problem has a useful interpretation. A client can
take at most the fractional opening of each facility and needs a
total of one unit. The cheapest way to do so is to take mass in
increasing order of distance. Thus the fractional objective can
distinguish every distance in a client's list, even when almost
all the distances are very close. We reduce the number of relevant
distances to an absolute constant per client. The resulting fractional
objective can underestimate the true cost. Our main observation is
that whenever the client benefits from this freedom, the rounding
algorithm also has room to improve. We measure the two effects in the
same units, so the rounding gain pays for the underestimate. The
remaining optimization problem admits a sparse randomized update
whose expected cost, summed over the entire computation, is linear in
the size of the two distance tables.

\paragraph{The finite gap.}
The improvement of order \(1/\sqrt m\) is the most the LP permits
uniformly over instances with at most \(m\) facilities. We show this
by analyzing finite members of the Guha--Khuller family. Thus the
limiting factor is the supremum of the integrality gaps, and every
finite instance of positive LP value has a strictly smaller gap.

\paragraph{Deterministic rounding.}
A separate improvement concerns how to choose the next facility
deterministically. In each iteration, the previous deterministic
algorithm considered every opening and tested, for each client,
every prefix of its assignments in order of distance. We strengthen
the inequality behind the rounding so that each client needs just
two sets. Both are fixed before considering which facility to open.
Matrix multiplication now computes the conditional costs for all
openings at once. This gives a subquartic deterministic algorithm.
Both the fractional optimization and the rounding still use
randomness in the quadratic algorithm.

\section*{Results and model}
\label{sec:results}
Assume positive integers \(m,n\) and rational input. For an instance
\(I\), write \(\LP(I)\) for the optimum of the standard relaxation in
\eqref{eq:standard-lp} and \(\OPT(I)\) for the integral optimum.
For an open set \(S\), let \(\cost(S)\) include the distances to
nearest open facilities. Let \(\E\) denote expectation over all
random choices. We count rational arithmetic operations, comparisons,
array accesses, distance queries including facility pairs, and
independent fair random bits. These are unit-cost operations. The quadratic
time bound refers to this operation count. Bit complexity depends
also on the encodings of the input numbers. Each output includes an explicit
assignment of each client to a nearest open facility. The final scan
takes \(O(mn)\) time. We call an algorithm \emph{combinatorial} if it
uses a direct procedure to find its fractional solution without
invoking a general LP solver.

For the deterministic time bound let \(\omega\) be the exponent
of square matrix multiplication over the rationals. Fix any constant
\(p>\omega\) and let \(l=\min\{m,n\}\). We may take \(p=2.372\)
by the bound of Alman et al.~\cite{AlmanEtAl25}. Ordinary matrix
multiplication amounts to taking \(p=3\).

\begin{theorem}[The threshold from one LP solution]\label{thm:main-simple}
There is a deterministic polynomial-time algorithm that solves the
standard LP once and returns a solution \(S\) with
\[
                 \cost(S)\le\alpha_*\LP(I)\le\alpha_*\OPT(I).
\]
The first bound uses cost scaling and greedy augmentation after
rounding. The second holds because an integral assignment is feasible
for the relaxation.
\end{theorem}

\begin{theorem}[Combinatorial algorithms]\label{thm:main-upper}
There is a randomized combinatorial algorithm that returns a solution
\(S\) in \(O(m^2+mn)\) expected time with
\begin{equation}\label{eq:target}
 \E[\cost(S)]\le \left(\alpha_*-\frac{1}{750\sqrt m}\right)\LP(I).
\end{equation}
The bound accounts for optimization error and rounding gain together,
as proved in \cref{sec:combine}. A deterministic combinatorial
algorithm satisfies the same cost bound in
\begin{equation}\label{eq:det-time}
                O\bigl(m^2(m+n)l^{p-2}\bigr)
                \ \subseteq\ O\bigl((m+n)^{1+p}\bigr)
\end{equation}
time. The first bound uses the two choices per client in
\cref{sec:matrix}. For the second, both \(m\) and \(l\) are at
most \(m+n\). In particular the deterministic time is
\(O((m+n)^{3.372})\).
\end{theorem}

\Cref{tab:algorithms} summarizes the three algorithms. The two
combinatorial algorithms use the same bound for augmentation.
The randomized algorithm can afford a coarser representation of
the distances because its analysis pays for the resulting error.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lll@{}}
\toprule
Method & Factor relative to the LP & Running time\\
\midrule
Single LP, deterministic & \(\alpha_*\) & Polynomial\\
Distance levels, randomized & \(\alpha_*-1/(750\sqrt m)\) & \(O(m^2+mn)\) expected\\
Two sets, deterministic & \(\alpha_*-1/(750\sqrt m)\) & \(O(m^2(m+n)l^{p-2})\)\\
\bottomrule
\end{tabular}
\caption{The algorithms for \(m\) facilities and \(n\) clients.
The randomized guarantees are in expectation. The second row uses
the fractional objective and augmentation developed in
\cref{sec:round,sec:grid,sec:solver}.}
\label{tab:algorithms}
\end{table}

\begin{theorem}[Finite integrality gap]\label{thm:main-finite-gap}
Let \(G(m)\) be the supremum of \(\OPT(I)/\LP(I)\) over rational
metric instances of positive LP value with at most \(m\) facilities.
For every integer \(m\) from \(64\) onward,
\[
 \alpha_*-\frac{1}{\sqrt m}\le G(m)
       \le\alpha_*-\frac{1}{710\sqrt m}.
\]
The first inequality follows from the finite Guha--Khuller instances
in \cref{sec:matching-lp-lower-bound}. The second follows by rounding
an optimal fractional solution, which avoids optimization error.
Consequently \(\alpha_*-G(m)=\Theta(m^{-1/2})\), by subtracting
the two bounds from the threshold.
\end{theorem}

\begin{corollary}[Distance queries]\label[corollary]{cor:main-quadratic-necessary}
Fix a constant approximation factor \(\rho\) of at least one.
For \(m,n\) each at least two, every randomized algorithm with this
expected factor and explicit assignments needs \(\Omega(mn)\)
expected distance queries in the worst case, even for equal opening
costs. In particular, quadratic dependence on \(m+n\) is necessary
in general.
\end{corollary}

\begin{proof}
We give a direct argument for the assignment requirement. It is
related to the hidden matching used by B\u{a}doiu et al.\
\cite[Theorem~2]{BCIS05} for estimating the cost.
Choose an integer \(R>8\rho n\).
Give each facility a distinct label and each client an independent
uniform label from the same set. Distinct points of the same label
are at distance one, and points of different labels are at an integer
distance \(R\). These distances form a metric
since any path between different labels must change label. With
opening cost one, the optimum is at most \(2n\), by opening the
facilities whose labels occur. A single assignment to an incorrect
label costs at least \(R\). By Markov's inequality the output recovers
the entire label vector with probability at least \(3/4\).

Let \(Q\) denote the expected query count under these random inputs
and the algorithm's coins. If \(Q\) is infinite the conclusion is immediate.
Set \(q=\lfloor4Q\rfloor\) and truncate after \(q\) queries.
This loses at most \(1/4\) in success probability by Markov's
inequality, with zero loss for zero mean. Fix coins for which the
truncated algorithm is correct on at least half the label vectors,
as guaranteed by averaging. We may exclude tapes on which any of the
finitely many inputs fails to terminate, since their union has probability zero.

A query asks whether two labels agree. Answer already implied equalities
without a query. Each remaining affirmative answer merges two distinct
components of the graph of known equalities. At least \(m\) components
remain because the facilities have different labels. Hence at most
\(n\) answers are affirmative. Pad short transcripts with negative
answers. The transcripts are still distinct because each leaf of a
deterministic decision tree ends a complete execution. Each transcript
can recover only one label vector. For \(q\) at least \(n\), we obtain
\[
 \frac{m^n}{2}\le\sum_{r=0}^n \binom qr
        \le (eq/n)^n .
\]
The first inequality counts successful vectors by their possible
positions of affirmative answers, with \(r\) the number of such
answers. For the second, weight the binomial terms by \((n/q)^r\),
which is at least \((n/q)^n\) on the indicated range, and bound
\((1+n/q)^q\) by \(e^n\). Taking \(n\)-th roots gives
\(q\ge mn/(2e)\), using \(2^{1/n}\le2\) since \(n\) is positive.
If \(q\) is smaller than \(n\), the count \(2^q\) of all transcripts
must still be at least \(m^n/2\). Taking logarithms to base two forces
\(m\) to be two and \(q\) to be at least \(n-1\). Either way the
mean is \(\Omega(mn)\), so some input has that expected cost. Taking
equal numbers of facilities and clients gives the last assertion.
\end{proof}

\section*{Our Approach and Techniques}
\addcontentsline{toc}{section}{Our Approach and Techniques}

How accurately must we solve the LP in order to round it? Usually one
bounds the cost of a fractional solution first and then multiplies
that bound by a rounding factor. We get a better answer by studying
\emph{which} fractional solutions are hard to round. A coarser
optimization suffices precisely because the solutions on which it
can lose are easier to round.

\paragraph{The two cost coefficients.}
For each facility \(i\), the LP chooses a fractional opening \(y_i\)
in the unit interval. Each client \(j\) distributes one unit of
assignment over facilities. Its assignment \(x_{ij}\) to \(i\) can
use up to \(y_i\), independently of other clients. Write \(F\) for
the fractional opening cost, \(C_j\) for the mean distance of the
assignment of \(j\), and \(C\) for the sum of these means.
Put \(\beta=1+2/e\). Ignoring small error terms for the moment,
we first open facilities at expected cost at most \(F\) with expected
distance at most \(\beta C_j\) for each client. We then buy more
facilities. For \(0<t\le1\), the basic estimate for this augmentation
has the form
\[
          (1+t)F+\bigl(1+(\beta-1)e^{-t}\bigr)C .
\]
The extra expected opening charge is at most \(tF\). Each client
keeps its old connection when the new openings give it no better
option. Integrating the probability that no new facility lies inside
a ball gives the exponential in the connection coefficient. Both
coefficients equal \(\alpha_*\) at \(t=\alpha_*-1\), by the threshold
equation and the definition of \(\beta\). To get a strict improvement,
we reduce \(t\) slightly and prove a better estimate for the probability
of missing a ball.

\paragraph{Why the initial rounding works.}
The first step opens one facility at a time. Choose its location
proportionally to the remaining opening mass. Then reduce the mass
of nearby facilities. How close is nearby? For each remaining facility,
choose a radius so that its expected decrease exactly compensates for
the chance that it opens. This gives a separate bound for the opening
cost of each facility. It leaves a harder question about connections.
A reduction at one location can hurt many clients, and their most
useful remaining facilities need not be the same.

For the analysis, each client keeps part of its original assignment
and an alternative connection, initially at an artificial distance.
A potential combines the cost of the retained part with the distance
of the alternative. Its coefficients depend on a common parameter
which changes after every opening. A scalar comparison inequality of
OpenAI~\cite{OAI26} supplies the estimate for one opening. In
\cref{sec:one-opening} we derive the required inequality for a
facility-location step, and in \cref{sec:general-comparison-proof}
we give the scalar proof and strengthen it in the initial state.
The strengthening pays for numerical errors in the deterministic
algorithm based on one LP solution.

Two features matter for speed. First, the random choices in the
fast rounding procedure depend only on the openings and distances
between facilities. The retained assignments belong to the proof.
Second, splitting each opening into a constant number of copies lets
us make independent deletion decisions. The resulting variance has
a cost proportional to the sum of squared assignments times their
distances. We retain enough gain in augmentation to pay this cost.
\Cref{sec:quadratic-rounding} shows how to sample deletions without
recomputing all radii after every opening. In the deterministic
variant we use the same potential to choose both the opening and the
deletions by conditional expectations. The key simplification is that
a client can choose which assignments to retain using the average
benefit of each assignment over the proposed openings. Taking the
positive part of this average gives less credit than averaging
positive parts. We show that the smaller credit suffices. This is
why two candidate sets prepared before the opening suffice for
\cref{eq:det-time}.

\paragraph{A gain for every client.}
Consider a ball centered at one client. Let \(\Lambda\) be the
fraction of its assignment in the ball. Independently opening each
facility with probability \(t\) times its opening gives a probability
of missing the ball at most \(e^{-t\Lambda}\). The chord through the
endpoints of this exponential on the unit interval gives the
basic augmentation estimate. There are two ways to improve it.
Individual openings of appreciable size make the product of failure
probabilities strictly smaller than the exponential. For the rest,
let \(L=\lceil\sqrt m\rceil\) and group the facilities whose
opening is below \(1/L\). The group has mass at most \(L\). Draw from it
proportionally to the openings, with a prescribed number of draws
rounded to one of the two nearest integers in a way that preserves
the mean.

To see why this helps, let \(a\) and \(b\) be the portions of
\(\Lambda\) at the larger and smaller openings, respectively.
The first rule gives a gain proportional to \(a/L\). The second
gives one proportional to \(b^2/L\). Their combination controls
the square of the entire assigned mass, since
\[
                    2a+b^2\ge (a+b)^2 .
\]
Subtracting the right side leaves \(a(2-a-2b)\), nonnegative because
the total mass is at most one. As the ball radius ranges from zero to
\(\beta C_j\), the integral of \(\Lambda\) is at least
\((\beta-1)C_j\). Each unit contributes the length above its distance
in this interval, which is at least the interval length minus that
distance. Cauchy--Schwarz now gives a gain of order \(C_j/L\) after
integration. This accounts for the improved constant in the
approximation and the upper bound on the integrality gap.

\paragraph{What can we afford to forget about distances?}
With openings fixed, a client's cheapest assignment takes mass from
facilities in increasing order of distance. Until one unit is reached,
the fraction missing at each radius contributes to the cost. A direct
description has up to \(m\) distinct radii per client. We use a
geometric grid whose smallest scale depends on a local estimate of
the cost of serving the client. The estimate comes from balancing
opening cost against savings for nearby clients, using the facility
radii of Mettu and Plaxton~\cite{MettuPlaxton03}.

Replace the supply at each distance by two portions, one at the grid
point at or just below it and one two levels above that grid point.
Choose their proportions to preserve the mean. Skipping a level makes
the lower portion at least half of the original mass. Consequently
every nonzero coefficient in a constraint measuring supply below a grid
level is bounded away from zero. This one-sided bound will be essential
to the time analysis.

Splitting preserves the cost of a fixed proportional assignment.
Reoptimization can cost less. To track the difference, pair each
withdrawn portion with an incoming portion. A beneficial exchange
can only replace an upper portion by a lower one. If the withdrawn
facility is farther than the mean distance by a substantial amount,
the original distribution is spread out. The exponential then lies
strictly below its chord over a substantial range of radii. If the
withdrawn facility is near the mean, the incoming facility is also
nearby. Its unused opening mass increases the chance that independent
augmentation finds a good connection.

There is one remaining possibility. Near zero, the grid spacing is
controlled by the local cost estimate, which can dwarf the client's
mean distance. Such a client has substantial opening mass in a tiny
ball. We select a maximal family of disjoint such balls and occasionally
buy only the cheapest facility of each selected ball. This saves
opening cost. The diameter of a ball controls the price of moving
connections within it, and the radius identity lets us charge all
the clients whose balls meet it. This is why we need a third
augmentation rule. Combining all three rules pays for every beneficial
exchange, while preserving the uniform gain of order \(1/L\).

\paragraph{Reaching the required accuracy without full passes.}
After discretization the remaining objective has one variable per
facility and a constant number of rows per client. It charges opening
costs and a linear penalty for the amount by which each row falls
short of one. After normalizing the sum of the row weights to one,
it suffices to have expected additive error of order \(1/\sqrt m\)
with a small absolute constant. A direct iteration that scans the
matrix \(m\) times would lose the required running time.

We split heavy rows into copies. Each row accumulates coverage
and each column accumulates payments from rows. Rows behind the
clock offer a higher price. A column increases its opening when its
payments outpace the clock. We sample each active entry at a rate
proportional to its value times its column's proposed opening.
A row retires once its coverage reaches the horizon. Each hit in
the update makes constant expected progress. Thus each row copy
receives \(O(m)\) hits in expectation, independently of its degree.

Two potential logarithmic losses require care. We use a column rate
that decays as the inverse square of the deficit. Its integral is
bounded, so summing the initial errors over all columns costs no
dimension-dependent logarithm. Selecting a random index still needs
logarithmically many fair bits in general. We share random bits across
a group of samples by using pairwise independence. The group first
predicts the new prices. A fresh group uses the predicted prices for
the actual update. The first-order change in the potential then
cancels in conditional expectation. The remaining error is controlled
by the squared difference between the two updates, for which pairwise
independence suffices. This gives the same order of error as sampling
one entry at a time, with constant expected work per sample.

\section*{Related work}
\addcontentsline{toc}{section}{Related work}

\paragraph{Approximation algorithms and hardness.}
Shmoys, Tardos, and Aardal~\cite{STA97} gave the first constant-factor
approximation for metric facility location. Further improvements came
from LP rounding~\cite{CS03,Sviridenko2002}, primal--dual and greedy
algorithms~\cite{JV01,JMS02,JMM03}, and cost scaling followed by greedy
augmentation~\cite{CG05,MYZ06}. The distinction between opening and
connection costs is central to these results. A bound with a favorable
coefficient on one of the two costs can be combined with another
procedure that is particularly effective on the other. Byrka and
Aardal~\cite{BA10} obtained a factor of \(1.5\), and
Li~\cite{Li13} obtained \(1.488\).

Let \(b\) denote the input length and \(\mathrm{DTIME}\) deterministic
time. Write \(\mathrm P\) and \(\mathrm{NP}\) for deterministic and
nondeterministic polynomial time. Guha and Khuller~\cite{GK98,GK99}
ruled out deterministic polynomial-time approximation below
\(\alpha_*\) by any fixed constant under the assumption
\(\mathrm{NP}\not\subseteq\mathrm{DTIME}(b^{O(\log\log b)})\).
The strengthening under \(\mathrm P\ne\mathrm{NP}\) is recorded with proof by
Vygen~\cite[Theorems~4.12--4.13]{Vygen05} and also follows from the
set-cover hardness of Dinur and Steurer~\cite{DinurSteurer14}.
The finite integrality gap in \cref{thm:main-finite-gap} is unconditional.
Its lower bound uses the instances of Guha and Khuller. Our estimate holds uniformly
over all possible numbers of open facilities.

\paragraph{Rounding and \texorpdfstring{\(k\)}{k}-median.}
Lagrangian multiplier preserving guarantees connect facility location
and \(k\)-median~\cite{JV01,JMM03,LiSvensson2016,CohenAddadEtAl2023LMP,
CohenAddadEtAl2025KMedian}. More recently, Byrka et al.\
\cite{BGH26Clustering,BGH26} developed an iterative rounding framework.
OpenAI~\cite{OAI26} analyzed it using a potential and a finite comparison
inequality. As observed by Byrka et al.\
\cite[Section~1.3 and footnote~1]{BGH26}, a rounding that preserves
opening probabilities also accounts for arbitrary opening prices.
This is the basis of the implication for facility location mentioned
in the introduction. Our opening process uses the comparison theorem
of OpenAI~\cite[Theorem~4.1]{OAI26} with a single choice of facility
per iteration. We give the full comparison argument, including the
additional inequality at the initial state.

\paragraph{Running time in a metric.}
Thorup~\cite{Thorup03} obtained a factor of \(1.62\) in
\(O((m+n)^2\log(m+n))\) time with distance queries, and developed
faster procedures for graph metrics~\cite{Thorup05}. Mahdian, Ye,
and Zhang~\cite{MYZ06} combined fast approximation with cost scaling
and greedy improvement. B\u{a}doiu et al.~\cite{BCIS05} studied the
cost of estimation with sublinear access to the metric.
Our \cref{cor:main-quadratic-necessary} uses the information in an
explicit assignment. Its bound matches our time up to constants
whenever the number of clients is at least the number of facilities.
It leaves a gap for many more facilities than clients.

\paragraph{Fractional solutions.}
Young~\cite[Theorem~2]{Young15Nearly} obtained a running time of
\(O(mn\log(n+1)/\varepsilon^2)\) for the facility-location LP in our
notation. \Cref{sec:combinatorial-fractional} uses the radii of
Mettu and Plaxton~\cite{MettuPlaxton03} to set client penalties.
The penalties give a weighted stopping rule that removes the logarithm,
as well as a repair procedure. The algorithm in
\cref{sec:grid,sec:solver} takes a different route. Its objective can
underestimate the LP cost, and the approximation proof depends on
the additional savings in \cref{sec:round}.

Koufogiannakis and Young~\cite[Theorem~3]{KoufogiannakisYoung2014}
couple random primal and dual increments to solve fractional packing
and covering problems. Their bound for an explicit matrix consists of
a term linear in its number of nonzeros and a term proportional to the
sum of the dimensions times the logarithm of the number of nonzeros
and the inverse squared relative accuracy. See also Allen-Zhu and
Orecchia~\cite{AllenZhuOrecchia19}. Here the required error is
additive for a sum of penalties, and the positive coefficients have
a constant lower bound. We exploit both facts. In particular, a
logarithm multiplying the inverse squared accuracy would be too
expensive on square instances.

\paragraph{Randomized updates and deterministic choices.}
The two evaluations in a covering update have the same order as in
stochastic Mirror-Prox~\cite[Algorithm~1]{JuditskyNemirovskiTauvel11}.
Sparse coordinate sampling for matrix games is developed by Carmon
et al.~\cite{CarmonJinSidfordTian20}. Here the number of updates
depends on the cumulative coverage, and the time bound also accounts
for sampling an index with fair bits. We use the alias method
\cite{Walker77,Vose91} and pairwise independent sampling
\cite{ChorGoldreich89}. For the deterministic facility-location
algorithm we use conditional expectations, as in Chudak and
Shmoys~\cite[Section~4]{CS03}. Related rounding methods that preserve
marginals appear in Gandhi et al.\
\cite{GandhiKhullerParthasarathySrinivasan2006}.

\paragraph{Reading guide.}
The quadratic algorithm is Algorithm~\ref{alg:quadratic-total}.
Its rounding step uses \cref{sec:quadratic-rounding,sec:round}.
The reduction and the independent optimization theorem are in
\cref{sec:grid,sec:solver}. The alternative algorithms are assembled
in \cref{sec:combining}. Readers interested in the finite gap can go
directly to \cref{sec:common-augmentation,sec:matching-lp-lower-bound}.

\section{Preliminaries and the structure of the algorithms}
\label{sec:preliminaries}

\paragraph{The problem.}
Let $\mathcal F$ and $\mathcal C$ be the sets of facilities and clients,
with $|\mathcal F|=m$ and $|\mathcal C|=n$.
These are the cardinalities fixed above. Let $d$ denote the common
metric. Locations may coincide. We use $i,h$ for facilities and $j$
for clients.
Let $f_i$ be the nonnegative cost of opening facility $i$.  A nonempty set $S$ of open
facilities has cost
\[
       \cost(S)=\sum_{i\in S}f_i+
                     \sum_{j\in\mathcal C}\min_{i\in S}d(i,j).
\]
We call the two sums the opening cost and the connection cost of $S$.
We assume $m,n\ge1$, write $(u)_+=\max\{u,0\}$, and use natural
logarithms.

\paragraph{The linear programming relaxation.}
Let $y_i$ denote the fractional opening at $i$ and $x_{ij}$ the share
of client $j$ assigned to $i$. The standard relaxation is
\begin{equation}
 \min\left\{\sum_i f_i y_i+\sum_{i,j}d(i,j)x_{ij}:
       \sum_i x_{ij}=1,\quad 0\le x_{ij}\le y_i\le1\right\}.
 \label{eq:standard-lp}
\end{equation}
The equality enforces unit demand, and the inequalities require each
nonnegative assignment to fit within its opening, which we cap at one.
A \emph{feasible fractional solution} is a feasible solution $(x,y)$ of
\eqref{eq:standard-lp}.  Its opening cost is $F=\sum_i f_iy_i$, the
connection cost of client $j$ is $C_j=\sum_i x_{ij}d(i,j)$, and its
connection cost is $C=\sum_jC_j$.

\paragraph{Three steps.}
Our facility-location algorithms have three steps.
\begin{enumerate}
\item \emph{Fractional solution.}  Compute a feasible fractional
solution $(x,y)$. One algorithm solves \eqref{eq:standard-lp} exactly.
The deterministic combinatorial algorithm approximates it by
repeated passes over the distances. The quadratic algorithm instead
optimizes the objective in \cref{sec:grid} and repairs its solution.
\item \emph{Rounding.}  Round $(x,y)$ to a set $S_0$ of open
facilities with a bound on total cost or on a prescribed weighted sum
of opening and client connection costs, relative to the corresponding
fractional costs.  The basic connection factor is $\beta=1+2/e$;
the numerical and variance terms are specified below.
The randomized guarantee holds in expectation.  In one of our
algorithms this step is run with the opening costs multiplied by a
scaling factor.
\item \emph{Augmentation.}  Open additional facilities.  This
increases the opening cost and decreases the connection cost, and
balances the two factors at $\alpha_*$.
\end{enumerate}
Each rounding algorithm applies to any feasible fractional solution.
The guarantee for the quadratic algorithm also uses the relationship
between the objective in the first step and the savings in the third.

\paragraph{Cost scaling and greedy augmentation.}
The classical way to perform the third step is greedy augmentation
combined with cost scaling \cite{CG05,MYZ06}; we follow the
formulation of Mahdian, Ye, and Zhang \cite{MYZ06}.  Starting from a
nonempty set $S_0$, first open every facility of opening cost zero.
For the current set $S$ of open facilities, let
\[
 D_j=\min_{i\in S}d(i,j),\qquad
 G_i=\sum_j(D_j-d(i,j))_+.
\]
Opening $i$ saves $G_i$ in connection cost.  While some facility has
$G_i>f_i$, open one maximizing the ratio $G_i/f_i$.  The procedure
uses only the instance and $S_0$.

\begin{theorem}[Cost scaling and greedy augmentation \cite{CG05,MYZ06,BA10}]
\label{thm:greedy-augmentation}
Let $(x,y)$ be a feasible fractional solution with opening cost $F$
and connection cost $C$, and let $s\ge1$.  Fix nonnegative coefficients $\gamma_f,\gamma_c$.
Let $S_0$ be a nonempty set with opening cost $F_0$ and connection
cost $C_0$ satisfying
\begin{equation}
               sF_0+C_0\le\gamma_f\,sF+\gamma_c\,C
 \label{eq:scaled-bifactor}
\end{equation}
as a hypothesis on the scaled total cost. Then greedy augmentation started
from $S_0$ returns a set $S$ with
\[
 \cost(S)\le(\gamma_f+\log s)\,F
              +\left(1+\frac{\gamma_c-1}{s}\right)C.
\]
\end{theorem}

The left side of \eqref{eq:scaled-bifactor} is the cost of $S_0$ in
the instance whose opening costs are multiplied by $s$.  Thus
\eqref{eq:scaled-bifactor} holds whenever $S_0$ is produced, on that
scaled instance, by an algorithm whose cost is at most $\gamma_f$
times the opening cost plus $\gamma_c$ times the connection cost of
$(x,y)$.  The comparison must be with the same solution $(x,y)$ that
appears in the conclusion.  This is the case when the algorithm rounds
the given solution $(x,y)$ and its guarantee does not depend on the
opening costs, as for our rounding algorithms; it is also the case for
algorithms whose guarantee holds against every feasible solution, as in
\cite{MYZ06}.

The statement in \cite{MYZ06} has an additional $\varepsilon$ in the
first factor.  The exact transformation is also stated by Byrka and
Aardal \cite[Lemma~2.1]{BA10}.  We claim no novelty for it; for
completeness, \cref{sec:greedy-augmentation} proves the formulation
above for an arbitrary feasible fractional solution.  With
$(\gamma_f,\gamma_c)=(1,\beta)$ and $s=e^{\alpha_*-1}$, both factors in
the conclusion equal $\alpha_*$.

\paragraph{The components.}
The rest of the paper provides the following components.  Our rounding
algorithms are based on OpenAI's analysis \cite{OAI26} of the
iterative rounding framework of Byrka et al.\
\cite{BGH26Clustering,BGH26}.
\begin{itemize}
\item \emph{Rounding~1} (\cref{sec:rounding-one}) is deterministic.
Its connection factor is strictly smaller than $\beta$, by an amount
that depends on the fractional solution.
\item \emph{Rounding~2} (\cref{sec:quadratic-rounding}) is randomized
and runs in $O(m^2+mn)$ expected time.
\item \emph{Rounding~3} (\cref{sec:weighted-deterministic-rounding}) is
a deterministic version of Rounding~2 for a weighted sum of connection
costs.
\item A \emph{combinatorial algorithm for the fractional solution}
(\cref{sec:combinatorial-fractional}) replaces the LP solver in the
first step.
\item \emph{Random augmentation} (\cref{sec:augmentation}) is an
alternative to greedy augmentation in the third step.  Unlike greedy
augmentation, it takes the fractional solution as an additional input.
It runs in $O(m^2+mn)$ expected time and improves the resulting factor
by an amount of order $1/\sqrt m$.  We also give its derandomization.
\item The quadratic procedure in \cref{sec:combine} uses the saving
from the third augmentation rule to pay for splitting distances.
Its fractional optimization uses the weighted penalties of
\cref{sec:grid} and the algorithm of \cref{sec:solver}.
\end{itemize}
\Cref{sec:combining} gives the remaining combinations.

\paragraph{Fixed parameters.}
For Rounding~2, Rounding~3, and random augmentation define the size
parameter $L$, number of copies $K$, and tolerance $\gamma$ by
\begin{equation}
 L=\lceil\sqrt m\rceil,\qquad K=1000,\qquad
 \gamma=\frac1{10^6L}.
 \label{eq:final-parameters}
\end{equation}
Here $m$ is the number of facilities of the input instance, even if
co-located facilities are subsequently merged.

\section{The potential function and the analysis of one opening}
\label{sec:one-opening}

The three rounding algorithms open one facility at a time and use
the same base potential and normalization. Rounding~1 truncates a
fractional update. Roundings~2 and~3 use copies and add a variance
term. We first bound the change in the base potential for one opening.  A scalar function determines how much the
potential charges for the remaining connection cost.  We first give
the analysis for a class of such functions and then choose one in
\cref{sec:choice-of-A}.

\subsection{The state and the potential}
\label{sec:state}

Start with a feasible fractional solution $(x,y)$.  Let $O$ be the
set of open facilities, initially empty.  For each unopened facility
$i$, let $z_i\in[0,1]$ be its current opening variable, initially
$z_i=y_i$.  Let $\mathcal{U}$ be the set of unopened facilities with
$z_i>0$, and put
\[
                     Y=\sum_{i\in\mathcal{U}}z_i .
\]
Initially $Y\ge1$ by feasibility.  While $Y\ge1$, choose a facility
$h\in\mathcal{U}$ to open and decrease the variables of the other
facilities in $\mathcal{U}$.  When $Y<1$, open at most one further
facility and stop.

For each client $j$, let $S_j$ be the retained set of facilities.
For each $i\in S_j$, let $u_{ij}$ be its retained assignment to $j$,
with $0\le u_{ij}\le z_i$.  Initially $S_j=\{i:x_{ij}>0\}$ and
$u_{ij}=x_{ij}$.  For Rounding~1 and Rounding~2 order the
initial set by distance from $j$. At all times $S_j$ is a prefix
of the surviving part of this set. The prefix may be shortened
after each opening. For Rounding~3 we allow an arbitrary subset of
the surviving part and may shrink it further after each opening.
An assignment discarded by a client never returns. While retained, each assignment changes
in proportion to its facility or copy mass.
Write
\[
 y_j=\sum_{i\in S_j}u_{ij},\qquad
 V_j=\sum_{i\in S_j}u_{ij}\,d(i,j).
\]
Thus $y_j=1$ and $V_j=C_j$ initially, and both can only decrease.
Finally, let $R_j=\max\{d(i,j):x_{ij}>0\}$, and let $b_j$ be an
auxiliary distance, initially $5R_j$, which is replaced by
$\min\{b_j,d(h,j)\}$ whenever a facility $h$ opens.  We will see
(\cref{lem:nearest-open-facility}) that when $Y<1$, $b_j$ is the
distance from $j$ to the nearest open facility.  If at that point one
more facility is opened, facility $i$ with probability $z_i$ and none
with probability $1-Y$, the expected connection cost of client $j$ is
at most
\begin{equation}
                         V_j+(1-y_j)\,b_j .
 \label{eq:terminal-bound}
\end{equation}

\paragraph{The potential.}
Let $A:[0,1]\to\mathbb{R}$ be an increasing, concave, differentiable
function with $A(0)=1$ and $A'\le1$.  For $v,y\in[0,1]$ write
\[
   P(v)=\tfrac12A'(v),\qquad
   a(v,y)=A(v)+2P(v)(y-v).
\]
Thus $y\mapsto a(v,y)$ is the tangent to $A$ at $v$.  For a parameter
$\ybar\in[0,1]$, define the potential of client $j$ by
\begin{equation}
        \phi_{j,\ybar}=a(\ybar,y_j)\,V_j+(1-y_j)\,b_j .
 \label{eq:client-potential}
\end{equation}
Intuitively, $A(v)$ is the factor that we are prepared to pay on the
remaining fractional connection cost of a client that still holds a
fraction $v$ of its assignment.  At the end the factor must be at
least one, since \eqref{eq:terminal-bound} bounds the cost of the
final connection.  At the beginning the factor is $A(1)$.  We need
only the following two facts about $A$ for now.
\begin{itemize}
\item A tangent to a concave function lies above it, so
$a(\ybar,y)\ge A(y)\ge1$ for all $\ybar,y\in[0,1]$.  Hence the
potential \eqref{eq:client-potential} is at least the terminal bound
\eqref{eq:terminal-bound}, for every value of the parameter.
\item Initially $y_j=1$ for every client.  With $\ybar=1$ the sum of
the client potentials is $A(1)C$.
\end{itemize}
For each facility, consider the indicator that it has opened plus its
residual opening variable, taken as zero once open.  Suppose that
the expectation of each such sum never increases, and that the
expected sum of client potentials never increases.  Then the final
randomized choice gives expected opening cost at most $F$ and expected
connection cost at most $A(1)C$.

\subsection{Opening one facility}
\label{sec:coefficients}

Fix a lower estimate $\widehat{P}\in(0,1/2]$ of $P(\ybar)$.  The
algorithms use rational estimates.
For each facility $i\in\mathcal{U}$, choose coefficients $q_{hi}$ indexed
by facilities $h\in\mathcal{U}$.
If $\sum_{h\in\mathcal{U}:d(i,h)=0}z_h<1$, choose the least
$r_i>0$ satisfying
\begin{equation}
 q_{hi}=\min\left\{1,
          \frac{(1-d(i,h)/r_i)_+}{\widehat{P}}\right\},
                   \qquad\sum_{h\in\mathcal{U}}z_hq_{hi}=1.
 \label{eq:rounding-coefficients}
\end{equation}
Otherwise set $r_i=0$.  Set $q_{ii}=1$, then consider the other
facilities $h\in\mathcal{U}$ with $d(i,h)=0$ in a fixed order.  At each
facility choose the largest $q_{hi}\in[0,1]$ for which the partial sum
does not exceed one.  Stop when $\sum_hz_hq_{hi}=1$.  All remaining coefficients
are zero.  In either case,
\begin{equation}
 q_{ii}=1,\qquad
 \begin{cases}
 r_i(1-\widehat{P}q_{hi})\le d(i,h),&q_{hi}<1,\\
 d(i,h)\le r_i(1-\widehat{P}q_{hi}),&q_{hi}>0.
 \end{cases}
 \label{eq:rounding-coefficient-inequalities}
\end{equation}
A positive radius exists in the first case because the sum in
\eqref{eq:rounding-coefficients} is continuous in $r_i$, starts
below one, and reaches $Y\ge1$.  For $r_i>0$, an opening within
distance $(1-\widehat{P})r_i$ of $i$ removes all of the remaining value
of $i$, an opening beyond distance $r_i$ removes none, and between
the two distances the removed fraction is linear in
the distance.

Opening facility $h\in\mathcal{U}$ makes the update
\begin{equation}
 O\leftarrow O\cup\{h\},
             \qquad z_i\leftarrow z_i(1-q_{hi})\quad(i\in\mathcal{U}),
 \label{eq:facility-update}
\end{equation}
so that $h$ itself leaves $\mathcal{U}$, because $q_{hh}=1$.  The
assignment variables $u_{ij}$ are multiplied by the same factors.
If $h$ is chosen with probability $z_h/Y$, the normalization in
\eqref{eq:rounding-coefficients} shows that facility $i$ opens with
probability $z_i/Y$ and that the expected decrease of $z_i$ is
\begin{equation}
     \frac1Y\sum_{h\in\mathcal{U}}z_h\,z_iq_{hi}=\frac{z_i}{Y}.
 \label{eq:expected-opening-change}
\end{equation}
Thus, for every facility separately, the probability of opening equals
the expected decrease of its variable.  This preserves the expected
opening cost for arbitrary opening costs.

\begin{lemma}[The auxiliary distance]
\label[lemma]{lem:nearest-open-facility}
Suppose that in every iteration the variable of a facility $i$ changes
only if $q_{hi}>0$ for the facility $h$ opened in that iteration.
Once a facility with $x_{ij}>0$ is opened or its variable decreases,
$b_j$ equals the distance from client $j$ to the nearest open facility.
In particular, this holds for every client when $Y<1$.
\end{lemma}
\begin{proof}
Let $S_j^0=\{i:x_{ij}>0\}$.
Before the first such iteration, every facility in $S_j^0$ is unopened,
and the sum of their variables $z_i$ is at least one because their
initial assignments sum to one and satisfy $x_{ij}\le y_i$.
Any two facilities of $S_j^0$ are within distance $2R_j$.
For any $i\in S_j^0$, these facilities therefore suffice to satisfy the
normalization in \eqref{eq:rounding-coefficients} by radius
$2R_j/(1-\widehat{P})\le4R_j$.
Thus a facility $h$ whose opening decreases $z_i$ for some $i\in S_j^0$
is within distance $5R_j$ of client $j$.  If $h\in S_j^0$, its distance
to $j$ is at most $R_j$.
In either case $h$ is opened and remains open.  Since $b_j$ is the
minimum of $5R_j$ and the distances to all facilities opened so far,
it thereafter equals the distance to the nearest open facility.
When $R_j=0$, the rule for $r_i=0$ gives the same conclusion.
If no facility in $S_j^0$ had been opened or had its variable decreased,
these facilities would still contribute at least one to $Y$, which is
impossible when $Y<1$.
\end{proof}

\subsection{The change of one client's potential}
\label{sec:one-client}

We now bound the change of the potential of one client when one
facility opens.  The bound is expressed through the following
quantity, which the comparison inequality of \cref{sec:choice-of-A}
controls.

\begin{definition}[Comparison expression]
\label[definition]{def:comparison-expression}
Fix $\ybar\in[0,1]$ and $y\in(0,1]$, and write
\[
     P=P(\ybar),\qquad \mu_0=A(\ybar)-1-2\ybar P(\ybar).
\]
Let $\pi$ be a probability distribution on a finite set.  Use $i,t$
for indices in this set, and write $\E_i$ and $\E_t$
for expectations over independent draws from $\pi$.
For each $i$, let $D_i,\mathcal{R}_i$ be nonnegative numbers and
$s_i\in[0,1]$.  Require $\E_iD_i=1$.
For each pair $t,i$, let $q_{ti}\in[0,1]$.  Put
$\rho_i=\E_tq_{ti}$ and $C_i=1-Ps_i$, and define
\begin{align}
 \mathcal{E}_{\ybar,y}:=\E_i\bigl[&
 C_i(1-\rho_i)\mathcal{R}_i
 +\rho_i\{\mu_0D_i+(2-s_i)Py(D_i+1)\}-C_i(D_i+1)\notag\\
 &-\E_t(1-q_{ti})
       (D_t-(1+\mu_0+2Py)D_i)_+\bigr].
 \label{eq:comparison-expression}
\end{align}
The data are \emph{admissible} if
\begin{equation}
 \mathcal{R}_i(1-Pq_{ti})\le D_i+D_t
                         \qquad\text{whenever }q_{ti}<1.
 \label{eq:admissible}
\end{equation}
\end{definition}

Concavity gives $\mu_0\ge0$ because the tangent at $\ybar$ lies above
$A(0)=1$.

\begin{lemma}[One opening, one client]
\label[lemma]{lem:one-client-comparison}
Fix a state with $Y\ge1$, a parameter $\ybar\in[0,1]$ and an error
tolerance $\delta\ge0$.  Choose $\widehat{P}\in(0,1/2]$ with
$0\le P(\ybar)-\widehat{P}\le\delta$.  Let the coefficients $q_{hi}$
and radii $r_i$ be given by \eqref{eq:rounding-coefficients}, with
the stated rule for radius zero.  Fix one client.  Write $S,u_i,y,V,b$
for its retained set, assignments, total retained assignment,
remaining connection cost and auxiliary distance, respectively.
Set $u_i=0$ outside $S$.  Let $d_i$ be its distance to facility $i$.
Write $a=a(\ybar,y)$, $P=P(\ybar)$ and $\phi=aV+(1-y)b$.
For $h\in\mathcal{U}$, put $b_h=\min\{b,d_h\}$.  Let $\phi_h$ be the
minimum potential over all prefixes of the remaining set after
\eqref{eq:facility-update} and replacement of $b$ by $b_h$.
\begin{enumerate}
\item If $y=0$ or $V=0$, then $\sum_hz_h(\phi_h-\phi)\le0$.
\item If $V>0$, use the comparison expression $\mathcal{E}_{\ybar,y}$
from \cref{def:comparison-expression} with the following data.
For $i,t\in S$, use the coefficients $q_{ti}$ above.  Put
\[
   \pi_i=\frac{u_i}{y},\qquad D_i=\frac{y\,d_i}{V},\qquad
   \mathcal{R}_i=\frac{y\,r_i}{V},\qquad \rho_i=\E_tq_{ti}.
\]
Let $s_i$ be the average of $q_{hi}$ over $h\in\mathcal{U}$ with
weights $(z_h-u_h)q_{hi}$, or zero if all these weights vanish.
These data are admissible and
\begin{equation}
 \sum_{h\in\mathcal{U}}z_h(\phi_h-\phi)
  \le\{1+3y-(1+y)a-2Py\}V+yV\,\mathcal{E}_{\ybar,y}+2\delta\,yV.
 \label{eq:client-change-bound}
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Every sum over $h$ below ranges over $\mathcal{U}$.  If $y=0$, the
potential is $b$.  The empty prefix has potential $b_h\le b$ after any
opening.  Assume $y>0$.  Use $\pi_i=u_i/y$ and the same definitions
of $\rho_i$ and $s_i$ also when $V=0$.  All expectations in this proof
are with respect to $\pi$.  We keep the unnormalized weights $z_h$
in sums over possible openings.

\paragraph{Two prefixes.}
For facility $h$, put
\[
          \Delta_h=\sum_{i\in S}u_iq_{hi},\qquad
          U_h=\sum_{i\in S}u_id_iq_{hi}.
\]
These are the decreases in $y$ and $V$ caused by
\eqref{eq:facility-update}.
The remaining assignment variable at $i$ is $u_i(1-q_{hi})$.
Facility $h$ is removed from $S$ when it is opened, so this formula
also holds for $i=h$, because $q_{hh}=1$.
We compare $\phi_h$ with two prefixes.
The first contains all remaining facilities of $S$.  Their assignment
variables sum to $y-\Delta_h$, and their fractional connection cost is $V-U_h$.
Expanding the potential and using $b_h\le b$ gives
\begin{equation}
 \phi_h-\phi\le\Delta_hb_h-aU_h-2P\Delta_h(V-U_h).
 \label{eq:all-facilities-bound}
\end{equation}
The second prefix contains exactly the remaining facilities satisfying
$ad_i<d_h$.  Its tangent coefficient is at most $a$, because $P\ge0$,
and $b_h\le d_h$, so
\begin{equation}
 \phi_h\le d_h-
       \sum_{i\in S}u_i(1-q_{hi})(d_h-ad_i)_+.
 \label{eq:nearer-facilities-bound}
\end{equation}

\paragraph{Writing each weight as a sum.}
Both bounds apply to every choice of facility $h$.  Write
$z_h=u_h+(z_h-u_h)$.  Both summands are nonnegative because
$0\le u_h\le z_h$.  Apply
\eqref{eq:nearer-facilities-bound} with weight $u_h$, and
\eqref{eq:all-facilities-bound} with weight
$z_h-u_h$.

The definition of $\rho_i$ gives $\sum_hu_hq_{hi}=y\rho_i$.
Subtracting this equality from $\sum_hz_hq_{hi}=1$ gives the first
identity below.  The second is the definition of $s_i$.
\begin{equation}
 \sum_h(z_h-u_h)q_{hi}=1-y\rho_i,
 \qquad
 \sum_h(z_h-u_h)q_{hi}^2=s_i(1-y\rho_i).
 \label{eq:weighted-coefficient-sums}
\end{equation}
The same average $s_i$ appears in both the bound on $b_h$ and the quadratic
term, so the two parts of the calculation use a single parameter.

For every facility $h$ with $q_{hi}>0$, \eqref{eq:rounding-coefficient-inequalities}
and the triangle inequality give
$b_h\le d_h\le d_i+r_i(1-\widehat{P}q_{hi})$.  Also $b_h\le b$.
Averaging these bounds using \eqref{eq:weighted-coefficient-sums} gives
\begin{align}
 \sum_h(z_h-u_h)q_{hi}b_h
 &\le(1-y\rho_i)\min\{b,\ d_i+(1-\widehat{P} s_i)r_i\}\notag\\
 &\le(1-y)b+y(1-\rho_i)\{d_i+(1-\widehat{P} s_i)r_i\}.
 \label{eq:auxiliary-variable-bound}
\end{align}
The last line bounds the minimum by a weighted average, with weights
$1-y$ and $y(1-\rho_i)$, which are nonnegative and sum to $1-y\rho_i$.
The term involving $b$ will cancel a term from \eqref{eq:nearer-facilities-bound}.

Expanding the quadratic term gives
\[
 2\Delta_hU_h
 =\sum_{i,t\in S}u_iu_td_t\,2q_{hi}q_{ht}
 \le\sum_{i\in S}u_iq_{hi}^2(V+yd_i).
\]
The inequality uses $2q_{hi}q_{ht}\le q_{hi}^2+q_{ht}^2$, including
the diagonal.  Multiplying by $P(z_h-u_h)$, summing and applying
\eqref{eq:weighted-coefficient-sums} gives
\begin{equation}
 2P\sum_h(z_h-u_h)\Delta_hU_h
       \le P\sum_{i\in S}u_i s_i(1-y\rho_i)(V+yd_i).
 \label{eq:core-quadratic-bound}
\end{equation}

\paragraph{The case $V=0$.}
If $V=0$, all facilities in $S$ are at distance zero from the client.
For each $i\in S$ with $r_i>0$, we have $q_{ti}=1$ for every $t\in S$,
so $\rho_i=1$.  The other case is $r_i=0$.  Thus
$(1-\rho_i)r_i=0$ in either case.  All distance terms in the weighted
bounds vanish.  The bound in \eqref{eq:auxiliary-variable-bound} contributes
$y(1-y)b$, which cancels $-y(1-y)b$ from \eqref{eq:nearer-facilities-bound}.  Hence
$\sum_hz_h(\phi_h-\phi)\le0$.

\paragraph{Normalization.}
Assume henceforth that $V>0$.  Write the mean and normalized distances as
\[
 \mu=V/y,\qquad D_i=d_i/\mu,\qquad
 \mathcal{R}_i=r_i/\mu.
\]
Then $\E_iD_i=1$.
Writing $u_i=y\pi_i$ and $d_i=\mu D_i$ shows that the comparison
terms have common scale $y^2\mu=yV$.
For $q_{ti}<1$, apply $\widehat{P}\le P$, then
\eqref{eq:rounding-coefficient-inequalities} and the triangle inequality to get
\[
        \mathcal{R}_i(1-Pq_{ti})
        \le\frac{r_i(1-\widehat{P}q_{ti})}{\mu}
        \le D_i+D_t\qquad(q_{ti}<1).
\]

\paragraph{Collecting the terms.}
The terms involving $b$ also cancel when $V>0$.
The scalar terms are $V-yaV$ from \eqref{eq:nearer-facilities-bound},
$-aV-2PyV$ from \eqref{eq:all-facilities-bound} and $yV$ from
\eqref{eq:auxiliary-variable-bound}.  They sum to $\{1+y-(1+y)a-2Py\}V$.
After division by $yV$, the remaining $\rho_i$ and quadratic terms
combine by the identity
\[
 \begin{split}
 &\rho_i\{(a-1)D_i+2Py\}
                         +Ps_i(1-y\rho_i)(D_i+1)\\
 &\qquad=\rho_i\{\mu_0D_i+(2-s_i)Py(D_i+1)\}
                              +Ps_i(D_i+1),
 \end{split}
\]
using $a-1=\mu_0+2Py$.  The coefficient $a-1$ combines
$a\rho_iD_i$ from \eqref{eq:all-facilities-bound} with
$-\rho_iD_i$ from \eqref{eq:auxiliary-variable-bound}.
Use the identity $Ps_i=1-C_i$ from the definition of $C_i$, and use
$\E_i(D_i+1)=2$.
This leaves exactly the middle terms of
\eqref{eq:comparison-expression} and adds $2yV$ to the scalar sum.
The terms involving $\mathcal{R}_i$ and the expressions $(\cdot)_+$
give its first and last terms.
The sole discrepancy
is that the radius coefficient is $1-\widehat{P} s_i$ instead of
$1-Ps_i$.  Therefore
\begin{align*}
 \sum_hz_h(\phi_h-\phi)\le{}&
    \{1+3y-(1+y)a-2Py\}V+yV\mathcal{E}_{\ybar,y}\\
 &+(P-\widehat{P})yV\,
                    \E_i[s_i(1-\rho_i)\mathcal{R}_i].
\end{align*}
Admissibility implies
$(1-q_{ti})\mathcal{R}_i\le D_i+D_t$ when $q_{ti}<1$, and the same
inequality is trivial when $q_{ti}=1$.  Taking expectation in $t$ gives
$(1-\rho_i)\mathcal{R}_i\le D_i+1$, whose right side has mean two.
Since $0\le s_i\le1$ and $P-\widehat{P}\le\delta$, the last term is at
most $2\delta yV$.
\end{proof}

\subsection{The choice of \texorpdfstring{$A$}{A} and the comparison inequality}
\label{sec:choice-of-A}

The first term of \eqref{eq:client-change-bound} now determines our
choice of $A$.  Define the coefficient
\begin{equation}
            K_0(\ybar)=3-A(\ybar)-(4+2\ybar)P(\ybar).
 \label{eq:K0}
\end{equation}
Substituting $a=A(\ybar)+2P(\ybar)(y-\ybar)$ and collecting powers of
$y-\ybar$ gives
\begin{equation}
 \begin{split}
 1+3y-(1+y)a-2Py
  ={}&\{1+3\ybar-(1+\ybar)A(\ybar)-2\ybar P(\ybar)\}\\
     &+K_0(\ybar)(y-\ybar)-2P(\ybar)(y-\ybar)^2.
 \end{split}
 \label{eq:bracket-expansion}
\end{equation}
The quadratic term is favorable.  The linear term has no sign, but it
disappears on summing over clients if $\ybar$ is the mean of the $y_j$
with weights $V_j$.  This is how Rounding~1 chooses the parameter.
The constant term is the same for all clients.  To make it vanish,
we require $A$ to solve
\begin{equation}
            (1+v)A(v)+v\,A'(v)=1+3v\qquad(0\le v\le1).
 \label{eq:core-coefficient-identities}
\end{equation}
Multiplying by $e^v$ gives $(ve^v A(v))'=(1+3v)e^v$.
For a real integration constant $c$, the solutions on $(0,1]$ have
the form $3-2/v+c\,e^{-v}/v$.  Only the choice $c=2$ gives a bounded
function at zero.  Use $t$ as integration variable and $dt$ as its differential.
Since $\int_0^1 e^{-tv}\,dt=(1-e^{-v})/v$ for $v>0$, the bounded solution and its half derivative are
\begin{equation}
 A(v)=1+2\int_0^1(1-e^{-tv})\,dt,
 \qquad P(v)=\tfrac12A'(v)=\int_0^1te^{-tv}\,dt,
 \qquad \beta=A(1)=1+\frac2e.
 \label{eq:analytic-coefficients}
\end{equation}
From now on use these functions $A$ and $P$.  The integrals show that
$A$ is increasing and concave and $A(0)=1$.  They also show that $P$
is decreasing and convex with $P(0)=1/2$ and $P(1)=1-2/e>1/4$.
Differentiating \eqref{eq:core-coefficient-identities} and using
$A'=2P$ gives
\begin{equation}
                     K_0(v)=2v\,P'(v)\le0 .
 \label{eq:K0-derivative}
\end{equation}
With this choice, \eqref{eq:client-change-bound} reads
\begin{equation}
 \sum_{h\in\mathcal{U}}z_h(\phi_h-\phi)
  \le K_0(\ybar)(y-\ybar)V-2P(\ybar)(y-\ybar)^2V
          +yV\,\mathcal{E}_{\ybar,y}+2\delta\,yV.
 \label{eq:client-change-bound-A}
\end{equation}
It remains to control the comparison expression.  The following
theorem, due to OpenAI~\cite[Theorem~4.1]{OAI26}, shows that it is
paid for by the quadratic term.  We give a self-contained proof in
\cref{sec:general-comparison-proof}.

\begin{theorem}[OpenAI finite comparison theorem]
\label{thm:core-finite-comparison}
For all $\ybar\in[0,1]$, $y\in(0,1]$, and admissible data,
\begin{equation}
 \mathcal{E}_{\ybar,y}\le\frac{2P(\ybar)\,(y-\ybar)^2}{y}.
 \label{eq:core-finite-comparison}
\end{equation}
\end{theorem}

\begin{lemma}[Comparison after averaging]\label[lemma]{lem:after-averaging}
In \eqref{eq:comparison-expression} let \(a=1+\mu_0+2Py\). Define
\(\widetilde{\mathcal E}_{\ybar,y}\) by making the following replacement
in the last subtracted quantity, separately for each \(i\).
\begin{equation}\label{eq:move-positive}
 \E_t\bigl[(1-q_{ti})(D_t-aD_i)_+\bigr]
 \quad\longrightarrow\quad
 \bigl(\E_t[(1-q_{ti})(D_t-aD_i)]\bigr)_+ .
\end{equation}
The first expression permits choosing the better of two options
after seeing \(t\). The second requires one decision for the entire
distribution of \(t\). For all data of \cref{thm:core-finite-comparison},
\[
 \mathcal E_{\ybar,y}\le\widetilde{\mathcal E}_{\ybar,y}
 \le \frac{2P(\ybar)(y-\ybar)^2}{y}.
\]
The first inequality is Jensen's inequality for the positive part,
using nonnegativity of \(1-q_{ti}\) to bring it inside the positive
part. The second is proved in \cref{sec:general-comparison-proof}.
\end{lemma}

The distinction in \eqref{eq:move-positive} matters for the
deterministic algorithm. It lets each client prepare just two sets
of copies before considering any particular opening. We will compute
all these sets by two matrix products.

At the initial state, where $\ybar=y=1$, we prove more.  This
strengthening from the first version of the paper gives the strict
improvement in Rounding~1.

\begin{lemma}[An improved inequality for the first iteration]
\label[lemma]{lem:first-iteration-improvement}
Take $c=1/100$.  For all admissible data,
\begin{equation}
              \mathcal{E}_{1,1}
                 \le-c\,\E_i[\rho_i^2D_i].
 \label{eq:first-iteration-improvement}
\end{equation}
\end{lemma}

Combining \eqref{eq:client-change-bound-A} with
\cref{thm:core-finite-comparison} gives the form used by Rounding~2
and Rounding~3.

\begin{corollary}[One opening, one client]
\label[corollary]{cor:one-client-residual}
In the setting of \cref{lem:one-client-comparison}, for every client
and every parameter $\ybar\in[0,1]$,
\[
 \frac1Y\sum_{h\in\mathcal{U}}z_h(\phi_h-\phi)
 \le\frac{K_0(\ybar)}Y(y-\ybar)V+\frac{2\delta V}{Y}.
\]
\end{corollary}

\section{Rounding~1: deterministic rounding with a strict improvement}
\label{sec:rounding-one}

Rounding~1 evaluates the client potentials explicitly.  It takes the
parameter $\ybar$ to be a weighted mean over the clients and opens, in
each iteration, the facility that minimizes an upper bound on the new
potential.  Its connection factor is strictly below $\beta$.  The gain
comes from the first iteration and pays for rational arithmetic.

\begin{theorem}[Rounding~1]
\label{thm:rounding-bound}
Let a feasible rational fractional solution
have opening cost $F$, connection cost $C$, and $N$ facilities with
positive opening variables.  Let $\xi$ be its smallest positive assignment variable,
let $c$ be the constant of \cref{lem:first-iteration-improvement}, and put
\[
                           \eta=\frac{c\,\xi^2}{2N}.
\]
A deterministic algorithm returns a set of open facilities of
cost at most
\[
                               F+(\beta-\eta)C.
\]
Its running time is polynomial in the rational encoding length of the
instance and the supplied fractional solution.  The guarantee holds
for arbitrary supplied nonnegative opening costs, regardless of
whether the fractional solution is optimal for those costs.
\end{theorem}

\subsection{Setup}

\paragraph{Zero connection cost.}
If a feasible fractional solution has $C=0$, every client is assigned
only to facilities at distance zero. Each zero-distance equivalence class
containing a client therefore has a sum of opening variables at least
one. Open a cheapest facility with a positive opening variable in
each such class. Its opening cost is at most the fractional opening
cost in that class, so this
construction costs at most $F$ and has no connection cost.
We assume $C>0$ from now on.

\paragraph{The state.}
Discard facilities with $y_i=0$.  On the remaining $N\le m$ facilities
write $p_i=y_i$ and $p_{ij}=x_{ij}$ for the supplied values, which
stay fixed, and put
\[
 \theta_{ij}=p_{ij}/p_i\in[0,1],\qquad
                    \xi=\min\{p_{ij}:p_{ij}>0\}.
\]
The state is that of \cref{sec:state}, with $u_{ij}=\theta_{ij}z_i$ for
$i\in S_j$.  Order $S_j^0=\{i:p_{ij}>0\}$ by increasing distance from
$j$, breaking ties by a fixed facility order.  After omitting open
facilities and those with $z_i=0$, let $k\ge0$ be the number of
facilities in $S_j$.  They are the first $k$ in the remaining order.  Write
$V_j^0=\sum_i p_{ij}d(j,i)$ for the initial connection cost of client
$j$, so $\sum_jV_j^0=C$ and $V_j\le V_j^0$ throughout.
Some facility in $S_j^0$ attains the distance $R_j$ from $j$.  Its
initial assignment is at least $\xi$.  Bounding its contribution and
then summing over clients gives
\begin{equation}
                    \xi R_j\le V_j^0,\qquad
                              \xi\sum_jR_j\le C.
 \label{eq:core-support-radius}
\end{equation}
For the vector $z$ of residual openings, with $z_i=0$ for $i\in O$, write
\[
    F(z)=\sum_{i\in O}f_i+\sum_{i\in\mathcal{U}}f_iz_i .
\]

\paragraph{The grid.}
Fix $\tau$, the reciprocal of an integer, such that every
$p_i$ is a multiple of $\tau$ and
\begin{equation}
                  0<\tau<1/4,\qquad
                         \frac{8N^2\tau}{\xi}\le\eta.
 \label{eq:rounding-error-condition}
\end{equation}
\Cref{sec:rational-precision} constructs such a $\tau$.  After each update
\eqref{eq:facility-update}, round the variable of every unopened
facility down to a multiple of $\tau$.  All stored values of $z_i$ are
then multiples of $\tau$.  If $q_{hi}=0$, neither the update nor the
rounding changes $z_i$, so \cref{lem:nearest-open-facility} applies.

\subsection{The potential at the weighted mean}

Define $\ybar=0$ when $\sum_jV_j=0$.  Otherwise take the weighted mean
\[
 \ybar=\frac{\sum_jy_jV_j}{\sum_jV_j}.
\]
For any $v\in[0,1]$, the weighted sum of the tangent coefficients
at the client values is $a(v,\ybar)\sum_jV_j$ by affinity.  Concavity
of $A$ gives $a(v,\ybar)\ge A(\ybar)$, with equality at $v=\ybar$.
Thus we may define the client contribution by
\begin{equation}
 \Phi:=A(\ybar)\sum_jV_j+\sum_j(1-y_j)b_j
                 =\min_{0\le v\le1}\sum_j \phi_{j,v}.
 \label{eq:potential-function}
\end{equation}
The potential function of Rounding~1 is $F(z)+\Phi$.  Initially
$\ybar=1$ and $\Phi=\beta C$.  Because the tangent at the weighted
mean is the minimizing one (Figure~\ref{fig:mean-tangent}), we may
analyze one opening with the old tangent fixed.  Recomputing the
mean afterwards can only decrease $\Phi$.

\begin{figure}[!hbp]
\centering
\begin{tikzpicture}[x=6.3cm,y=3.1cm,font=\small,>=Latex]
 \draw[->] (0,0)--(1.16,0) node[right] {$y$};
 \draw[->] (0,0)--(0,1.02);
 \node[anchor=east] at (-.025,0) {$1$};
 \node[anchor=east] at (-.025,.735759) {$\beta$};
 \draw[dotted,gray] (0,.735759)--(1,.735759);
 \draw[inkblue,very thick] (0,0)--(.02,.019867);
 \draw[inkblue,very thick,domain=.02:1,samples=90]
      plot (\x,{2-2*(1-exp(-\x))/\x});
 \draw[dashed,gray!80!black,thick,domain=0:1.05,samples=2]
      plot (\x,{.461635674111+.699026736597*(\x-.55)});
 \draw[dotted] (.55,0)--(.55,.461635674111);
 \fill[inkblue] (.55,.461635674111) circle[radius=1.3pt];
 \node[below=4pt] at (.55,0) {$\ybar$};
 \node[below=4pt] at (1,0) {$1$};
 \node[anchor=west,text=inkblue] at (.82,.48) {$A(y)$};
 \node[align=center] at (.61,.965)
       {tangent at the weighted mean};
 \draw[->,gray!80!black] (.76,.885)--(.91,.724);
\end{tikzpicture}
\caption{The potential uses a tangent to the concave function $A$.
For positive total weight, the minimizing tangent after summing with
weights $V_j$ is at $\ybar=\sum_jy_jV_j/\sum_jV_j$.
The vertical coordinate is the coefficient, equal to one at the horizontal axis.
The same tangent is used for every client during an iteration.}
\label{fig:mean-tangent}
\end{figure}

We evaluate only one scalar function in each iteration.  Choose a
rational lower estimate satisfying
\begin{equation}
               0\le P(\ybar)-\widehat{P}\le\tau/2,
                        \qquad 0<\widehat{P}\le1/2.
 \label{eq:scalar-precision}
\end{equation}
For $v\in[0,1]$ put
\begin{equation}
 \widehat{A}=\frac{1+3\ybar-2\ybar\widehat{P}}{1+\ybar},\qquad
             a^+(v)=\widehat{A}+2\widehat{P}(v-\ybar)+\tau v.
 \label{eq:rational-coefficients}
\end{equation}
The identity \eqref{eq:core-coefficient-identities} implies
\begin{equation}
                    0\le a^+(v)-a(\ybar,v)\le2\tau
                              \qquad(0\le v\le1).
 \label{eq:tangent-error}
\end{equation}
\Cref{sec:rational-precision} proves this bound and shows how to
compute $\widehat{P}$.

\subsection{The algorithm}

For each facility $h\in\mathcal{U}$, start from a copy of the current
variables and sets.  Make update~\eqref{eq:facility-update} and round
the variables of unopened facilities down to multiples of $\tau$.
Write $z^h$ for the resulting vector of opening variables and set
$b_j^h=\min\{b_j,d(j,h)\}$.  For each client, remove open facilities
and facilities with $z_i^h=0$ from its current set $S_j$, retaining
the distance order.
For each $k$ from zero to the number of remaining facilities, let $T$
consist of the first $k$ facilities in this order.  Write $y(T)$ and
$V(T)$ for the corresponding sums, computed with assignment variables
$\theta_{ij}z_i^h$.  Choose a set $T$ minimizing
\begin{equation}
             a^+(y(T))V(T)+(1-y(T))b_j^h,
 \label{eq:client-upper-bound}
\end{equation}
and denote this minimum by $H_j^h$.
Consider $k$ in increasing order and retain the first minimizer.
Let $\Phi^h$ be the new value of $\Phi$ for this choice of $h$.
It satisfies
\begin{equation}
                            \Phi^h\le\sum_j H_j^h,
 \label{eq:new-potential-bound}
\end{equation}
because $H_j^h$ bounds $\phi_{j,\ybar}$ on the chosen set and
$\Phi^h$ is a minimum over the parameter.  For each $h\in\mathcal{U}$,
define
\begin{equation}
             \Gamma(h)=F(z^h)+\sum_jH_j^h ,
 \label{eq:facility-upper-bound}
\end{equation}
an upper bound on the new value of the potential function.  The
algorithm opens a facility minimizing $\Gamma(h)$.

\begin{lemma}[The final step]
\label[lemma]{lem:final-solution}
When $Y<1$, a minimum-cost solution among $O$ and
$O\cup\{i\}$ for $i\in\mathcal{U}$ has cost at most
\[
                 F(z)+\sum_j\{V_j+(1-y_j)b_j\}.
\]
\end{lemma}
\begin{proof}
Choose a facility $i\in\mathcal{U}$ with probability $z_i$, or choose
none with probability $1-Y$.  The expected opening cost is $F(z)$.
By \cref{lem:nearest-open-facility}, each $b_j$ is the distance to an open facility.
If $i\in S_j$ is
chosen, client $j$ can connect for at most
\[
 \min\{d(j,i),b_j\}
       \le\theta_{ij}d(j,i)+(1-\theta_{ij})b_j.
\]
Otherwise it connects to a facility in $O$ at distance $b_j$.
Averaging gives connection cost at most
$V_j+(1-y_j)b_j$.  There are at most $N+1$ choices, and their
minimum cost is no larger than their average.
\end{proof}

\begin{pseudocode}{Rounding a fractional solution}
\label{alg:rounding}
\textbf{Input.} Opening variables $0<p_i\le1$, assignment variables $0\le p_{ij}\le p_i$
with $\sum_i p_{ij}=1$ for a nonempty client set, supplied opening costs $f_i$,
and distances.\\
\textbf{Output.} A set of cost at most $F+(\beta-\eta)C$ with nearest
assignments, using the supplied opening costs to compute $F$.
\begin{enumerate}
\item If $C=0$, return the zero-distance construction with nearest assignments.
Otherwise compute $\theta_{ij}$, $R_j$, $\xi$, and
$\eta=c\xi^2/(2N)$, and choose $\tau$ as in
Appendix~\ref{sec:rational-precision}.
Set $z_i=p_i$, $O=\varnothing$, and $b_j=5R_j$.
Initially $\mathcal{U}=\{1,\ldots,N\}$ and $Y=\sum_i p_i$.
Set $S_j=S_j^0$ for every client, ordered by connection cost.
\item While $Y\ge1$, perform the following steps.
\begin{enumerate}[label=(\alph*),leftmargin=1.6em]
\item Compute $y_j,V_j$ and the weighted mean $\ybar$.
Evaluate $\widehat{P}$ satisfying \eqref{eq:scalar-precision} and
form $a^+$ by \eqref{eq:rational-coefficients}.
Compute the coefficients $q_{hi}$ by \eqref{eq:rounding-coefficients} for $h,i\in\mathcal{U}$,
using the rule for $r_i=0$ when necessary.
\item For each facility $h\in\mathcal{U}$, start from a separate copy of
the current variables and sets, and apply \eqref{eq:facility-update}.
Round the variables of unopened facilities down to multiples of $\tau$ and set
$b_j^h=\min\{b_j,d(j,h)\}$.
\item For each client $j$ and choice of $h$, remove open facilities and
facilities with $z_i^h=0$ from $S_j$.  For each $k$ in increasing order,
consider the first $k$ remaining facilities in the distance order, including
the empty set.  Retain the first set minimizing \eqref{eq:client-upper-bound}.
After all sets have been chosen, compute $\Gamma(h)$ by \eqref{eq:facility-upper-bound}.
\item Choose $h$ minimizing $\Gamma(h)$, using the fixed facility order
to break ties.  Adopt the corresponding variables $z_i,b_j$, the set $O$,
and the sets $S_j$.  Update $\mathcal{U}$ and $Y$.
\end{enumerate}
\item Among $O$ and the sets $O\cup\{i\}$ for $i\in\mathcal{U}$,
return one of minimum total cost with its nearest assignments.
Use the fixed facility order to break ties, with no additional opening first.
\end{enumerate}
\end{pseudocode}

\subsection{Analysis}

\begin{lemma}[Averaging over the choice of facility]
\label[lemma]{lem:expected-potential-bound}
At the beginning of every iteration with $Y\ge1$, the quantities $H_j^h$ satisfy
\begin{equation}
 \frac1Y\sum_{h\in\mathcal{U}}z_h\sum_jH_j^h
           \le\Phi+3\tau C+\frac{5N\tau C}{\xi}.
 \label{eq:average-upper-bound}
\end{equation}
At the initial state, the right side decreases by an additional
$2\eta C$.
\end{lemma}

\begin{proof}
Fix the state at the beginning of an iteration and the weighted mean
$\ybar$.  Write $\phi_j=\phi_{j,\ybar}$, so $\sum_j\phi_j=\Phi$.  For
$h\in\mathcal{U}$, let $\phi_j^h$ be the minimum in
\cref{lem:one-client-comparison} for client $j$.  This uses the
exact tangent $a(\ybar,\cdot)$ after \eqref{eq:facility-update},
before rounding down.

\paragraph{The numerical error.}
Define $e_j=2\tau V_j+5N\tau R_j$.  We claim that
\begin{equation}
                      H_j^h\le\phi_j^h+e_j.
 \label{eq:numerical-error}
\end{equation}
Consider a permitted set after rounding down, and let $v,D$ be its sums
of assignment variables and fractional connection costs.
The algorithm bounds its contribution by
$a^+(v)D+(1-v)b_j^h$.
By \eqref{eq:tangent-error}, this estimate is an upper bound
with error at most $2\tau D$.  Thus the minimum $H_j^h$ is at most
the exact potential of any permitted set after rounding down,
plus $2\tau V_j$.
Now compare with a permitted set before rounding down.
After facilities whose variables become zero are omitted, this set
is still a prefix of the remaining order.
Each assignment variable is a fixed ratio at most one times its opening
variable, so the sum of the assignment variables decreases by at most $N\tau$.
The fractional connection cost also decreases.
The coefficient $a(\ybar,v)$ decreases when $v$ decreases and remains at least one,
so only the term $(1-v)b_j^h$ can increase.
This increase is at most $N\tau b_j^h\le5N\tau R_j$.
This proves \eqref{eq:numerical-error}.

\paragraph{One client.}
For a client with $V_j>0$, write $\mathcal{E}^{(j)}$ for the
comparison expression in \cref{lem:one-client-comparison}.
Combining \eqref{eq:numerical-error} and \eqref{eq:client-change-bound-A}
with $\delta=\tau/2$ gives
\begin{equation}
 \begin{split}
 \sum_{h\in\mathcal{U}}z_h(H_j^h-\phi_j)
  \le{}&K_0(\ybar)(y_j-\ybar)V_j-2P(\ybar)(y_j-\ybar)^2V_j\\
       &+y_jV_j\,\mathcal{E}^{(j)}+\tau y_jV_j+Ye_j.
 \end{split}
 \label{eq:rounding-one-client}
\end{equation}
For a client with $y_j=0$ or $V_j=0$ the left side is at most $Ye_j$.

\paragraph{Summing over clients.}
Since $\ybar$ is the weighted mean, $\sum_j(y_j-\ybar)V_j=0$, and the
terms with $K_0$ cancel.
\Cref{thm:core-finite-comparison} gives
$y_jV_j\,\mathcal{E}^{(j)}\le2P(\ybar)(y_j-\ybar)^2V_j$, which cancels
the quadratic terms.
Since $y_j\le1\le Y$, $\sum_jV_j\le C$, and
$\sum_jR_j\le C/\xi$ by \eqref{eq:core-support-radius}, the remaining
error satisfies
\[
 \frac1Y\sum_j\{\tau y_jV_j+Ye_j\}
                       \le3\tau C+5N\tau C/\xi.
\]
This proves \eqref{eq:average-upper-bound}.

\paragraph{The first iteration.}
Initially $\ybar=y_j=1$ for every client.  The quadratic terms
vanish, and for the comparison expression we use
\cref{lem:first-iteration-improvement}.  Fix a client $j$ with
$V_j>0$ and a facility $i\in S_j^0$.  Write $\rho_{ij}$ for its
coefficient $\rho_i$.  Since $y_j=1$, the distribution has
$\pi_i=p_{ij}$.  Thus $\rho_{ij}=\sum_t p_{tj}q_{ti}\ge p_{ij}\ge\xi$
by $q_{ii}=1$ and the definition of $\xi$.  The same formula defines
$\rho_{ij}$ for clients of zero connection cost, whose distance
terms vanish.  The comparison terms therefore contribute at most
\[
  -c\sum_j\sum_{i\in S_j^0}p_{ij}\,d(j,i)\,\rho_{ij}^2
                                      \le-c\,\xi^2C.
\]
Dividing by the initial
sum $Y\le N$ gives an additional decrease of at least
$c\,\xi^2C/N=2\eta C$.
\end{proof}

\begin{proof}[Proof of \cref{thm:rounding-bound}]
Consider the choices $h\in\mathcal{U}$ with probabilities $z_h/Y$.
By \eqref{eq:expected-opening-change}, the expected value of $F(z)$
does not change under the update \eqref{eq:facility-update}, and
rounding down only decreases it.
By \cref{lem:expected-potential-bound}, the average value of $\Gamma(h)$ is at
most
\[
          F(z)+\Phi+3\tau C+\frac{5N\tau C}{\xi}
                 \le F(z)+\Phi+\frac{8N\tau C}{\xi}.
\]
The inequality uses $N/\xi\ge1$.  At the first step there is an additional
decrease of $2\eta C$.  The minimum value of $\Gamma(h)$ is no larger
than this average, and it bounds the new value of the potential function.

Initially $Y\ge1$, so the first iteration is executed.
Every iteration opens a new facility, and open facilities remain open.
The loop therefore ends with $Y<1$ after at most $N$ iterations.
Starting from potential function value $F+\beta C$ and using
\eqref{eq:rounding-error-condition}, the final state satisfies
\begin{equation}
 F(z)+\Phi
       \le F+\beta C-2\eta C+\frac{8N^2\tau C}{\xi}
       \le F+(\beta-\eta)C.
 \label{eq:final-potential-bound}
\end{equation}
At this point each $b_j$ is the distance to the nearest open facility, and
\cref{lem:final-solution} gives a final solution of no larger cost.

For running time, $\tau$ is fixed throughout the at most $N$ iterations.
Every assignment variable is a fixed rational ratio $\theta_{ij}$ times
a multiple of $\tau$.  Each set $S_j$ is determined by an initial part
of its original order after omitting open facilities and facilities with
$z_i=0$.  Stored quantities have polynomial encoding length.
The coefficients $q_{hi}$ are computed by sorting rational breakpoints,
each set $S_j$ is chosen by a linear scan, and each iteration evaluates
$P$ only once.
\Cref{sec:running-time} gives the detailed running-time bound.
\end{proof}

\section{Rounding~2: randomized rounding in quadratic expected time}
\label{sec:quadratic-rounding}

Rounding~2 uses the client sets and potentials of \cref{sec:state}
only in its analysis.  Each opening iteration uses the opening
variables and the distances between facilities.  The
two ingredients are an update of the parameter $\ybar$ that works for
every client separately, and rejection sampling for the deletion
decisions.

The algorithm applies to any feasible fractional solution $(x,y)$,
after zero-distance classes of facilities have been merged as described
below.  Write
\[
 T_j=\sum_i x_{ij}^2d(i,j),
\]
recall $L,K,\gamma$ from \eqref{eq:final-parameters}, and put $M=Km$.

\begin{theorem}[Rounding~2]
\label{thm:quadratic-rounding}
Given the preprocessed feasible fractional solution, a randomized
algorithm returns a nonempty set of open facilities with nearest
assignments.  Let $F_0$ be its opening cost and $D_j$ the distance
from client $j$ to the returned set.  Then
\[
 \E[F_0]\le F,
 \qquad
 \E[D_j]\le\beta C_j+\frac{T_j}{K}+\gamma C_j
                         \quad\text{for every client }j,
 \qquad \beta=1+2/e.
\]
The algorithm uses $O(m^2+mn)$ expected operations and fair random bits.
\end{theorem}

\paragraph{Preprocessing.}
To merge a zero-distance class, retain a cheapest facility, sum its
members' client assignments, and replace its total opening by the
smaller of that total and one.  Each summed client assignment is
at most one and at most the total opening.  Thus the merged solution
is feasible, with the same client costs and no larger opening cost.
We compute $T_j$ from the merged assignments.  The retained
representatives give the same distances in the original metric.
All classes are found by scanning the facility-distance table in
$O(m^2)$ operations, and merging their assignments takes $O(mn)$
operations.  The assignment values are otherwise left unchanged.
The proof permits any number of partial assignments per client.
The distance order used for prefixes is needed only in the analysis,
so the randomized implementation does not sort client distances.

\subsection{The rounding process}

Replace each facility $i$ with positive opening by $K$ co-located
copies, each having opening mass $y_i/K$ and assignment $x_{ij}/K$.
There are at most $M$ copies.  A surviving copy keeps
these values throughout the process.  At original location $i$, let
$z_i$ be the sum of the masses of the surviving copies, and put
$Y=\sum_i z_i$.  Initially $Y\ge1$ by fractional feasibility.
Maintain a set $O$ of open original facilities, initially empty.

Only a rational lower approximation to $P$ is used by the
implementation.  Set
\[
                              \delta_P=\frac{\gamma}{2}.
\]
Start with $\ybar=1$.  Before each opening iteration set
\begin{equation}
                         \ybar'=\frac{\ybar Y}{Y+1}.
 \label{eq:quadratic-rational-schedule}
\end{equation}
Use this new parameter for the iteration.  Choose a rational lower
estimate $\widehat{P}$ satisfying
\begin{equation}
 0\le P(\ybar')-\widehat{P}\le\delta_P,
 \qquad \frac14\le\widehat{P}\le\frac12.
 \label{eq:quadratic-P-precision}
\end{equation}
For the active locations with current masses $z_i$, use the
coefficients $q_{hi}$ and radii $r_i$ of
\eqref{eq:rounding-coefficients}.  The implementation below computes
a radius only when needed.  Since we merged zero-distance classes,
$r_i=0$ occurs only if the mass at $i$ is one.  In this case
$q_{ii}=1$ and all other coefficients $q_{hi}$ at that $i$ vanish.
Coefficients between copies at the same location are always one.

Choose original facility $h$ with probability $z_h/Y$ and add it to
$O$.  Independently for every surviving copy at original location $i$,
delete that copy with probability $q_{hi}$.  Copies at $h$ are deleted
with certainty.  Every decision in this iteration uses the old weight
vector.  After all decisions have been made, commit the new opening
masses and replace $\ybar$ by $\ybar'$.  Repeat while $Y\ge1$.

When $Y<1$, choose one remaining original facility $i$ with probability
$z_i$, or choose none with probability $1-Y$, and add the chosen
facility to $O$.  Connect every client to a nearest facility in $O$.
This last randomized choice is needed for the separate per-client
guarantees in the theorem.

\begin{pseudocode}{Randomized rounding from a fractional solution}
\label{alg:quadratic-rounding}
\textbf{Input.} A feasible fractional solution after zero-distance merging.\\
\textbf{Output.} An open set with nearest assignments as in
\cref{thm:quadratic-rounding}.
\begin{enumerate}
\item Form the $K$ copies of each positive-opening facility.  Set
$z_i=y_i$, $Y=\sum_i z_i$, $O=\varnothing$ and $\ybar=1$.
\item While $Y\ge1$, perform the following steps.
\begin{enumerate}
\item Compute $\ybar'$ by \eqref{eq:quadratic-rational-schedule} and
$\widehat{P}$ satisfying \eqref{eq:quadratic-P-precision}.
\item Choose $h$ with probability $z_h/Y$ and add $h$ to $O$.
\item Using the current masses, independently delete each copy at $i$
with probability $q_{hi}$ from \eqref{eq:rounding-coefficients}.
The rejection-sampling implementation below avoids computing most radii.
\item Commit all deletions.  Update the opening masses, set
$Y=\sum_i z_i$ and replace $\ybar$ by $\ybar'$.
\end{enumerate}
\item Choose one remaining facility $i$ with probability $z_i$, or none
with probability $1-Y$.  Add the chosen facility, if any, to $O$.
Return $O$ and a nearest assignment for each client.
\end{enumerate}
\end{pseudocode}

\subsection{Updating the common parameter}

For the analysis, give each client the state of \cref{sec:state}
with copies in the role of facilities.  Fix one client and use $i$
in this paragraph for a copy.  Retain a prefix of the surviving
assigned copies in increasing order of distance, breaking ties by
a fixed order.  Write $u_i,d_i,y,V,b$ for the assignments, distances,
total retained assignment, remaining cost and auxiliary distance
as in \cref{lem:one-client-comparison}.  Selecting an original
facility is equivalent to selecting one of its surviving copies in
proportion to mass.  In addition put $W=\sum_i u_i^2d_i$.
The potential of the client is
\[
                         a(\ybar,y)V+(1-y)b+W.
\]
After each deletion outcome, the retained prefix may be shortened to
minimize this expression among prefixes of its current surviving
support.

Consider first the fractional update \eqref{eq:facility-update}
with the exact coefficient $P(\ybar)$ at a fixed parameter $\ybar$.
By \cref{cor:one-client-residual}, the expected change of the base
potential $a(\ybar,y)V+(1-y)b$ is at most the residual
\begin{equation}
 \frac{K_0(\ybar)}Y(y-\ybar)V,
 \qquad
 K_0(\ybar)=3-A(\ybar)-(4+2\ybar)P(\ybar)=2\ybar P'(\ybar).
 \label{eq:quadratic-single-client-residual}
\end{equation}

\begin{lemma}[A common parameter for every client]
\label[lemma]{lem:quadratic-schedule}
Set $v=\ybar Y/(Y+1)$.  Replacing $\ybar$ by $v$ before an opening
iteration makes the sum of the change due to this replacement and the
residual in \eqref{eq:quadratic-single-client-residual} evaluated
at $v$ nonpositive for each client.
\end{lemma}

\begin{proof}
If $V=0$, both terms vanish.  If $\ybar=0$, the parameter stays
zero and $K_0(0)=0$.  Assume $V>0$ and $\ybar>0$.  Put
$\lambda=1/Y=(\ybar-v)/v$ and, for $t\in[0,1]$, set
$a_0(t)=A(t)-2tP(t)$.  Define
\[
 B_1=2(P(v)-P(\ybar))+\lambda K_0(v),
 \qquad
 B_0=a_0(v)-a_0(\ybar)-\lambda K_0(v)v.
\]
Dividing the sum in the lemma by $V$ and collecting terms gives
$B_0+B_1y$.  By $K_0(v)=2vP'(v)$, the linear coefficient equals
$2(P(v)-P(\ybar)+(\ybar-v)P'(v))\le0$ by convexity of $P$.
Set $g(t)=-tP'(t)$.  Use $s$ as the integration variable.
Differentiation of \eqref{eq:analytic-coefficients} gives
\[
 g'(t)=\int_0^1s^2e^{-st}(1-st)\,ds\ge0
                                      \qquad(0\le t\le1).
\]
Since $a_0'(t)=2g(t)$ and $K_0(v)=-2g(v)$,
\[
 B_0=-2\int_v^\ybar g(t)\,dt+2(\ybar-v)g(v)\le0.
\]
The inequality uses the monotonicity of $g$ on $[v,\ybar]$.  Both
coefficients are nonpositive and $y\ge0$, as required.
\end{proof}

The update is exact rational arithmetic.  The surviving copy masses
are fixed input rationals.  Let $D$ be their common denominator,
for example the product of their denominators.  Write $Y=a/D$
with an integer $a$ at each iteration.  Then $\ybar$ is a product of
at most $m$ ratios $a/(a+D)$, each with $a\le mD$.  Its exact
rational representation therefore has polynomial size.

\subsection{The approximation guarantee}

\paragraph{The variance of independent deletions.}
The additional term $W$ accounts for the variance from independent
deletions.  Only the full-prefix estimate for the base potential in
the comparison proof is quadratic in the retained assignments.
In this calculation use $a$ for a copy, $h$ for an opening location
and $P$ for the exact coefficient at the updated parameter.  Write
$q_{ha}$ for the deletion probability of copy $a$ upon opening $h$.
Let $\sigma_h$ be the client's total retained assignment at $h$.
Conditional on opening $h$, the product of the remaining assignment
and its remaining cost contains one diagonal term per copy.  The
off-diagonal terms factor by independence.  On the diagonal the
difference between the first and second powers of the survival
probability is $q_{ha}(1-q_{ha})$.  Thus the expected base potential
of the full prefix exceeds its value at the mean assignments by
\[
                       2P\sum_a u_a^2d_aq_{ha}(1-q_{ha}).
\]
For the full prefix, the expected change in $W$ is
\[
                         -\sum_a u_a^2d_aq_{ha}.
\]
Thus, for each fixed $h$, adding $W$ changes the bound by
\[
             \sum_a u_a^2d_aq_{ha}\{2P(1-q_{ha})-1\}\le0,
\]
because $2P\le1$.  The shorter-prefix bound
\eqref{eq:nearer-facilities-bound} is linear in the surviving
assignments and its $W$ can only decrease.  The full prefix and the
copies satisfying the distance cut are both valid prefixes after
deletion.  The minimum after deletion is bounded by either estimate.
In the proof of \cref{lem:one-client-comparison}, summing over copies
at $h$ gives respective weights $z_h-\sigma_h$ and $\sigma_h$.
Hence the same bound applies to the augmented potential.
The additional initial potential is
\begin{equation}
 \sum_i K\left(\frac{x_{ij}}K\right)^2d(i,j)
                              =\frac{T_j}K.
 \label{eq:quadratic-variance-charge}
\end{equation}

\paragraph{The numerical error.}
The discrepancy from using $\widehat{P}$ instead of $P$ in the radii is
at most $2\delta_PV/Y$ per client and per opening, by the same radius
term in the comparison calculation.  Normalization deletes every
retained copy with conditional probability $1/Y$.  Use $t$ to index opening
iterations starting at zero, and let $\mathcal{H}_t$ be the history
before iteration $t$.  Write $V_t,Y_t$ for the corresponding values of
$V,Y$.  All sums over $t$ run over the executed opening iterations.
Since shortening the surviving prefix can only decrease $V$, we have
\[
 \E[V_{t+1}\mid\mathcal{H}_t]\le(1-1/Y_t)V_t.
\]
The event that iteration $t$ executes is determined by the history.
There are at most $m$ iterations, since each opens a new location.
Telescoping the expected decreases from $V_0=C_j$ gives
\[
                         \E\sum_t\frac{V_t}{Y_t}\le C_j.
\]
The expected total scalar-evaluation error is therefore at most
$2\delta_PC_j=\gamma C_j$.

\paragraph{The connection cost.}
Initially $y=1$ and the client potential is $\beta C_j+T_j/K$.  The parameter
update, the augmented-potential comparison, and the numerical error estimate
therefore bound its final expectation by
$\beta C_j+T_j/K+\gamma C_j$.

When $Y<1$, the auxiliary value $b$ is the distance to a facility
already in $O$.  Apply \cref{lem:nearest-open-facility} to the
original locations with their masses.  A mass decreases only if a
copy is deleted, which requires $q_{hi}>0$.

In the randomized final choice, the probability of choosing original
location $i$ is $z_i$, and the client's retained assignment at $i$ is
at most $z_i$.  Let $\mathcal{H}_*$ be the history just before that
choice.  By charging the retained part its own distance and the
remaining part the distance $b$, as in \cref{lem:final-solution},
\[
                   \E[D_j\mid\mathcal{H}_*]\le V+(1-y)b.
\]
The tangent coefficient $a(\ybar,y)$ is at least one, so the final
potential dominates this bound.  Initial feasibility gives $Y_0\ge1$.
Thus at least one opening iteration occurs and $O$ is nonempty.
Taking expectations proves the claimed connection guarantee.

\paragraph{The opening cost.}
Opening cost is controlled separately.  For an unopened original
facility $i$, the probability of being opened in the next iteration is
$z_i/Y$.  Its expected surviving unopened mass is $z_i-z_i/Y$.
Therefore its indicator of being open plus its residual unopened mass
is a martingale.  The final randomized choice preserves this quantity
in expectation.  All copies at a location are deleted when that
location opens, so it is opened at most once and has its initial
opening marginal.  The expected opening cost equals the preprocessed
value of $F$, at most the original opening cost.

\subsection{Computing each radius in linear time}

Fix an active location $i$, a rational coefficient $P\in(0,1/2]$
and a rational target $c$.  For $r>0$ define
\[
 G_i(r)=\sum_hz_h\min\{1,(1-d(i,h)/r)_+/P\}.
\]
Assume that the mass at distance zero is less than $c\le Y$.
The smallest radius satisfying $G_i(r)=c$ is found in
$O(m)$ arithmetic operations without sorting.  To see this, multiply
by $Pr$ and write
\[
 H_i(r)=\sum_hz_h(r-d(i,h))_+
 -(1-P)\sum_hz_h\left(r-\frac{d(i,h)}{1-P}\right)_+-cPr.
\]
For positive $r$, its sign is the sign of $G_i(r)-c$.
Let $z_0$ denote the mass at distance zero.  Absorb all zero-distance
positive-part terms into the affine term $P(z_0-c)r$.  The remaining
breakpoints are strictly positive, and the affine slope at zero is
negative because $z_0<c$.  This convention excludes the spurious
zero of $H_i$ at $r=0$.
Maintain an interval containing
the least root, the affine contribution of breakpoints already known
to lie below that interval, and the unresolved breakpoint list.  Select
the median unresolved breakpoint and evaluate $H_i$ there.  If the
value is negative, discard lower breakpoints and add their now-active
positive-part terms to the affine contribution.  Otherwise discard upper breakpoints,
whose positive-part terms are zero on the remaining interval.  Process equal
breakpoints together.  A zero value retains the tested breakpoint as
the upper endpoint.  This also handles a flat interval on which $G_i=c$
and the case $c=Y$.  After the list is exhausted, solve the remaining
affine equation in the maintained interval, including a root at the
upper endpoint.  Its lower endpoint has $G_i<c$ (interpreted as the
right limit if it is zero), so the spurious root zero is never returned.
Linear-time median selection and a scan suffice for each pass.
Every pass discards at least half the unresolved list, so the sum
of the work is $O(m)$.  The monotonicity of $G_i$ determines the
direction of each step even though the hinge coefficients are signed.

\subsection{Rejection sampling and the number of radius updates}

Suppose $Y\ge2$.  At every active original facility $i$, define
reference coefficients $b_{hi}$ and choose a stored radius $R_i$
by the normalization
\begin{equation}
 b_{hi}=\min\{1,2(1-d(i,h)/R_i)_+\},\qquad
                         \sum_hz_hb_{hi}=\frac32.
 \label{eq:quadratic-reference-radius}
\end{equation}
The target is strictly larger than the mass at distance zero, which is
at most one, and smaller than $Y$.  The preceding linear-time procedure
therefore computes $R_i$ and all its coefficients in $O(m)$ operations.
Keep the radius fixed and put $v_i=\sum_hz_hb_{hi}$.  For a decrease
$\Delta_h$ in opening mass $z_h$, reduce each active $v_i$ by
$\Delta_hb_{hi}$.  A single mass change thus takes $O(m)$ operations.
After all deletions in an iteration have been committed, recompute a
stored radius only when the new total mass satisfies $Y\ge2$,
$v_i<1$, and $i$ remains active.  If the new total mass is below two,
discard all stored radii.  Recomputing a radius resets $v_i$ to $3/2$.

For a valid stored radius, put
\[
                         u_{hi}=\min\{1,4(1-d(i,h)/R_i)_+\}.
\]
Because $\widehat{P}\le1/2$, the coefficient function at $R_i$ dominates
$b_{hi}$.  Its normalization sum is at least $v_i\ge1$, so the least
radius $r_i$ is at most $R_i$, including when $r_i=0$.
Since $\widehat{P}\ge1/4$, it follows that
\begin{equation}
 q_{hi}\le u_{hi}\le2b_{hi},
 \qquad \sum_hz_hu_{hi}\le2v_i\le3.
 \label{eq:quadratic-upper-probabilities}
\end{equation}

\begin{figure}[!hbp]
\centering
\begin{tikzpicture}[x=5.2cm,y=2.6cm,font=\small,>=Latex]
  \draw[->] (0,0) -- (1.15,0) node[below right] {$d(i,h)/R_i$};
  \draw[->] (0,0) -- (0,1.2) node[above] {probability};
  \draw (-.015,1) -- (.015,1) node[left=5pt] {$1$};
  \draw (1,-.025) -- (1,.025) node[below=5pt] {$1$};
  \node[below left=3pt] at (0,0) {$0$};
  \draw[dashed,gray!75!black,line width=.9pt]
     (0,1) -- (.5,1) -- (1,0);
  \draw[inkblue,line width=1.3pt]
     (0,1) -- (.6,1) -- (.8,0);
  \draw[black,line width=.9pt]
     (0,1) -- (.75,1) -- (1,0);
  \draw[black,line width=.9pt] (1.28,1.04) -- (1.43,1.04);
  \node[anchor=west] at (1.47,1.04) {proposal probability $u_{hi}$};
  \draw[inkblue,line width=1.3pt] (1.28,.77) -- (1.43,.77);
  \node[anchor=west] at (1.47,.77) {deletion probability $q_{hi}$};
  \draw[dashed,gray!75!black,line width=.9pt] (1.28,.50) -- (1.43,.50);
  \node[anchor=west] at (1.47,.50) {reference coefficient $b_{hi}$};
  \node[anchor=west] at (1.28,.12) {$q_{hi}\le u_{hi}\le2b_{hi}$};
\end{tikzpicture}
\caption{The stored radius gives a proposal probability that
dominates the true deletion probability.  The displayed curves
illustrate $r_i=4R_i/5$ and $\widehat{P}=1/4$.  The proof applies to
every $r_i\le R_i$ and $1/4\le\widehat{P}\le1/2$.
Only a successful proposal requires the radius $r_i$.
The maintained bound $\sum_hz_hb_{hi}\le3/2$ implies
$\sum_hz_hu_{hi}\le3$.}
\label{fig:proposal-probabilities}
\end{figure}

For a copy at $i$, first propose deletion with probability $u_{hi}$.
Only when a proposal occurs, compute the true radius $r_i$ in $O(m)$
time and accept the deletion with conditional probability $q_{hi}/u_{hi}$.
The resulting deletion probability is exactly $q_{hi}$.  All proposals
and acceptance coins use independent fresh bits.  Once a true radius
has been computed, it can be reused for all copies at the same original
location in that opening iteration.  The sums $v_i$ and opening masses
are updated after all deletion decisions, so every probability uses the
same old state.

\begin{lemma}
\label[lemma]{lem:quadratic-proposals}
The expected total number of deletion proposals while $Y\ge2$ is at
most $3M$.  The expected number of recomputations of stored radii is at
most $3M$, in addition to the initial construction at each original
location.
\end{lemma}

\begin{proof}
Let $M_t$ be the number of surviving copies at the start of iteration $t$.
A fixed copy at $i$ receives a proposal with conditional probability at most
$\sum_hz_hu_{hi}/Y\le3/Y$.  Thus the expected number of proposals in
the iteration is at most $3M_t/Y$, three times the expected number of
copy deletions.  Summing over all iterations proves the first bound.

Fix the coefficients $b_{hi}$ at the beginning of an iteration.
Every opening mass has expected decrease $z_h/Y$.  Hence the expected
decrease in $v_i$ is $v_i/Y\le3/(2Y)$.  There are at most
$M_t$ active original locations, so the total expected loss of sums $v_i$ is at most $3M_t/(2Y)$.  Summed over the execution, its expectation
is at most $3M/2$.  Every recomputation requires a loss greater than $1/2$
since the last initialization of that stored radius.  These losses
are disjoint for each location.  Removing a location after its last
copy dies, or discarding stored radii when $Y<2$, only leaves some
losses uncharged.  The expected number of recomputations is consequently at
most $3M$.
\end{proof}

If $1\le Y<2$, compute true radii directly for all active locations.
The expected number of copy deletions in such an iteration is at least
$M_t/2$.  Therefore the expected total number of visits to surviving copies
over these iterations is at most $2M$, and the direct normalization
computations cost $O(mM)$ in expectation.  This also covers $Y_0<2$.

\subsection{Running time}

Exact sampling from fair random bits and the evaluation of
$\widehat{P}$ are described in \cref{sec:sampling-details}.  A Bernoulli
variable with a rational parameter uses $O(1)$ expected operations and
bits, sampling an opening location uses $O(m)$, and all evaluations of
$\widehat{P}$ together use $O(m^2)$ operations.

Finally, there are at most $m$ opening iterations and at most $M=Km$
copy deletions.  Scanning copies and generating preliminary trials costs
$O(mM)$ expected operations and bits.  Choosing opening locations costs
$O(m^2)$.  Initial stored radii cost $O(m^2)$.  By
\cref{lem:quadratic-proposals}, the expected total cost of successful
proposals and recomputations of stored radii is $O(mM)$.  Updating every reference
sum after each copy deletion also costs $O(mM)$.  The last iterations
have the same expected bound.  Connecting clients to the final open
set costs $O(mn)$.  Since $K$ is an absolute constant,
the total is $O(m^2+mn)$, as claimed.

\section{Rounding~3: deterministic rounding for weighted connection cost}
\label{sec:weighted-deterministic-rounding}

The potential of Rounding~2, with the variance term $W$, also gives a
deterministic rounding algorithm.  This version controls any prescribed nonnegative
linear combination of client connection costs.  Its use is to
derandomize an objective obtained after linearizing the augmentation
bound.  Rounding~2 remains the faster algorithm.

\begin{lemma}[Rounding~3]
\label[lemma]{lem:weighted-deterministic-rounding}
Let $w_j\ge0$ be rational client weights, and let $\varepsilon>0$ be
rational.  From any feasible fractional solution, after the
zero-distance merging used in
\cref{thm:quadratic-rounding}, a deterministic polynomial-time algorithm
returns a nonempty open set with opening cost $F_0$ and client distances
$D_j$ such that
\[
 F_0+\sum_jw_jD_j
 \le F+\beta\sum_jw_jC_j+
                  \frac1K\sum_jw_jT_j+\varepsilon\sum_jw_jC_j.
\]
The running time is given by \eqref{eq:matrix-time}.
The algorithm uses only rational arithmetic.  It does not require a
lower bound on positive opening or assignment variables, or a
restriction on partial assignments.
\end{lemma}

\paragraph{The potential.}
Use the copies, opening masses, auxiliary distances and normalization
coefficients of Rounding~2. We maintain the retained assignments
explicitly. For client $j$, let $a$ range over
its retained copies.  Write $u_{aj}$ for copy $a$'s assignment and put
\[
 y_j=\sum_a u_{aj},\qquad V_j=\sum_a u_{aj}d(a,j),\qquad
 W_j=\sum_a u_{aj}^2d(a,j).
\]
Use the auxiliary distance $b_j$ of \cref{sec:state}.  Write $F(O)$
for the opening cost of the facilities in $O$.  For this rounding
algorithm, define the true potential by
\[
 \Phi=F(O)+\sum_{i\notin O}f_i z_i+
       \sum_jw_j\{a(\ybar,y_j)V_j+(1-y_j)b_j+W_j\}.
\]
We use this potential in the analysis.  The algorithm compares
rational upper bounds for conditional expectations of its value.
These bounds serve as pessimistic estimators, as in \cite[Section~4]{CS03}.

Let $M=Km$ and choose
\[
\delta=\min\left\{\frac{\varepsilon}{32M},\frac1{1000}\right\}.
\]
Before each iteration use the same parameter update
$\ybar\leftarrow \ybar Y/(Y+1)$, evaluated exactly.
Choose rational bounds $A^+$ and $\widehat{P}$ satisfying
\[
 A(\ybar)\le A^+\le A(\ybar)+\delta,
 \qquad P(\ybar)-\delta\le\widehat{P}\le P(\ybar),
 \qquad \frac14\le\widehat{P}\le\frac12.
\]
Use odd-degree partial sums of the alternating Taylor series for
the upper bound on $A$ and the lower bound on $P$, increasing the
latter to $1/4$ if necessary.  In fact, integrating the series for
the exponential in \eqref{eq:analytic-coefficients} gives
\[
 A(\ybar)=1+2\sum_{k\ge1}\frac{(-1)^{k+1}\ybar^k}{k!(k+1)},
 \qquad
 P(\ybar)=\sum_{k\ge0}\frac{(-1)^k\ybar^k}{k!(k+2)}.
\]
For odd degree $d$, both first omitted terms have magnitude at most
$2/((d+1)!(d+2))$.  Since $0\le\ybar\le1$, the terms decrease in
magnitude.  Increasing the odd degree until this bound is at most
$\delta$ suffices.  The degree is $O(\log(1/\delta))$, and all
quantities are rational with polynomial-size representations.
For $y\in[0,1]$ define the affine upper estimate and its coefficients by
\[
 a^+(y)=A^++2\widehat{P}(y-\ybar)+2\delta=a_0^++a_1^+y.
\]
The error $A^+-A(\ybar)$ lies in $[0,\delta]$ and
$2|\widehat{P}-P(\ybar)|\,|y-\ybar|\le2\delta$, so
\begin{equation}
 a(\ybar,y)\le a^+(y)\le a(\ybar,y)+5\delta,
 \qquad 0<a_1^+=2\widehat{P}\le1
                                    \quad(0\le y\le1).
 \label{eq:weighted-upper-tangent}
\end{equation}
We apply the comparison inequalities to the true potential and
charge the excess in \eqref{eq:weighted-upper-tangent} separately.

\paragraph{Two choices for each client.}
Let \(S_j\) denote the currently retained support of client \(j\).
For this calculation, index both possible openings and assignments
by surviving copies. Write \(q_{hi}\) for the probability that copy
\(i\) is deleted when the location of copy \(h\) opens. Copies at the
same location give identical rows, so weighting copies by their
masses gives exactly the distribution on locations used in
Rounding~2. Write \(d_{ij}=d(i,j)\) for the distance from the
location of copy \(i\) to \(j\). Set \(u_{ij}=0\) off \(S_j\).

Besides \(S_j\), consider the set \(A_j\) defined by
\begin{equation}\label{eq:second-set}
 A_j=\left\{i\in S_j:
       \sum_h u_{hj}(1-q_{hi})
                  \bigl(d_{hj}-a^+(y_j)d_{ij}\bigr)>0\right\}.
\end{equation}
The test keeps a copy when, averaged over openings with the client's
assignment weights, it improves the linear estimate for connecting
directly to the opened facility. This set may skip a nearer copy and
retain a farther one. We allow any subset of the current support.
A discarded assignment is never restored. The auxiliary-distance
argument in \cref{lem:nearest-open-facility} uses only the masses of
the facilities in the \emph{initial} support, so it applies without
a prefix restriction.

\paragraph{Expected value for a fixed set.}
Fix a candidate opening location $h$.  For each surviving copy $a$,
let $s_a$ be its conditional probability of surviving the deletion
step, initially $s_a=1-q_{ha}$.  In particular $s_a=0$ at $h$.
Fix either of the two subsets of client $j$'s current support.  Let $y',V'$ be its
assignment mass and remaining connection cost after deletion.
Put $b_j^h=\min\{b_j,d(h,j)\}$.  Summing only over this set, define
\[
\begin{aligned}
 \mu_y&=\sum_a u_{aj}s_a, &
 \mu_V&=\sum_a u_{aj}d(a,j)s_a,\\
 R&=\sum_a u_{aj}^2d(a,j)s_a(1-s_a), &
 \mu_W&=\sum_a u_{aj}^2d(a,j)s_a.
\end{aligned}
\]
The three means are the expected assignment mass, remaining cost
and variance term.  Independence gives $\E[y'V']=\mu_y\mu_V+R$
because only the diagonal terms contribute to the covariance.
Thus the expected rational upper potential of this set is
\begin{equation}
        a_0^+\mu_V+a_1^+(\mu_y\mu_V+R)
                   +(1-\mu_y)b_j^h+\mu_W.
 \label{eq:weighted-set-score}
\end{equation}
For each client choose the cheaper of the two sets according to
\eqref{eq:weighted-set-score}. This decision can depend on $h$,
although the two available sets are the same for every opening.
\Cref{sec:matrix} evaluates these scores for all locations together.

Let $z_a$ be the fixed mass of copy $a$ and $f_a$ its facility's
opening cost.  To the weighted sum of the client estimates add the
conditional opening-cost term, now summing over all surviving copies,
\[
             F(O)+f_h+\sum_a f_a z_a s_a.
\]
Write $\Gamma_h$ for this total estimate before any deletion decisions.
Choose a location minimizing $\Gamma_h$ and fix its chosen sets.

\paragraph{Fixing the deletion outcomes.}
Keep all $q_{ha}$ fixed for this iteration.  Reveal the deletion
decisions one copy at a time.  For a copy whose probability is strictly
between zero and one, evaluate the conditional rational estimate for
deleting it and for retaining it, and choose the smaller estimate.  Forced
decisions are made as prescribed.  In all five sums set $s_a=0$ for
a deleted copy and $s_a=1$ for a retained copy.  The undecided copies
keep their original survival probabilities.  The current estimate is
a weighted average of the estimates under the two outcomes, so the
chosen feasible outcome cannot increase it.  After all decisions are
fixed, update the original opening masses and retained client supports.

\begin{pseudocode}{Deterministic rounding for weighted connection cost}
\label{alg:weighted-deterministic-rounding}
\textbf{Input.} A merged feasible fractional solution, nonnegative
weights $w_j$ and rational tolerance $\varepsilon>0$.\\
\textbf{Output.} An open set with nearest assignments as in
\cref{lem:weighted-deterministic-rounding}.
\begin{enumerate}
\item Form the $K$ copies.  For each client retain its entire assigned
support, and set $b_j=5R_j$.
Set $O=\varnothing$, $\ybar=1$, $z_i=y_i$ and $Y=\sum_i z_i$.
\item While $Y\ge1$, perform the following steps.
\begin{enumerate}
\item Update the scalar and its rational approximations.  Compute the
normalization coefficients from the current opening masses.
\item Compute the sets $A_j$ by \eqref{eq:second-set}. For each
location $h$ with $z_h>0$ and each client $j$, evaluate
\eqref{eq:weighted-set-score} on $S_j$ and $A_j$. Add the weighted
sum of the smaller estimates to the conditional opening term.
\item Choose $h$ of minimum total estimate and fix a minimizing
set for each client.
\item Fix each deletion decision by choosing the smaller feasible
conditional estimate.  Add $h$ to $O$, update the auxiliary distances
to $b_j^h$, and commit the deletions.  Update the retained supports,
the masses $z_i$ and their sum $Y$.
\end{enumerate}
\item When $Y<1$, return the cheapest of $O$ and the sets
$O\cup\{i\}$ for $z_i>0$, with nearest assignments. Use opening
cost plus weighted nearest distances for this comparison.
\end{enumerate}
\end{pseudocode}

\begin{proof}[Proof of \cref{lem:weighted-deterministic-rounding}]
Fix one iteration and one client \(j\), suppressing its subscript
on scalar quantities. Write \(y,V,W\) for its retained mass, cost
and sum of squared assignments times distance. Write
\(a=a(\ybar,y)\) at the updated parameter. Use the two weights
\(z_h-u_h\) and \(u_h\) for a candidate opening copy \(h\), as in
\cref{lem:one-client-comparison}. Here \(z_h\) denotes the mass of
this copy. The minimum score times \(z_h\) is bounded by the sum
of the scores of the full set and the second set with these respective
weights.

For the full set, the argument of Rounding~2 applies to any current
support. The decrease of \(W\) pays for the covariance of the
surviving mass and its cost. Replacing the true tangent by the upper
tangent adds at most \(5\delta V\) by \eqref{eq:weighted-upper-tangent}.
With the first weights the sum of these errors is at most
\(5\delta(Y-y)V\), since the weights sum to \(Y-y\).

For the second set, the expected score at \(h\) is at most
\[
       d_h-\sum_{i\in A_j}u_i(1-q_{hi})
                         \bigl(d_h-a^+(y)d_i\bigr)+W .
\]
Indeed, in every deletion outcome the tangent coefficient is at most
\(a^+(y)\) by monotonicity, the new auxiliary distance is at most
\(d_h\), and the new squared term is at most \(W\). Taking expectations
now uses only the individual survival probabilities. Summing the
subtraction with the second weights \(u_h\) gives
\begin{equation}\label{eq:second-sum}
   \sum_i u_i
    \left(\sum_h u_h(1-q_{hi})\bigl(d_h-a^+(y)d_i\bigr)\right)_+ .
\end{equation}
This follows by reversing the two sums and applying precisely
the membership test in \eqref{eq:second-set}. Replacing \(a^+(y)\)
by \(a\) increases this subtraction by at most \(5\delta yV\). This
uses the Lipschitz bound of one for the positive part, the tangent
error bound and \(\sum_hu_h(1-q_{hi})\le y\).

When \(V>0\), divide the expression with \(a\) by \(yV\) and use
the assignments normalized by \(y\) and distances normalized by
\(V/y\). The result is the expectation over \(i\) of the right side
of \eqref{eq:move-positive}. The rest of the calculation in
\cref{lem:one-client-comparison} is unchanged. Thus
\cref{lem:after-averaging} gives the same residual bound as in
\cref{cor:one-client-residual}. If \(V=0\), the second set is empty
because all positive assignments have distance zero. The zero-cost
argument of \cref{lem:one-client-comparison} applies directly,
including the empty support. The two tangent errors together, after
division by \(Y\), are at most \(5\delta V\).

Let \(\Phi\) be the true weighted potential just before updating
the common parameter, and put \(C_w=\sum_jw_j C_j\).
The exact parameter update pays the residual by
\cref{lem:quadratic-schedule}. Using \(\widehat P\) for the radii costs
at most \(2\delta C_w/Y\) in the comparison, since every retained
connection cost is at most its initial value. The expected opening
term is unchanged by normalization, as in Rounding~2. Combining
the two errors and using \(Y\ge1\) gives
\[
                    \sum_h\frac{z_h}{Y}\Gamma_h\le\Phi+7\delta C_w.
\]
Here we have combined identical rows for copies at the same
location, so $h$ again denotes a location with total mass $z_h$.
Choosing the minimum $\Gamma_h$ cannot exceed this weighted average.  Fixing
the deletion decisions cannot increase that chosen conditional estimate.
Let $\Phi'$ denote the true potential of the resulting state.  It is
at most the rational upper bound.  Each actual iteration therefore satisfies
\[
                            \Phi'\le\Phi+7\delta C_w.
\]
There are at most $m\le M$ iterations.  Initially
\[
                  \Phi=F+\beta C_w+\frac1K\sum_jw_jT_j.
\]
The accumulated numerical error is at most
$7M\delta C_w\le\varepsilon C_w$.

At termination, the distance argument from the randomized proof applies
pathwise.  The randomized choice of one remaining original facility
with probabilities $z_i$, or none with probability $1-Y$, has expected
weighted total cost at most
\[
                 F(O)+\sum_i f_i z_i+
                    \sum_jw_j\{V_j+(1-y_j)b_j\}\le\Phi.
\]
The minimum candidate examined in the final step is no more expensive
than this average.  This proves the asserted bound.
\end{proof}

\subsection{Evaluating all opening locations together}\label{sec:matrix}

We now explain the role of averaging before choosing a set. Both
possible sets for client \(j\) are independent of \(h\). This is what
allows matrix multiplication to replace a separate scan for each
opening and each client.

Index rows and columns of a matrix \(B\) by surviving copies and
put \(B_{hi}=1-q_{hi}\). Its entries are the survival probabilities.
Let \(U,V,W\) be matrices with one row per surviving copy and one
column per client, with entries
\[
          U_{ij}=u_{ij},\qquad V_{ij}=u_{ij}d_{ij},\qquad
          W_{ij}=u_{ij}^2d_{ij}.
\]
Their column sums are the current masses, connection costs and
quadratic terms. All the tests in \eqref{eq:second-set} use just
\(B^\top U\) and \(B^\top V\). Indeed, subtracting
\(a^+(y_j)d_{ij}\) times entry \((i,j)\) of the former from that of
the latter gives the sum in the test.

For the second choice zero the entries of \(U,V,W\) outside \(A_j\)
in each column \(j\). For the full choice keep the original entries.
In either case put \(B'_{hi}=B_{hi}(1-B_{hi})\), the survival
variance. For all \(h,j\) the four sums of
\eqref{eq:weighted-set-score}, in the order
\(\mu_y,\mu_V,R,\mu_W\), are the entries of
\[
                         BU,\quad BV,\quad B'W,\quad BW .
\]
The first two products weight the mass and cost by survival.
The third weights the quadratic term by the variance and the fourth
by survival. The rows for copies at the same location are identical,
so we use just one when choosing the opening.

Write \(p\) for any fixed exponent greater than the exponent of
square matrix multiplication over the rationals, and let
\(l=\min\{m,n\}\). A product of an \(O(m)\)-by-\(O(m)\) matrix with
an \(O(m)\)-by-\(n\) matrix costs
\[
                       O\bigl(m(m+n)l^{p-2}\bigr)
\]
operations. For \(n\le m\), divide into square blocks of side \(n\),
padding with zeros. There are \(O((m/n)^2)\) block products, each
costing \(O(n^p)\) including additions. For \(n\ge m\), use side
\(m\) and \(O(n/m)\) block products of cost \(O(m^p)\) each.
The constant number \(K\) of copies changes only the hidden constant.

Each iteration computes the radii and expected opening charges in
\(O(m^2)\) time. After the products it takes \(O(mn)\) time to compare
the two scores, sum them with their client weights and select a location.
For that location a single copy decision changes a constant number of
summands per client, so fixing all deletions costs \(O(mn)\).
There are at most \(m\) iterations. The last step can scan all clients
for each possible addition, using their distances to \(O\).
Including the scalar evaluations, the running time of Rounding~3 is
\begin{equation}\label{eq:matrix-time}
       O\bigl(m^2(m+n)l^{p-2}+m\log(2+m/\varepsilon)\bigr).
\end{equation}
The first term multiplies the per-iteration bound by the number of
iterations. The second includes the logarithmic Taylor degrees.
Ordinary multiplication gives \(O(m^3n)\) for the first term,
since \((m+n)l\le2mn\).

\paragraph{Encoding length.}
The data carried between iterations consist of the surviving copies
and retained sets, the opened set, the auxiliary distances and the
common parameter. The masses of the copies never change. The common
parameter is a product of at most \(m\) rational factors of polynomial
length, as in Rounding~2. Within an iteration, the scalar evaluations
have polynomial length. The radii and scores require sums of
polynomially many terms and a bounded number of successive products
or quotients of such sums. Each conditional update replaces one
summand in each affected sum. For fast multiplication one can fix
a rational bilinear scheme of constant block size with exponent below
\(p\) and recurse. At each level this forms linear combinations with
fixed rational coefficients, with one multiplication at the leaves.
Clearing a common denominator in each input, the logarithmic recursion
depth and the polynomial number of terms give polynomial bit length
also for intermediate results. The exact product entries can be
reduced before subsequent operations.

\section{A combinatorial algorithm for the fractional solution}
\label{sec:combinatorial-fractional}

We compute the fractional solution by increasing one facility opening
and a set of its assignments at a time.  The algorithm uses neither a
linear-programming oracle nor a flow oracle.  It adapts Young's
algorithm for fractional facility location~\cite{Young15Nearly}.
The difference is in the client weights and the stopping rule.  Explicit
client penalties let us stop before every client receives a full unit
of assignment.  We then complete the remaining assignments without
increasing the penalized objective.  This gives a running time without
a factor of $\log n$.

There are $m\ge1$ facilities and $n\ge1$ clients.  We use $\mathrm{LP}$
for the optimum of the standard fractional relaxation.  The upper bounds of one on openings can be omitted
without changing the minimum. A larger opening can be reduced to one
because each client has unit demand. After this omission the standard
dual maximizes $\sum_j\alpha_j$ over nonnegative dual
variables satisfying
\[
                \sum_j(\alpha_j-d(i,j))_+\le f_i
                  \qquad\text{for every facility }i.
\]

Indeed each assignment bound has a nonnegative dual variable
which must be at least $\alpha_j-d(i,j)$. Taking the smallest such
variable gives the positive part in the display. The sum for each
facility must fit within its opening cost. Although the unit-demand
equalities initially give unrestricted dual variables, replacing
negative values by zero preserves these positive parts and can only
increase the dual objective.

\subsection{Client penalties and feasibility repair}

We use the facility radii of Mettu and Plaxton~\cite{MettuPlaxton03}.
The notation of this section is local.  For $f_i>0$, let $\hat r_i$ be the unique radius satisfying
\[
                         \sum_j(\hat r_i-d(i,j))_+=f_i.
\]
For $f_i=0$, put $\hat r_i=0$.  Define
\[
                  \ell_j=\min_i\{d(i,j)+2\hat r_i\},
                  \qquad B=\sum_j\ell_j,
\]
and, for every client $j$, store a facility $i(j)$ attaining the minimum.
A client may temporarily
assign unserved demand to a private dummy facility at distance $\ell_j$.
The dummy facility has no opening cost.  For fixed opening variables
$0\le y_i\le1$, write $C_\ell(y)$ for the cheapest total connection cost
when these dummy assignments are allowed.

\begin{lemma}[Client penalties]
\label[lemma]{lem:initializer-penalties}
The values $\ell_j$ and facilities $i(j)$ can be computed in $O(mn)$ time.
They satisfy
\[
               \mathrm{LP}\le B\le3\,\mathrm{LP},
\]
and $\alpha_j=\ell_j/3$ is dual feasible.  Moreover, from any
$y\in[0,1]^m$ one can construct an ordinary feasible fractional
solution of cost at most $\sum_i f_i y_i+C_\ell(y)$ in $O(mn)$
time.
\end{lemma}

\begin{proof}
Each radius is obtained by linear selection on one row of client
distances.  Maintain the count and the sum of distances already
known to lie below the radius.  At a median unresolved distance
$v$, compare $\sum_j(v-d(i,j))_+$ with $f_i$, returning $v$ at equality.
Otherwise discard the half of the unresolved distances on the
other side of the root.
When discarding distances below the root, add them to the maintained
count and sum.  Process ties together.  Once all distances are
resolved, the radius is $(f_i+\text{sum})/\text{count}$; the count
is positive because $f_i>0$.  The total work is $O(n)$.
Computing all the minima defining $\ell_j$ then takes one scan of the
facility--client pairs.  The function $\ell$ is
$1$-Lipschitz on clients, since it is the minimum of the
$1$-Lipschitz functions $d(i,j)+2\hat r_i$.

We first prove the repair claim.  Open all zero-cost facilities
fully.  Group clients with the same stored facility $i(j)$.
For each client maintain
\[
                         c_j=\sum_{h:d(j,h)\le \ell_j}y_h.
\]
Process each nonempty group once.  In the group associated with
facility $i$, choose a client $j$ minimizing the current value $c_j$.
If $c_j\ge1$, proceed to the next group.  Otherwise put
$\eta=1-c_j$.  Facility $i$ has positive opening cost;
otherwise it was already opened fully.  Thus $\hat r_i>0$ and
$d(i,j)<\ell_j$.  In particular, $\eta\le1-y_i$.  Increase $y_i$
by $\eta$.

For any client $k$ with $d(i,k)<\hat r_i$, put $a=\ell_j-d(j,k)$.
The triangle inequality and the Lipschitz property give
\[
                         \ell_k\ge a\ge2\hat r_i-d(i,k)>d(i,k).
\]
Every original facility at distance less than $a$ from $k$ lies in
the closed ball counted by $c_j$.  Therefore at least $\eta$
units of a cheapest assignment with penalties for $k$ have distance at
least $a$.  The added mass at $i$ can replace these units, saving
at least $2\eta(\hat r_i-d(i,k))$.  These reassignments can be made
for every such client simultaneously because each assignment
has its own bound $x_{ik}\le y_i$.  The total saving is at least
$2\eta f_i$, while the opening cost increases by only $\eta f_i$.
Thus the objective including penalties does not increase.

Every client $k$ with $i(k)=i$ has $d(i,k)\le \ell_k$,
so its coverage also increases by $\eta$.  Because $c_k\ge c_j$
before the increase, the whole group is now covered.  No coverage
can decrease later.  There are at most $\min\{m,n\}$ nonempty
groups.  Afterwards every
client has a cheapest assignment with penalties using only original facilities;
at equal distance we prefer an original facility to a dummy.  Initializing
the $c_j$ takes $O(mn)$ time, all group minima together take
$O(n)$ time, and each increase updates the coverages in $O(n)$
time.  Weighted selection computes final cheapest unit
assignments in $O(m)$ time per client.  This proves the claimed
running time and cost bound, including the case of zero penalties.
Applying the repair to $y=0$ gives $\mathrm{LP}\le B$.

For any feasible solution of the standard relaxation with costs $F$ and
$C$,
\[
 f_i y_i
 =y_i\sum_j(\hat r_i-d(i,j))_+
 \ge \hat r_i\sum_jx_{ij}-\sum_jd(i,j)x_{ij}.
\]
Consequently
\[
 B\le\sum_{ij}x_{ij}\{d(i,j)+2\hat r_i\}\le2F+3C.
\]
Using an optimal fractional solution proves $B\le3\,\mathrm{LP}$.
Finally $\ell_j\le d(i,j)+2\hat r_i$ implies
\[
 (\ell_j/3-d(i,j))_+\le\tfrac23(\hat r_i-d(i,j))_+.
\]
Summing over $j$ proves dual feasibility of $\ell/3$.
\end{proof}

\subsection{The weighted algorithm}

Fix rational $0<\delta\le1/10$ and put
\[
              U=\lceil\delta^{-2}\rceil,
              \qquad q=1-\delta,
              \qquad {W_{\min}}=Bq^U.
\]
If $B=0$, the repair in
Lemma~\ref{lem:initializer-penalties} already gives a zero-cost
solution. Return it with the zero dual vector, feasible since
opening costs and distances are nonnegative. Otherwise initialize
\[
 X_{ij}=Y_i=\kappa_j=0,\qquad w_j=\ell_j,\qquad\lambda=1/3.
\]
The count $\kappa_j$ always equals $\sum_iX_{ij}$.  Its weight is
$w_j=\ell_jq^{\kappa_j}$ until $\kappa_j=U$, and is zero thereafter.
Initially retain the feasible dual vector $\widehat\alpha=\ell/3$
and its value $D=B/3$.

\begin{pseudocode}{A combinatorial fractional solution}
\label{alg:capped-combinatorial-initializer}
\textbf{Input.} The metric instance and a rational accuracy
$0<\delta\le1/10$. Compute the penalties and initialize as above,
returning the indicated primal and dual solutions if $B=0$.
\begin{enumerate}
\item While $W=\sum_jw_j>{W_{\min}}$, perform the following pass.
\begin{enumerate}
\item For each facility $i$, form
\[
 S_i=\{j:\kappa_j<U\text{ and }d(i,j)<(1+\delta)\lambda w_j\}.
\]
While $S_i\ne\varnothing$ and
\begin{equation}
 f_i+\sum_{j\in S_i}d(i,j)
       \le(1+\delta)\lambda\sum_{j\in S_i}w_j,
 \label{eq:capped-star-test}
\end{equation}
increase $Y_i$ by one.  For every $j\in S_i$, increase $X_{ij}$
and $\kappa_j$ by one; multiply $w_j$ by $q$ if $\kappa_j<U$, and set
$w_j=0$ otherwise.  Update $S_i$.  Stop immediately if
$\sum_jw_j\le{W_{\min}}$.
\item After a completed pass that has not stopped the algorithm,
replace $\lambda$ by $(1+\delta)\lambda$.  The vector
$\alpha_j=\lambda w_j$ is dual feasible.  If its value exceeds
$D$, retain it as $\widehat\alpha$ and update $D$.
\end{enumerate}
\item Set $x_{ij}=X_{ij}/U$ and $y_i=\min\{Y_i/U,1\}$.
Assign the remaining $1-\kappa_j/U$ units of client $j$ to its dummy
facility.  Apply Lemma~\ref{lem:initializer-penalties} to return a
feasible solution of the standard relaxation, together with the retained
dual vector $\widehat\alpha$.
\end{enumerate}
\end{pseudocode}

Zero-penalty clients have weight zero throughout.  Their remaining
dummy demand has zero cost and is served by the repair step.
The original and dummy assignments in step~2 are feasible: $\kappa_j\le U$,
$X_{ij}\le Y_i$, and $X_{ij}\le U$.

The array $X$ is needed only to describe the assignment history in the
proof.  The implementation stores $Y_i$, $\kappa_j$, and $w_j$, and updates
the latter two quantities for the clients in the current set $S_i$.
The repair step uses only the final opening variables, the penalties,
and the stored facilities $i(j)$.  If explicit fractional assignments are requested,
compute a cheapest unit of assignment for one client at a time by
weighted selection and write that client's assignments to the output.
Thus the algorithm need not store the history array $X$.

\begin{theorem}[Combinatorial fractional approximation]
\label{thm:capped-combinatorial-initializer}
Algorithm~\ref{alg:capped-combinatorial-initializer} returns an
exactly feasible fractional solution of cost $Q$ and a feasible
dual solution of value $D$ such that
\[
                    Q\le(1+6\delta)D
                         \le(1+6\delta)\,\mathrm{LP}.
\]
Its running time is
\[
                  O(mn/\delta^2).
\]
It uses $O(m+n)$ working registers in addition to the metric input
and any explicit fractional-assignment output.
\end{theorem}

\begin{proof}
Throughout the algorithm,
\begin{equation}
                  \lambda W\le D\le\mathrm{LP},
                  \qquad B\le3D.
 \label{eq:capped-initializer-invariant}
\end{equation}
These statements hold initially.  During a pass the weights decrease,
preserving the first inequality.  At the end of a pass every facility
either has an empty set $S_i$ or has failed~\eqref{eq:capped-star-test}.
A facility exhausted earlier
in the pass remains exhausted because weights only decrease.  Hence
the vector $\alpha=\lambda w$ after the scaling at the end of a pass satisfies
all dual constraints.  Retaining the better dual vector proves the
invariant.  The retained vector need not satisfy $\alpha_j\le \ell_j$;
only dual feasibility for the standard relaxation is used here.

Index the successful increments by $t=1,\ldots,T$ and put
$a_t=\sum_{j\in S_t}w_j/W_t$, with weights taken just before the
increment.  Its increase in the unnormalized opening and connection cost
is at most
\[
                    (1+\delta)\lambda_tW_t a_t
                         \le(1+\delta)D a_t,
\]
where $D$ can be taken to be its final retained value.  Before newly
completed clients are removed, the weight total becomes
\[
                         \widetilde W_t=W_t(1-\delta a_t).
\]
Therefore
\[
                  \delta a_t\le\log W_t-\log\widetilde W_t.
\]
Removing completed clients only decreases the total further.  For the
last logarithm, keep the weights before this removal.  Immediately
before the last increment $W_T>{W_{\min}}$, and consequently
\[
                  \widetilde W_T\ge qW_T>q{W_{\min}}=Bq^{U+1}.
\]
Since $W_1=B$, telescoping gives
\[
                      \sum_ta_t\le\frac{(U+1)(-\log q)}{\delta}.
\]
After division by $U$, the opening and connection cost is thus at most
\begin{align*}
 (1+\delta)D\left(1+\frac1U\right)
                      \frac{-\log(1-\delta)}{\delta}
 &\le (1+\delta)^2(1+\delta^2)D\\
 &\le(1+3\delta)D.
\end{align*}
We used $1/U\le\delta^2$,
$-\log(1-\delta)/\delta\le1+\delta$, and $\delta\le1/10$.
Capping the opening variables at one cannot increase this cost.

It remains to pay for the dummy assignments.  For an unfinished
client, let $s=U-\kappa_j\ge1$.  Since $q^{-s}\ge1+\delta s$,
we have $s q^s\le1/\delta$.  Hence its remaining penalty satisfies
\[
 \ell_j\left(1-\frac{\kappa_j}{U}\right)
    =w_jq^{-U}\frac{s q^s}{U}
    \le\frac{w_j}{\delta Uq^U}.
\]
At termination the sum of these penalties is at most
\[
             \frac{W}{\delta Uq^U}
                   \le\frac B{\delta U}\le\delta B\le3\delta D.
\]
Completed clients have no remaining demand.  The repair lemma
does not increase the total cost including dummy assignments, proving the cost
bound.

For the running time, initialize each facility's set $S_i$ and the
sums in~\eqref{eq:capped-star-test} by one scan of the clients.
During its run, $S_i$ only shrinks.  Updating its members after a
successful increment takes time proportional to the assignment
variables just increased.  Maintain $W$ by the same weight changes,
so testing the stopping condition takes constant additional time.
The total number of assignment increases is at most $nU$.
Before termination, $W>Bq^U$; by
\eqref{eq:capped-initializer-invariant} and $\mathrm{LP}\le B$,
\[
                              \lambda<q^{-U}.
\]
The scalar starts at $1/3$ and grows by $1+\delta$ after every
completed pass.  The number of passes is therefore
\[
 O\left(\frac{1+U[-\log(1-\delta)]}{\log(1+\delta)}\right)
                            =O(U+1/\delta)=O(U).
\]
This also proves termination: only finitely many successful increments
are possible, and otherwise another completed pass would eventually
violate the displayed bound on $\lambda$.

The passes cost $O(mnU)$, retaining the dual vectors costs $O(nU)$,
and penalty construction and repair cost $O(mn)$.
Find $U$ by successive comparisons to $\delta^{-2}$ in $O(U)$
operations. Computing $q^U$ by $U$ successive multiplications
fits the same bound and uses constant additional space.  The integer counts,
weights, and updates require no evaluations of logarithms.
\end{proof}

\section{Augmentation and the gain on finite instances}\label{sec:round}

We next strengthen the rounding guarantee in a way that lets us represent
each client's connection cost by a constant number of covering constraints.
Consider two facilities at nearly the same distance from a client. If both
have positive opening but only one serves the client, discretizing their
distances can change the cost of serving it. The unused opening of the other
facility also increases the chance that a nearby facility opens. We will
keep track of this benefit.

For the quadratic algorithm we merge facilities at distance zero
before computing the fractional solution, as in
\cref{sec:quadratic-rounding}. When supplied a fractional solution,
we merge its facilities and assignments before augmentation. The LP optimum is unchanged.
Summing assignments in a class and capping its total opening at one
gives a feasible solution on the cheapest representative, since no client
uses more than one unit in the class. Conversely, a solution on the
representatives uses facilities of the original instance. We retain the
original count \(m\) in~\eqref{eq:final-parameters}. In this section
all assignments and their squared terms refer to the representatives.

\subsection{Client scales and three savings}

Use the Mettu--Plaxton radii \(\hat r_i\) of
Section~\ref{sec:combinatorial-fractional}. We recall their defining
identity and specify the client scale \(\ell_j\) used here and in
Section~\ref{sec:grid} by
\begin{equation}\label{eq:metric-scale}
   \sum_j(\hat r_i-d(i,j))_+=f_i,\qquad
   \ell_j=\min_i\{d(i,j)+4\hat r_i\}.
\end{equation}
The first identity determines the radius for a paid facility, and
we use radius zero for a free one. The second definition uses four
times the radius, in place of the factor two in the earlier client
penalty. The extra distance will allow us to move assignment costs
to a grid. Store a minimizing facility \(i(j)\) for each client.
The median selection in Lemma~\ref{lem:initializer-penalties} and
a scan of the pairs take \(O(mn)\) time. The scales are 1-Lipschitz
on the clients because each function in the minimum is 1-Lipschitz.

For every feasible fractional solution,
\begin{equation}\label{eq:metric-charge}
   \sum_j x_{ij}\hat r_i\le f_i y_i+\sum_j x_{ij}d(i,j).
\end{equation}
Indeed, multiplying the positive parts in~\eqref{eq:metric-scale} by
\(y_i\) pays the sum of the differences weighted by \(x_{ij}\), since
each assignment is bounded by its opening. Consequently
\begin{equation}\label{eq:metric-total}
   \sum_j\ell_j \le \sum_{i,j}x_{ij}\bigl(d(i,j)+4\hat r_i\bigr)
                \le 4F+5C .
\end{equation}
The first inequality averages the candidates in~\eqref{eq:metric-scale}
using each client's unit assignment. The second sums
\eqref{eq:metric-charge} with multiplier four and adds the connection
cost. An optimal fractional solution therefore bounds the sum of the
scales by \(5\LP(I)\).

For a nonnegative radius \(r\), let \(B_j(r)\) consist of the
facilities within distance \(r\) of client \(j\), including the boundary.
Define
\begin{align}
 H_j&=\sum_i x_{ij}|d(i,j)-C_j|, \label{eq:metric-spread}\\
 Z_j(r)&=\sum_{i\in B_j(r)}(y_i-x_{ij}),\qquad
 X_j=\int_0^{\beta C_j}\min\{1,Z_j(r)\}\,dr .
 \label{eq:metric-excess}
\end{align}
The first definition measures the spread of the assigned distances about
their mean. The second counts unused opening in a ball, and the third
integrates this amount up to the main term in the distance bound of
Rounding~2, capping the integrand at one since a client
needs only one unit. Let \(H\) and \(X\) be the sums of \(H_j\) and
\(X_j\) over clients. Let \(\mathcal D\) consist of the clients satisfying
\begin{equation}\label{eq:metric-close}
   C_j\le\ell_j/200000 .
\end{equation}
This condition singles out clients whose mean distance is very small
compared with their scale. Let \(Q\) be the sum of \(\ell_j\) over
\(\mathcal D\). The quantities \(H,X,Q\) are needed only in the analysis.

\begin{theorem}\label{thm:round}
From any feasible fractional solution on the representative facilities,
one can obtain a nonempty set \(S\) of facilities and nearest assignments
in \(O(m^2+mn)\) expected time, with
\begin{equation}\label{eq:round-bound}
   \E\cost(S)\le
   \left(\astar-\frac{1}{500L}\right)(F+C)
       -\frac{H}{50}-\frac{X}{16}-\frac{Q}{20000}.
\end{equation}
The first two savings measure the spread of distances and the presence
of unused opening mass. The last comes from opening at most
one additional facility in each of a collection of disjoint balls.
A deterministic procedure satisfies the same cost bound in
\(O(m^2(m+n)l^{p-2})\) arithmetic operations, using Rounding~3.
Here \(l\) and \(p\) are as in \eqref{eq:det-time}.
\end{theorem}

\subsection{Three ways to add facilities}\label{sec:augmentation}

The increase in opening cost has to leave an improvement of order
\(1/L\). To specify its size, let \(t_*\) denote \(\alpha_*-1\).
Choose a rational \(t\) by the bisection in \cref{sec:sampling-details}.
It satisfies
\begin{equation}\label{eq:metric-t}
 \frac{1}{500L}\le t_*-t\le\frac{1}{480L},\qquad
 0.44\le t\le 1/2,\qquad 1.7<\beta<1.75 .
\end{equation}
The first pair of bounds uses the downward shift by \(1/(500L)\)
and a bisection interval of length at most \(1/(12000L)\).
For the lower bound on \(t\), the exponential at \(3/2\) is less
than \(9/2\), by summing through degree five and bounding the remaining
terms by \(4/3\) times the degree-six term. The increasing function
\(v\mapsto ve^{1+v}\) therefore takes a value below two at \(4/9\).
Its root for the target two is \(t_*\), so subtracting at most \(1/480\)
leaves more than \(0.44\). The upper bound uses \(\alpha_*<3/2\),
as follows from the first four terms of the exponential at \(3/2\).
The final two estimates use the bounds \(8/3<e<11/4\), obtained
from the positive series and a geometric bound on its tail.

\paragraph{Independent and grouped choices.}
The independent rule samples each facility with probability \(t y_i\).
The grouped rule separates the facilities according to their opening
amounts. Define
\[
 \mathcal H=\{i:y_i\ge1/L\},\qquad
 \mathcal L=\{i:y_i<1/L\}.
\]
The two inequalities specify complementary classes. The first contains
all openings at the cutoff. The second has total opening at most \(L\)
since it has at most \(m\) terms, each less than \(1/L\), and \(L^2\)
is at least \(m\).

Process these groups independently, ignoring any of zero mass. For a
group \(\mathcal G\) of positive mass \(Y_{\mathcal G}\), define
\[
 k_{\mathcal G}=\lfloor tY_{\mathcal G}\rfloor,\qquad
 \theta_{\mathcal G}=tY_{\mathcal G}-k_{\mathcal G}.
\]
The first quantity is the number of compulsory draws. With probability
\(\theta_{\mathcal G}\) make one extra draw. Make this decision
independently of the draws. Draw independently with replacement,
choosing facility \(i\) in the group with probability \(y_i/Y_{\mathcal G}\).
The expected number of times \(i\) is selected is \(t y_i\) by the mean
draw count. Thus for either rule the expected opening charge is \(tF\)
when we charge each selection, even a repeat.

\paragraph{Clusters of small diameter.}
Set \(\epsilon=10^{-5}\) and \(\sigma=10^{-4}\).
These constants specify the ball radius as a fraction of the client
scale and the allowed diameter as a fraction of the facility radius,
respectively. For a set \(G\) of facilities, write \(Y_G\) for its
total opening \(\sum_{i\in G}y_i\). For clients of positive scale,
form the balls \(B_j(\epsilon\ell_j)\). Among balls with opening mass
at least one half, greedily take a maximal pairwise disjoint family by
keeping each ball disjoint from those already taken. Call the selected
balls clusters. Write \(\mathcal I\) for their union and \(F_{\mathcal I}\) for the sum of
\(f_i y_i\) over \(\mathcal I\).

\begin{procedure}{Three choices of augmentation}{alg:augment}
\textbf{Input.} A feasible fractional solution on representative facilities.
\begin{enumerate}
\item Obtain \(S_0\) by Rounding~2. Choose \(t\) by~\eqref{eq:metric-t}.
\item Independently of \(S_0\), use exactly one of the following rules.
\begin{itemize}
\item With probability \(11/16\), open each \(i\) independently with
probability \(t y_i\).
\item With probability \(4/16\), use \(t\) for the draws from \(\mathcal H\)
and \(\mathcal L\) in the grouped rule above.
\item With probability \(1/16\), form the clusters. For each cluster \(G\)
let \(k_G\) be one plus the ceiling of \(tY_G\). Make \(k_G\) independent
trials of success probability \(tY_G/k_G\). If any trial succeeds, open
a cheapest member of \(G\), breaking ties in a fixed order.
Outside \(\mathcal I\), use the independent rule.
Use fresh randomness for all clusters and all outside facilities.
\end{itemize}
\item Return the union of \(S_0\) and the new openings, paying for each
facility once. Assign every client to a nearest open facility.
\end{enumerate}
\end{procedure}

Algorithm~\ref{alg:augment} gives the randomized procedure.
The deterministic one uses the same distribution over the three
rules to choose the weights for Rounding~3 and then fixes all choices
by conditional expectations.

\subsection{Distances after augmentation}
For the analysis, fix a client \(j\). For any one rule write \(p(r)\)
for the probability that no facility in \(B_j(r)\) is selected by that
rule. For a nonnegative distance \(D\), define
\[
    g(D)=\int_0^D p(r)\,dr .
\]
This integral gives the expected distance after augmentation given initial distance
\(D\), by independence from \(S_0\) and integration of the probability
that the final distance exceeds \(r\). Write \(g_{\rm ind},g_{\rm grp}\)
and \(g_{\rm cl}\) for the three choices. Let \(D_j^0\) denote the
initial distance to \(S_0\). Recall the quantity
\(T_j\) from \cref{thm:quadratic-rounding}, the sum of the squared
assignments of \(j\) times their distances. For Rounding~2,
\begin{equation}\label{eq:metric-jensen}
   \E g(D_j^0)\le g(\E D_j^0)
        \le g(\beta C_j)+\gamma C_j+T_j/1000.
\end{equation}
The first inequality is Jensen's inequality, since \(p\) is
nonincreasing. The second uses Theorem~\ref{thm:quadratic-rounding} and the
fact that \(g\) is increasing and 1-Lipschitz. Both properties follow
from the range of the probabilities in the integral.
For each rule we compare the resulting bound with the coefficient
\(h(t)=1+(\beta-1)e^{-t}\).
This is the coefficient obtained by integrating the chord bound for
the probability of missing a ball.

\begin{lemma}[Failure probability within one group]
\label[lemma]{lem:group-failure}
Suppose a group $\mathcal G$ has total opening amount $Y>0$, of which
an amount $a\in[0,Y]$ lies at distance at most $r$ from a client.
The probability that no draw selects a facility at distance at most
$r$ is at most
\[
 \exp\!\left(-ta-\frac{t^2a^2}{2\max\{1,Y\}}\right).
\]
\end{lemma}
\begin{proof}
Write $k=\lfloor tY\rfloor$ and $\theta=tY-k$.  Each draw selects
a facility at distance at most $r$ with probability $a/Y$.
Thus the probability
in question is exactly
\[
 (1-a/Y)^k(1-\theta a/Y).
\]
We use $(1-a/Y)^0=1$, including when $a=Y$.
If this probability is zero, the result holds.  When $k=0$, the first
factor is absent, so the argument also covers $a=Y$ and $k=0$.
For the remaining nonzero factors,
$\log(1-u)\le-u-u^2/2$ gives
\[
 \log\bigl((1-a/Y)^k(1-\theta a/Y)\bigr)
 \le-ta-\frac{(k+\theta^2)a^2}{2Y^2}.
\]
Cauchy--Schwarz gives $k+\theta^2\ge(tY)^2/(k+1)$.
For $Y<1$ one has $k=0$; for $1\le Y<2$ one again has $k=0$;
and for $Y\ge2$ one has $k+1\le Y/2+1\le Y$.
Thus $k+1\le\max\{1,Y\}$ in all cases, proving the claim.
\end{proof}

For a fixed client and distance $r$, define
\[
 \Lambda(r)=\sum_{i:d(i,j)\le r}x_{ij},\qquad
 B_y(r)=\sum_{i:d(i,j)\le r}x_{ij}y_i,
\]
and let $a_{\mathcal H}(r),a_{\mathcal L}(r)$ be the two groups'
contributions to $\Lambda(r)$.  Put
\[
 J(r)=\sum_{\mathcal G\in\{\mathcal H,\mathcal L\}:
                          Y_{\mathcal G}>0}
          \frac{a_{\mathcal G}(r)^2}{\max\{1,Y_{\mathcal G}\}}.
\]
Let $p_{\rm ind}(r)$ and $p_{\rm grp}(r)$ be the probabilities that
no facility at distance at most $r$ is selected under the two
alternatives, respectively.  These probabilities use every facility
with $y_i>0$, including facilities with $x_{ij}=0$.

Here \(\Lambda\) is the assigned mass in a ball, \(B_y\) weights it
by the individual openings, and \(J\) uses the squared contributions
from the two groups. Both \(B_y\) and \(J\) lie in the unit interval
since the total assigned mass is one and each denominator in \(J\)
is at least one.

\begin{lemma}[Two bounds on the probability of missing a ball]\label[lemma]{lem:two-improvements}
Suppressing the radius on the right, we obtain
\begin{align}
 p_{\rm ind}(r)&\le 1-(1-e^{-t})\Lambda
   -0.055\Lambda(1-\Lambda)-0.05B_y-0.15\min\{1,Z_j\},
   \label{eq:metric-ind}\\
 p_{\rm grp}(r)&\le 1-(1-e^{-t})\Lambda
   -0.055\Lambda(1-\Lambda)-0.05J.
   \label{eq:metric-grp}
\end{align}
The first bound keeps the contribution from unused openings and the
second measures the effect of a prescribed number of draws.
\end{lemma}
\begin{proof}
For the independent rule,
\[
 p_{\rm ind}(r)
 =\prod_{i\in B_j(r)}(1-ty_i)
 \le \exp(-t\Lambda-t^2 B_y/2)\exp(-t Z_j).
\]
Independence gives the product. The logarithm of each factor is at
most \(-t y_i-t^2y_i^2/2\) by the series for the logarithm. Inside
the ball the sum of openings is \(\Lambda+Z_j\) and the sum of their
squares dominates \(B_y\), since each assignment is bounded by its
opening. For the grouped rule,
\[
             p_{\rm grp}(r)\le\exp(-t\Lambda-t^2J/2).
\]
Multiply the two independent bounds from \cref{lem:group-failure}
and decrease the opening mass in each ball to its assigned mass.
This can only increase the exponential.
To check the constants in both bounds, take \(u,z\) in the unit interval.
Then
\[
 e^{-tu}\le 1-(1-e^{-t})u-0.055u(1-u),\qquad
 e^{-tu}(1-e^{-t^2z/2})\ge 0.05z .
\]
For the first inequality the second derivative of the exponential in
\(u\) is at least \(0.6(0.44)^2\) by~\eqref{eq:metric-t} and the
lower bound on \(e^{-1/2}\) of \(3/5\), since \(e\) is below \(11/4\).
Subtracting \(0.055u^2\) therefore leaves a convex function, which lies
below its chord. For the second, integrate \(e^{-v}\) from zero to
\(t^2z/2\) in the parenthesis. The interval ends by \(1/8\), so the
coefficient of \(z\) is at least \(0.6(7/8)(0.44)^2/2\).
Finally
\[
 e^{-t\Lambda-t^2B_y/2}(1-e^{-tZ_j})\ge 0.15\min\{1,Z_j\}.
\]
The first factor is at least \(0.6(7/8)\). Concavity up to one and
monotonicity thereafter bound the second below by the truncated argument
times \(1-e^{-t}\), whose value is at least \(0.44/1.44\) by the linear
lower bound on \(e^t\).

\end{proof}

\subsection{A uniform saving and two additional terms}

The gain from the two groups is particularly useful when most of a
client's assignment is spread over many facilities. Let \(a\) and \(b\)
denote the contributions to \(\Lambda(r)\) of \(\mathcal H\) and
\(\mathcal L\), respectively. Then
\begin{equation}\label{eq:metric-square}
    2B_y(r)+J(r)\ge \frac{2a+b^2}{L}\ge\frac{\Lambda(r)^2}{L}.
\end{equation}
The first bound uses the opening threshold \(1/L\) in \(\mathcal H\)
and the upper bound \(L\) on total opening in \(\mathcal L\). For the second, the difference
between the two numerators is \(a(2-a-2b)\), which is nonnegative
since the total assignment is one.

For the rest of this calculation write \(D\) for \(\beta C_j\).
Let \(E\) denote
the assigned distance beyond \(D\), namely
\(\sum_i x_{ij}(d(i,j)-D)_+\). Write \(G,B_D,J_D\) for the integrals
of \(\Lambda(1-\Lambda),B_y,J\), respectively, from zero to \(D\).
Then
\begin{equation}\label{eq:metric-uniform}
 2B_D+J_D\ge \frac{1}{L}\int_0^D\Lambda(r)^2\,dr
           \ge \frac{0.28 C_j}{L}.
\end{equation}
The first step integrates~\eqref{eq:metric-square}. For the second,
the integral of \(\Lambda\) is at least \((\beta-1)C_j\), by counting
the length above each assigned distance up to \(D\). For positive \(C_j\),
Cauchy--Schwarz bounds the integral of the square below by the square
of that lower bound divided by \(D\). The numerical coefficient follows
from \(0.7^2/1.75\) using~\eqref{eq:metric-t}. For zero \(C_j\)
all three integrals vanish.

To pay for the error of Rounding~2 and Rounding~3 we will use
\begin{equation}\label{eq:metric-variation}
       H_j\le 2(E+G),\qquad T_j\le 3(E+G+B_D).
\end{equation}
For the first bound, draw two independent distances with probabilities
\(x_{ij}\). Jensen's inequality bounds \(H_j\) by their expected
absolute difference. Truncating both at \(D\) changes the expectation
by at most \(2E\). The truncated difference has expectation \(2G\)
by integrating the probability that a radius separates the draws.

For the second bound, let \(s_j\) denote the sum of the squares of
the assignments of client \(j\). Then
\[
 T_j\le C_j s_j+H_j/2,\qquad
 B_D\ge(\beta-1)C_j s_j-H_j/2.
\]
The first inequality expands each distance about its mean, discards
negative deviations and bounds squared assignments by assignments on
the positive deviations. The positive deviations have total weighted
mass \(H_j/2\), since the weighted mean deviation is zero. The second
inequality follows by integrating \(B_y\), which contributes at least
\(x_{ij}^2(D-d(i,j))_+\) from each facility, and again paying only
for the positive deviations. Eliminate \(C_j s_j\) using
\(1/(\beta-1)\) at most \(3/2\) from \eqref{eq:metric-t}. The result
is at most \(1.5B_D+1.25H_j\), which gives the claimed bound by the
first inequality in \eqref{eq:metric-variation}.

\begin{lemma}\label[lemma]{lem:metric-mixture}
For the first two terms of the mixture in Algorithm~\ref{alg:augment},
\[
 \frac{11}{16}g_{\rm ind}(D)+\frac4{16}g_{\rm grp}(D)
 \le \frac{15}{16}h(t)C_j-\frac{0.0035 C_j}{L}
             -0.002T_j-0.0225H_j-0.10X_j .
\]
The uniform saving uses~\eqref{eq:metric-uniform}. The other terms use
the variation bounds~\eqref{eq:metric-variation} and unused opening.
\end{lemma}
\begin{proof}
Integrate~\eqref{eq:metric-ind} and~\eqref{eq:metric-grp} with the stated
weights. The common chord integrates to
\(h(t)C_j-(1-e^{-t})E\), since the integral of \(\Lambda\) is
\(D-C_j+E\) by summing the lengths above the assigned distances. The coefficients saved on
\(E,G,B_D,J_D,X_j\), in that order, are at least
\[
 \frac{15}{16}\,0.30,\qquad
 \frac{15}{16}\,0.055,\qquad
 \frac{11}{16}\,0.05,\qquad
 \frac4{16}\,0.05,\qquad
 \frac{11}{16}\,0.15 .
\]
Here the coefficient on \(E\) uses the lower bound on \(1-e^{-t}\)
proved above. Reserve \(0.006(E+G+B_D)\) to pay for \(0.002T_j\)
by~\eqref{eq:metric-variation}. The remaining coefficients of
\(B_D,J_D\) are \(0.028375\) and \(0.0125\), respectively. They
give at least \(0.0125(2B_D+J_D)\), which pays for \(0.0035 C_j/L\)
by~\eqref{eq:metric-uniform}.
At least \(0.045\) remains on each of \(E,G\), paying for
\(0.0225H_j\) by the first inequality in~\eqref{eq:metric-variation}.
The last displayed coefficient exceeds \(0.10\).
\end{proof}

\subsection{Clusters of nearby facilities}

To save a fixed fraction of \(Q\) we need to save opening cost, since
the clients in \(\mathcal D\) may have zero connection cost. Each such
client has substantial opening nearby. We show that even when many of
their balls intersect, the selected clusters account for enough opening
cost to pay for all of them.

\begin{lemma}\label[lemma]{lem:metric-clusters}
Every cluster has diameter at most \(\sigma\hat r_i\) for each of its
members \(i\). Moreover,
\[
  F_{\mathcal I}\ge Q/10 .
\]
For this bound we charge each positive-scale client in \(\mathcal D\)
to one selected cluster and use the defining radius identity at every
facility in that cluster.
\end{lemma}
\begin{proof}
Consider the cluster selected at client \(k\). Its diameter is at most
\(2\epsilon\ell_k\) by the triangle inequality. Each facility \(i\)
in it satisfies
\[
   \hat r_i\ge (1-\epsilon)\ell_k/4 .
\]
This follows by substituting the bound on \(d(i,k)\) into
\eqref{eq:metric-scale}. The diameter claim follows since
\(8\epsilon/(1-\epsilon)\) is smaller than \(\sigma\).

For a positive-scale client \(j\) in \(\mathcal D\), the ball
\(B_j(\epsilon\ell_j)\) contains at least half of its assignment by
Markov's inequality and~\eqref{eq:metric-close}. Its opening mass
is therefore at least one half. By maximality, this ball intersects
a selected ball, possibly itself. Charge \(j\) to one such cluster,
say the one selected at \(k\). Then
\[
 d(j,k)\le\epsilon(\ell_j+\ell_k),\qquad
 \ell_k\le\frac{1+\epsilon}{1-\epsilon}\ell_j .
\]
The first bound follows by routing through a common facility. The second
uses the Lipschitz property of the scales and rearranges the first
bound. Every facility \(i\) in the selected cluster therefore satisfies
\[
 d(i,j)\le 4\epsilon\ell_j,\qquad
 \hat r_i-d(i,j)\ge\frac{\ell_j-5d(i,j)}4\ge\frac{\ell_j}5 .
\]
The distance bound adds the cluster radius to the bound on \(d(j,k)\)
and substitutes the ratio of scales. The next step uses the candidate
\(i\) in~\eqref{eq:metric-scale}, and the last one substitutes the
distance bound and the value of \(\epsilon\).
In the sum of the radius identities weighted by \(y_i\) over \(\mathcal I\),
the terms of this client on its chosen cluster contribute at least
\(\ell_j/10\), since the cluster has mass at least one half.
Each client is charged once and all other terms are nonnegative.
\end{proof}

The next estimate accounts for the cost of serving clients from a
cheapest member of a cluster. We indicate the dependence of the
connection function on the client by \(g_{{\rm cl},j}\).

\begin{lemma}\label[lemma]{lem:metric-cluster-cost}
Let \(F_{\rm cl}\) be the opening cost selected by the cluster rule,
including any facilities already in \(S_0\). Then
\[
  \E F_{\rm cl}+\sum_j g_{{\rm cl},j}(\beta C_j)
  \le tF+h(t)C-(0.01-\sigma)F_{\mathcal I}+3\sigma H .
\]
The rule saves opening cost by making at most one purchase in a cluster.
Its probability of missing a cluster falls below the exponential bound
for the same total opening mass. The gain helps pay for moving assignments
within the cluster.
\end{lemma}

\begin{proof}
Fix a cluster and write \(Y\) for its opening mass, \(k\) for its number
of trials, and \(z\) for the success probability \(tY/k\). We have
\begin{equation}\label{eq:metric-no-buy}
 (1-z)^k \le \exp\bigl(-tY-t^2Y^2/(2k)\bigr)
          \le \exp\bigl(-(t+0.01)Y\bigr).
\end{equation}
The first inequality uses the first two terms of the series for
\(\log(1-z)\). The second uses~\eqref{eq:metric-t} and the fact that
\(k\) is at most \(tY+2\), hence at most \(4.5Y\) because \(Y\) is
at least one half. At the same time,
\begin{equation}\label{eq:metric-buy}
 tY-\bigl[1-(1-z)^k\bigr]
   =z\sum_{q=0}^{k-1}\bigl[1-(1-z)^q\bigr]\ge 0.01Y .
\end{equation}
The equality expands the purchase probability as a geometric sum over
the \(k\) trials. For the inequality, at least a third of the indices
are at least \(k/2\) because there are at least two trials. At each
such index \(q\), the product \(qz\) is at least \(0.1\), so the bracket
is at least \(1-e^{-0.1}\), which is at least \(1/11\) by the linear
lower bound on the exponential. This gives at least \(tY/33\).
The cheapest cost in each cluster is at most the average cost weighted
by its openings. Multiplying this average by the purchase probability
of at most \((t-0.01)Y\) and summing gives a total expected opening
cost at most \(tF-0.01 F_{\mathcal I}\), including the independent openings outside \(\mathcal I\).

For a fixed \(j\), temporarily move all its assignment in each cluster
to the member chosen for purchase there. Write \(d_i\) for \(d(i,j)\)
and \(d_i'\) for the distance after this change, leaving distances
outside \(\mathcal I\) unchanged. Let \(\Lambda'(r)\) be the assigned mass
within \(r\) using the changed distances and \(\Lambda'_{\mathcal I}(r)\) the part
coming from \(\mathcal I\). The cluster rule's failure probability satisfies
\[
 p_{\rm cl}(r)\le e^{-t\Lambda'(r)-0.01\Lambda'_{\mathcal I}(r)}
       \le 1-(1-e^{-t})\Lambda'(r)-0.005\Lambda'_{\mathcal I}(r).
\]
For the first inequality, each cluster whose chosen member is in range
contributes the factor in~\eqref{eq:metric-no-buy}. Its total opening
is at least its total assignment to \(j\). Outside \(\mathcal I\) apply the
independent product bound, and multiply by independence. For the second
inequality use the chord for the first exponential factor and retain
the saving from the second. The latter has coefficient at least
\(e^{-t}(1-e^{-0.01})\), greater than \(0.005\) since \(e^{-t}\)
is at least \(0.6\) and \(1-e^{-0.01}\) is at least \(1/101\).

Integrating to \(D\), again denoting \(\beta C_j\), gives
\[
 g_{{\rm cl},j}(D)
 \le h(t)C_j-0.005\sum_{i\in \mathcal I}x_{ij}(D-d_i)_+
                 +\sigma\sum_{i\in \mathcal I}x_{ij}\hat r_i .
\]
Indeed, the integral of the assigned mass inside a ball counts
\((D-d_i')_+\) for each unit. Restoring \(d_i\) changes each such term
by at most \(\sigma\hat r_i\) by Lemma~\ref{lem:metric-clusters}.
The two coefficients on a moved unit sum to at most one, and the
original chord integral is at most \(h(t)C_j\).

Summing the last term over clients costs at most
\(\sigma F_{\mathcal I}+\sigma\sum_{i\in \mathcal I,j}x_{ij}d(i,j)\) by~\eqref{eq:metric-charge}.
For each distance \(d_i\),
\[
    d_i\le 2(D-d_i)_+ +3|d_i-C_j|.
\]
To see this, the sum of the positive part and the absolute deviation
is at least \(D-C_j\), which is at least two thirds of \(C_j\) by
\eqref{eq:metric-t}. Bound \(d_i\) by \(C_j\) plus its absolute
deviation. Since \(2\sigma\) is smaller than \(0.005\), the gain on
the positive parts pays for their entire contribution. Adding the
opening estimate proves the claim.
\end{proof}

\subsection{The common bound for both rounding procedures}
\label{sec:common-augmentation}

For each client \(j\), let \(g_j\) be the average of its three distance
functions with the probabilities in Algorithm~\ref{alg:augment}. To bound the
extra opening cost, charge each independent purchase and each grouped
draw in full, even if the same facility is selected twice or already
open. For a cluster charge one purchase if any trial succeeds. Let
\(\overline F\) denote the expectation of this charge over the
augmentation alone, and let \(T\) be the sum of the \(T_j\)'s. We first bound the quantity
\begin{equation}\label{eq:common-objective}
     \mathcal B=F+\overline F+\sum_jg_j(\beta C_j)+T/1000+2\gamma C .
\end{equation}
The definition includes the two opening charges, the mean connection
estimate, the error from independent deletions and an allowance for
rational approximations. The allowance covers either procedure.

\begin{lemma}\label[lemma]{lem:common-augmentation}
For every feasible fractional solution,
\[
 \mathcal B\le
 \left(\alpha_*-\frac{1}{500L}\right)(F+C)
               -\frac{H}{50}-\frac{X}{16}-\frac{Q}{20000}.
\]
The same three savings as in \eqref{eq:round-bound} hold before the
initial integral solution has been chosen.
\end{lemma}
\begin{proof}
The first two rules each add expected charge \(tF\).
Combining \cref{lem:metric-mixture,lem:metric-cluster-cost} gives
\begin{align*}
 \mathcal B
 &\le (1+t)F+\left(h(t)-\frac{0.0035}{L}+2\gamma\right)C\\
 &\hspace{1.8em}
      -\left(0.0225-\frac{3\sigma}{16}\right)H
      -0.10X-\frac{0.01-\sigma}{16}F_{\mathcal I}.
\end{align*}
The first lemma already includes its two probabilities. The second
has weight \(1/16\). The saving \(0.002T\) pays the charge \(T/1000\)
and we discard the rest. The coefficient saved on \(H\) exceeds
\(1/50\), that on \(X\) exceeds \(1/16\), and the last term saves at
least \(Q/20000\) by \cref{lem:metric-clusters} and the choice of
\(\sigma\).

It remains to balance the two leading coefficients. We have
\[
  1+t\le\alpha_*-\frac{1}{500L},\qquad
  h(t)\le\alpha_*+\frac{0.6}{480L}.
\]
The first inequality uses the lower bound on the shift in
\eqref{eq:metric-t}. For the second, \(h\) takes the value \(\alpha_*\)
at \(t_*\) by the threshold equation. The magnitude of its derivative
between \(t\) and \(t_*\) is at most \(0.75/1.44\), less than \(0.6\),
by \eqref{eq:metric-t} and the linear lower bound on the exponential.
Use the mean value theorem and the upper bound on the shift.
Subtracting \(0.6/480\) and \(2\cdot10^{-6}\) from \(0.0035\) leaves
\(0.002248\), more than \(1/500\). This proves the lemma.
\end{proof}

\begin{proof}[Randomized part of \cref{thm:round}]
Rounding~2 pays at most \(F\) in expected opening cost by
\cref{thm:quadratic-rounding}. Independence allows us to apply
\eqref{eq:metric-jensen} to each rule and average. The expected
cost is therefore at most \(\mathcal B\), even with \(\gamma C\)
to spare. Apply \cref{lem:common-augmentation}.

Rounding~2 uses \(O(m^2+mn)\) expected time. The independent rule
requires one coin per facility. The two groups make at most \(tm+2\)
draws because their combined mass is at most \(m\). Each draw can
scan the facilities, using successive conditional probabilities to
select a location. Compute integer trial counts by successive
comparisons. To construct clusters, scan the facilities for each
client and mark members of accepted balls. The marks suffice to test
disjointness. There are \(O(m)\) cluster trials by disjointness
and the bound \(m\) on total opening mass. The rational coins and
the calculation of \(t\) are covered by \cref{sec:sampling-details}.
One final scan produces nearest assignments. These costs give the
asserted time, including fair bits.
\end{proof}

\subsection{Derandomizing the same augmentation}\label{sec:deterministic-augmentation}

The deterministic algorithm has to choose the initial open set before
making the augmentation choices. A supporting line to the expected
connection function specifies exactly which distances the initial
rounding should minimize. The function is concave and piecewise linear:
its slope at any distance from the right is the probability of missing
the corresponding closed ball. All slopes are rational. We give the
computation below.

Let \(b\) be a rational upper bound on \(\beta\) with error at most
\(\gamma\), obtained by enclosing \(2/e\) via the series for the
exponential. For each client let \(w_j\) be the right derivative of
\(g_j\) at \(b C_j\). For a nonnegative initial distance \(D\),
\[
 0\le w_j\le1,\qquad g_j(D)\le g_j(bC_j)+w_j(D-bC_j).
\]
The slope lies in the unit interval because it is a probability.
The affine upper bound follows by concavity, including at a breakpoint.

\begin{procedure}{Deterministic rounding and augmentation}{alg:det-augment}
\textbf{Input.} A feasible fractional solution after merging.
\begin{enumerate}
\item Construct the groups and clusters as for Algorithm~\ref{alg:augment}.
Compute the slopes \(w_j\) for the full mixture.
\item Use Rounding~3 with these weights and accuracy \(\gamma\) to obtain
the initial set \(S_0\).
\item Fix the augmentation rule by minimizing conditional expected
charge plus connection cost. For the grouped rule first fix the
draw counts of all positive-mass groups jointly and then the location of each draw. For the independent
and cluster rules fix each purchase in turn. At each choice minimize
over outcomes of positive conditional probability.
\item Return \(S_0\) together with the selected facilities and the
nearest assignments in their union.
\end{enumerate}
\end{procedure}

\begin{proof}[Deterministic part of \cref{thm:round}]\label{proof:det-aug}
Let \(F_0\) and \(D_j^0\) be the opening cost and client distances of
the set returned by Rounding~3. Before fixing any augmentation choices,
\begin{align*}
 F_0+\overline F+\sum_j g_j(D_j^0)
 &\le F+\overline F+\sum_j g_j(bC_j)
       +\sum_j w_j\bigl(T_j/1000+\gamma C_j-(b-\beta)C_j\bigr)\\
 &\le \mathcal B .
\end{align*}
The first inequality sums the supporting lines and substitutes the
weighted bound of \cref{lem:weighted-deterministic-rounding}. For the
second, discard the nonpositive term involving \(b-\beta\), bound
the remaining weights by one, and use the 1-Lipschitz property to
pay at most \(\gamma C\) for evaluating the functions at the rational
upper estimate. Each decision in Algorithm~\ref{alg:det-augment} can only
decrease the conditional expectation because the current value is a
weighted average of its possible successors. The final charge covers
the cost of all distinct facilities selected. This proves the desired
bound by \cref{lem:common-augmentation}.

\paragraph{Computing all choices for one draw.}
For each client, sort the distances to all facilities, grouping ties.
On each resulting interval the probability of missing the ball is
constant. At a distance in this interval, each undecided independent
purchase inside the ball contributes its failure probability to the
product. Each cluster can be treated as a single independent purchase
of its cheapest facility, with failure probability \((1-z)^k\) in the
notation of \cref{lem:metric-cluster-cost}. Use every facility,
including a cluster representative with zero fractional opening.
A facility already chosen inside the ball makes the probability zero.

For either group \(\mathcal G\) of positive mass, let
\(c_{\mathcal G}(r)\) denote its opening mass in the ball of radius
\(r\). For \(a\) remaining draws its contribution is
\[
                 (1-c_{\mathcal G}(r)/Y_{\mathcal G})^a.
\]
This is the product of the miss probabilities of the remaining
independent draws, with the empty product equal to one. Before the
draw counts are fixed, average over their at most four possibilities.
Precompute the powers for all counts and distance intervals by
successive multiplication. This costs \(O(nm^2)\) time. The same
intervals give the required initial slopes at \(bC_j\) by comparisons.
All these calculations use rational arithmetic.

There is no need to scan the intervals anew for each possible
location of a draw. Set this draw aside. For client \(j\) write
\(p_j^-(r)\) for the failure probability from the other draws and
all facilities already fixed, including \(S_0\). If the current
draw selects \(i\), the expected connection cost of \(j\) becomes
\[
                        \int_0^{d(i,j)} p_j^-(r)\,dr .
\]
The selected facility cuts the integral off at its distance. All
\(m\) possible values for one client are prefix integrals of the same
function. They take one scan in distance order, with constant work
per interval from the precomputed powers. Sum over clients, add
the opening charge of each candidate, and include the common
expected charge of the remaining draws. All candidates are thus
evaluated in \(O(mn)\) time per draw. The independent and cluster
rules have only two possibilities per decision. A scan can maintain
their products using prefix multiplication over the sorted distances
of undecided facilities and the closest fixed distance. Each such
decision also takes \(O(mn)\) time. There are \(O(m)\) decisions,
so augmentation, including the initial slopes, takes \(O(m^2n)\)
operations. Rounding~3 takes \(O(m^2(m+n)l^{p-2})\) time by
\eqref{eq:matrix-time}. The Taylor term fits this bound since
\(1/\gamma\) grows only as the square root of \(m\).
Since \(p>2\) and \(l\ge1\), this bound also covers augmentation.
\end{proof}

\section{A constant number of covering constraints per client}\label{sec:grid}

We now construct an objective in the opening variables alone. The useful
feature of the construction is that it has two comparison directions.
An optimum fractional assignment can be transferred to the new objective
without increasing its cost. In the other direction, a solution of the
new problem can underestimate the true cost. We show that the entire
underestimate is paid for by the three savings in
Theorem~\ref{thm:round}.

We use one variable \(y_i\) in the unit interval for each representative
facility \(i\). For a matrix \(A\) with rows indexed by \(a\) and columns
by \(i\), and positive row weights \(w_a\), write
\begin{equation}\label{eq:grid-objective}
   \pref(y)=\sum_i f_i y_i+\sum_a w_a(1-(Ay)_a)_+,\qquad
   \wtotal=\sum_a w_a .
\end{equation}
The first definition charges the opening cost and a linear penalty for
the shortfall in each covering constraint. The second is the total weight
used to normalize the penalties.

\begin{theorem}\label{thm:grid}
In \(O(mn)\) time after merging the facilities, one can construct
\(A,w\) with at most \(1700n\) rows, at most \(m\) columns, and every
positive entry of \(A\) in \([1/2,1]\), such that
\begin{equation}\label{eq:grid-compare}
     \min_y\pref(y)\le\LP(I),\qquad \wtotal\le15\LP(I) .
\end{equation}
The first comparison uses a split of each assignment preserving its mean
distance. The second uses the bound on client scales in~\eqref{eq:metric-total}.
From any vector \(y\) in the unit box we can produce a nonempty solution
\(S\) with nearest assignments in \(O(m^2+mn)\) expected time and
\begin{equation}\label{eq:grid-round}
      \E\cost(S)\le\left(\astar-\frac{1}{500L}\right)\pref(y).
\end{equation}
This bound follows by restoring feasibility at the original distances
and applying Theorem~\ref{thm:round} with an explicit bound on the cost
of the restoration.
\end{theorem}

\subsection{Splitting the supply on an edge}

We retain the scales and minimizing facilities from~\eqref{eq:metric-scale}.
A client of zero scale has a free facility at distance zero. Such a client
needs no rows, and we will open all free facilities when restoring
feasibility. For each other client \(j\), use a grid starting at zero.
The interval lengths grow geometrically so that the grid is fine at
small distances without requiring many levels at larger distances.
Define the relative step \(s\), shift \(\tau_j\), and levels \(g_{j,k}\)
for nonnegative integers \(k\) by
\begin{equation}\label{eq:grid-levels}
  s=\frac1{100},\qquad \tau_j=\frac{\ell_j}{4000000},\qquad
  g_{j,0}=0,\qquad g_{j,k+1}=g_{j,k}+s(g_{j,k}+\tau_j).
\end{equation}
The step sets the growth rate, and the shift is one twentieth of the
threshold in~\eqref{eq:metric-close}. Starting at zero and adding the
prescribed interval length at each step multiplies the shifted distance
by \(1+s\).

Let \(b\) be the first index at which the level reaches or exceeds
\(2\ell_j\). It is the same for all positive-scale clients, since the
shifted level is \((1+s)^k\tau_j\). We use one extra level after \(b\).
In particular,
\begin{equation}\label{eq:grid-size}
   b\le1700,\qquad 2\ell_j\le g_{j,b}<2.03\ell_j .
\end{equation}
For the first bound, the first four binomial terms give more than \(2.6\)
for the hundredth power of \(1.01\), and the seventeenth power of
\(2.6\) exceeds \(8000001\). This proves the index bound by the formula
for the shifted level. The lower distance bound is the stopping rule.
Applying~\eqref{eq:grid-levels} to the preceding level, which lies
below \(2\ell_j\), gives the upper distance bound.

Fix such a client and suppress \(j\) on the grid levels. A facility
offers this client \(y_i\) units of supply. A distance \(d(i,j)\) in
the interval \([g_k,g_{k+1})\) below \(g_b\) is represented by two
parts, one at \(g_k\) and the other at \(g_{k+2}\). Write
\begin{equation}\label{eq:grid-fraction}
    \theta_{ij}=\frac{d(i,j)-g_k}{g_{k+2}-g_k}<\frac12 .
\end{equation}
The fraction on the right of the equality is the unique proportion
at the upper level giving mean \(d(i,j)\). The inequality holds because
the numerator is smaller than the first interval length and the second
interval is longer. Using the level two steps ahead ensures that at
least half the supply is present at the lower level. With adjacent
levels this proportion could be arbitrarily small.

Offer the remaining proportion at the lower level. Omit facilities at
distance \(g_b\) or greater from this client and allow one unit from
a private dummy facility at distance \(g_b\) with zero opening cost.
A part above \(g_b\) can never be necessary. All the split distances
are used only to construct and analyze the objective. The metric
rounding algorithm always sees the original distances.

\begin{procedure}{Constructing the covering constraints}{alg:grid}
\textbf{Input.} The representative facilities, clients, costs and distances.
\begin{enumerate}
\item Compute the radii, scales and minimizing facilities in
\eqref{eq:metric-scale}. For each positive-scale client \(j\), compute
its levels through index \(b+1\) and the two parts of each retained edge
by~\eqref{eq:grid-fraction}.
\item For each of the first \(b\) intervals of \(j\), create a row
indexed by the client and interval. Use the interval length as its
weight. In column \(i\), enter the proportion of the supply of facility
\(i\) at or below the left endpoint. Enter zero on omitted edges.
\item Return the rows, weights, and the original opening costs.
Retain the scales and minimizing facilities for the repair.
\end{enumerate}
\end{procedure}

Each positive coefficient is either a lower proportion or one, giving
the entry bound in Theorem~\ref{thm:grid}. The row count follows
from~\eqref{eq:grid-size}. Scanning the levels costs a constant number
of operations per pair. The weights for client \(j\) sum to \(g_{j,b}\)
by telescoping. This is at most three times its scale, so
\eqref{eq:metric-total} proves the weight bound in~\eqref{eq:grid-compare}.

Let \(P_j(y)\) denote the total penalty in the rows of client \(j\),
zero if there are no such rows. For positive scale it is exactly the
cost of a cheapest unit of split supply, including the dummy option.
Indeed, a row's positive shortfall is the least amount of the unit that
must be bought strictly above its left endpoint. Buying in increasing
order attains these bounds simultaneously. Each purchased part pays the
sum of the interval lengths below its level, proving the identity.

Given any feasible solution of~\eqref{eq:standard-lp}, split each
assignment on a retained edge in the same proportions as the supply.
The resulting cost on that edge is unchanged by~\eqref{eq:grid-fraction}.
Use the dummy facility for omitted assignments and for any parts above
its level. This can only reduce cost. Taking the cheapest unit and then
using an optimal LP solution proves the first part of~\eqref{eq:grid-compare}.

\subsection{Restoring feasibility in the original metric}

The repair of Lemma~\ref{lem:initializer-penalties} still works after
the split because of the larger multiplier in~\eqref{eq:metric-scale}.
For use in both the repair and the cost comparison put
\begin{equation}\label{eq:grid-move}
   \delta=s(2+s)=0.0201,\qquad
   g_{k+2}-g_k=\delta(g_k+\tau_j).
\end{equation}
The definition of \(\delta\) adds the two successive relative steps,
and the numerical value substitutes \(s\) from~\eqref{eq:grid-levels}.
The last equality follows by applying the recurrence twice, again
suppressing \(j\) on the levels. By~\eqref{eq:grid-size}, either part
of a retained edge is displaced by at most \(0.05\ell_j\).

\begin{procedure}{Repairing an opening vector}{alg:repair}
\textbf{Input.} The instance, a vector \(y\) in the unit box and the
minimizers and scales in~\eqref{eq:metric-scale}.
\begin{enumerate}
\item Fully open free facilities. Set \(a_j\) to the total opening in \(B_j(\ell_j)\) for each \(j\).
\item Group clients by minimizing facility \(i\). For each group,
choose \(j\) minimizing the current \(a_j\). If \(a_j<1\), add
\(1-a_j\) to the opening at \(i\) and update all affected totals.
\item With the new openings \(y'\), assign each client a cheapest unit
at the original distances. Return these assignments \(x'\) and \(y'\).
\end{enumerate}
\end{procedure}

\begin{lemma}\label[lemma]{lem:grid-repair}
Algorithm~\ref{alg:repair} runs in \(O(mn)\) time and returns a feasible
fractional solution with
\[
    \pref(y')\le\pref(y).
\]
Each paid increase saves at least its cost in the split assignment
objective. Moreover, after repair a cheapest split unit can be taken
without the dummy facility for every positive-scale client.
\end{lemma}

\begin{proof}
Opening free facilities cannot increase the objective. Consider an
increase at \(i\) and let \(\eta\) be the positive deficit of the chosen
client \(j\). Since \(i\) is in the ball of each member of its group,
the increase keeps its opening at most one and brings every member's
total to at least one. Other totals never decrease. Thus the output
assignments exist, and the largest distance used for any \(j\) is at
most \(\ell_j\). Even after splitting, this unit uses levels at most
\(1.05\ell_j\), below the dummy distance for positive scale.
This proves the assertion about the dummy facility.

For the objective, consider any client \(h\) strictly within radius
\(\hat r_i\) of the increased facility \(i\). Write \(v\) for
\(\ell_j-d(j,h)\). We have
\[
   \ell_h\ge v\ge4\hat r_i-d(i,h)>0,\qquad \ell_h\le5\hat r_i .
\]
The first bound is the Lipschitz property. The second uses the minimizing
facility \(i\) in~\eqref{eq:metric-scale} and the triangle inequality.
Positivity follows from the choice of \(h\), and using \(i\) as a
candidate for \(h\) gives the upper bound.

Every facility at original distance less than \(v\) from \(h\) is
counted in \(a_j\) by the triangle inequality. Before the increase their
total supply is at most \(1-\eta\). Thus at least \(\eta\) of a cheapest
split unit at \(h\) costs at least \(v-0.05\ell_h\) per unit, including
any dummy assignment. The new supply lies on a retained edge and costs
at most \(d(i,h)+0.05\ell_h\) per unit. The per-unit saving is at least
\[
 v-d(i,h)-0.1\ell_h
       \ge 4\hat r_i-2d(i,h)-0.5\hat r_i
       \ge 2(\hat r_i-d(i,h)).
\]
The first inequality substitutes the lower bound on \(v\) and the upper
bound on \(\ell_h\). The second drops \(1.5\hat r_i\).
All these clients can use the increase simultaneously, since each has
its own supply bound. Summing over them saves at least \(2\eta f_i\)
by~\eqref{eq:metric-scale}, more than the opening charge \(\eta f_i\).
Other clients can keep their assignments.

Initialization takes \(O(mn)\) time. The group minima cost \(O(n)\)
in total, and at most \(m\) increases each take one scan of the clients.
Weighted selection at each client finds the last distance needed to
obtain one unit in linear time in the number of facilities. Fill the
remaining demand at that distance, breaking ties arbitrarily. The
split assignments are used only in the proof.
\end{proof}

\subsection{Paying for the change of distances}

We compare two ways of buying a unit at a fixed client after the repair.
The first takes the cheapest unit at the original distances and splits
it proportionally. The second buys the cheapest unit directly at the grid
levels. The second can be cheaper only by exchanging some of the first
unit for unused supply. In such an exchange the part removed must come
from an upper level, and the part added must come from a lower level.
The choice of two steps in~\eqref{eq:grid-fraction} now has a second
use. At most half of any assignment can be removed in this way.

In this comparison, \(C_j,H_j,X_j\) and \(\mathcal D\) refer to the
repaired fractional solution \((x',y')\). Put \(Q_j\) equal to \(\ell_j\)
for members of \(\mathcal D\) and zero otherwise.

\begin{lemma}\label[lemma]{lem:grid-loss}
For every client \(j\),
\begin{equation}\label{eq:grid-loss}
 C_j-P_j(y')\le
 \frac{\delta}{1-1.5\delta}
     \left(\frac58 H_j+\frac32 X_j+\frac{Q_j}{4000000}\right).
\end{equation}
The three terms pay, respectively, for removing distant assignments,
taking unused supply near the client, and the positive shift of the grid
for clients of very small mean distance.
\end{lemma}

\begin{proof}
The claim for a zero-scale client follows from its free assignment at
distance zero. For positive scale compare the two units described above.
Both can omit the dummy facility by Lemma~\ref{lem:grid-repair}. The
first has cost \(C_j\) by preservation of the mean. Cancel all common
parts, then pair the remaining parts of the two units in equal amounts,
dividing them further if necessary. Keep only pairs that strictly decrease
the cost. Ignoring all other pairs gives an upper bound on the total saving.

For a kept pair let \(u\) be the original distance of the removed part
and \(v\) that of the added part. Then \(u\le v\), since the first unit
was cheapest at the original distances and the added part uses supply
left over from that unit. Both the lower and the upper level are
nondecreasing functions of the original distance. A strict decrease
therefore requires removing an upper part and adding a lower one.
Let \(g_k\) be the left endpoint of the interval containing \(u\),
again suppressing \(j\). Figure~\ref{fig:exchange} shows an exchange
between parts from successive intervals.

\begin{figure}[!htb]
\centering
\begin{tikzpicture}[x=1.20cm,y=1cm,>=stealth]
  \foreach \p/\name in {0/k,2.5/{k+1},5.025/{k+2},7.57525/{k+3}} {
    \draw[gray!50,dashed] (\p,-1.12) -- (\p,1.12);
    \node[above] at (\p,1.13) {\(g_{\name}\)};
  }
  \node[anchor=east] at (-.25,.90) {Removed};
  \node[anchor=east] at (-.25,-.90) {Added};
  \draw[gray!55] (0,.90) -- (5.025,.90);
  \draw[gray!55] (2.5,-.90) -- (7.57525,-.90);
  \draw[->,thick,gray] (1.5,.90) -- (.10,.90);
  \draw[->,thick,blue!60!black] (1.5,.90) -- (4.91,.90);
  \draw[->,thick,blue!60!black] (4.15,-.90) -- (2.62,-.90);
  \draw[->,thick,gray] (4.15,-.90) -- (7.46,-.90);
  \fill (1.5,.90) circle (2pt) node[above=2pt] {\(u\)};
  \fill (4.15,-.90) circle (2pt) node[below=2pt] {\(v\)};
  \draw[gray,fill=white] (0,.90) circle (2.4pt);
  \draw[gray,fill=white] (7.57525,-.90) circle (2.4pt);
  \fill[blue!60!black] (5.025,.90) circle (2.6pt);
  \fill[blue!60!black] (2.5,-.90) circle (2.6pt);
  \draw[->,very thick,blue!60!black] (5.025,0) -- (2.5,0)
       node[midway,above] {saving};
\end{tikzpicture}
\caption{A cheaper exchange on the grid. Each original distance splits
between two levels. The removed part used the right endpoint of the
upper segment, and the added part uses the left endpoint of the lower
segment. The saving per unit is the distance between those two levels.}
\label{fig:exchange}
\end{figure}

The added part starts at a level at least \(g_k\)
and strictly below \(g_{k+2}\), the removed level. Hence its original
distance \(v\) also lies below \(g_{k+2}\). Both the grid saving per unit
and the original distance difference \(v-u\) are at most
\[
    g_{k+2}-g_k=\delta(g_k+\tau_j)\le\delta(u+\tau_j).
\]
The equality is~\eqref{eq:grid-move}. The inequality uses that \(u\)
lies to the right of or at the left endpoint.

\needspace{6\baselineskip}
Let \(\pi\) be the measure on kept pairs \((u,v)\) giving each pair
its exchanged amount. It has total mass at most one. We claim
\begin{equation}\label{eq:grid-two-charges}
 \int (u-C_j)_+\,d\pi\le H_j/4,\qquad
 \int (\beta C_j-v)_+\,d\pi\le X_j .
\end{equation}
For the first bound, upper parts contain at most half of each original
assignment by~\eqref{eq:grid-fraction}. Also the positive deviations
of the original distances from their mean sum, with assignment weights,
to exactly half the mean absolute deviation, since signed deviations
sum to zero. For the second, the added amount from each facility
is bounded by its unused opening. At every radius \(r\), the added mass
with original distance at most \(r\) is thus at most both one and
\(Z_j(r)\). Integrating to \(\beta C_j\) gives the claimed bound.

To relate these charges to the interval lengths, first observe that
\[
 u+\tau_j\le (u-C_j)_++\frac{21}{20}C_j+\frac{Q_j}{4000000}.
\]
This uses \(u\) bounded by the mean plus its positive deviation.
Outside \(\mathcal D\) the shift is at most a twentieth of the mean by
\eqref{eq:metric-close}, and inside \(\mathcal D\) the last term
pays the shift exactly. Next,
\[
 \frac{21}{20}C_j
 \le \frac32\bigl((u-C_j)_++(\beta C_j-v)_+ +v-u\bigr).
\]
Dropping the positive-part operators only decreases the right side
and leaves \(3(\beta-1)C_j/2\), enough by~\eqref{eq:metric-t}.
Combine these two bounds, substitute the bound on \(v-u\), and move
the resulting multiple of \(u+\tau_j\) to the left. This gives
\[
 (1-1.5\delta)(u+\tau_j)
 \le \frac52(u-C_j)_+ +\frac32(\beta C_j-v)_+
                              +\frac{Q_j}{4000000}.
\]
The coefficient \(5/2\) accounts for the positive deviation in both
bounds. Integrate against \(\pi\), apply
\eqref{eq:grid-two-charges}, and multiply by \(\delta/(1-1.5\delta)\).
The denominator is positive by~\eqref{eq:grid-move}. The resulting
left side dominates the sum of all strict savings, proving
\eqref{eq:grid-loss}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:grid}]
Algorithm~\ref{alg:grid} gives~\eqref{eq:grid-compare} and the required
entry and dimension bounds. Apply Algorithm~\ref{alg:repair} to the
given vector and Algorithm~\ref{alg:augment} to the repaired solution.
The opening term of \(\pref(y')\) is exactly the repaired opening cost.
The increase when replacing the penalty terms by actual fractional
connection costs is bounded by summing~\eqref{eq:grid-loss}. Even after
multiplication by the factor of Theorem~\ref{thm:round}, this increase
is at most
\[
    0.0311\left(\frac58 H+\frac32 X+\frac{Q}{4000000}\right)
        \le \frac{H}{50}+\frac{X}{16}+\frac{Q}{20000}.
\]
The numerical multiplier rounds up \(1.5\delta/(1-1.5\delta)\) using
\eqref{eq:grid-move} and the upper bound \(1.5\) on \(\astar\).
The inequality compares the three coefficients separately.
The savings in~\eqref{eq:round-bound} thus pay the full increase.
Lemma~\ref{lem:grid-repair} lets us replace the objective of the repaired
vector by that of the input vector. This proves~\eqref{eq:grid-round}.
The construction and repair each take \(O(mn)\) time, and
Theorem~\ref{thm:round} gives the claimed time for the last step.
\end{proof}

\section{A covering problem with penalties}\label{sec:solver}

This section is independent of the metric. We use \(i\) for a column
and \(j\) for a row. A variable specifies how much of a column we buy.
A row charges its weight times the amount by which its coverage falls
short of one. We measure additive error after normalizing the sum of
the weights. The notation in this section is local.

\begin{theorem}\label{thm:cover}
Let \(M,N\) be integers with \(N\ge M\ge256\), the size bounds used
below. Let \(A\) be a rational matrix with at most \(N\) rows and at
most \(M\) columns, with entries in \(\{0\}\cup[1/4,1]\).
Let \(c\) be a nonnegative rational vector of column costs and \(w\)
a nonnegative rational vector of row weights summing to one.
For a column vector \(y\) in the unit box define
\[
         P(y)=c^\top y+\sum_j w_j\bigl(1-(Ay)_j\bigr)_+ .
\]
These are the purchase cost and the sum of the penalties.
For every power of sixteen \(T\) at least \(2^{84}M\), a randomized
algorithm has the following guarantee. Write \(\widehat{y}\) for its output in the unit box. Then
\[
          \E P(\widehat{y})\le\min_{0\le y\le1}P(y)+10^5/\sqrt T .
\]
The minimum ranges over the same box as the output. The error bound
follows by comparing the algorithm to a fixed minimizer and accounting
for the noise in the accumulated coverage. The expected number of
rational arithmetic operations, comparisons, array accesses and
independent fair bits is \(O(NT)\).
\end{theorem}

\paragraph{The update in the absence of noise.}
Let \(t\) be the clock time, from zero to \(T\). For each row let \(k_j\)
be its cumulative coverage. For each column let \(z_i\) be the
cumulative payments it receives divided by its cost, which we will
make positive. Let \(h_j\) be a price in the unit interval, high when
the row is behind the clock. The amount \(y_i\) we buy is high when
the column has received enough payments to keep up with the clock.
At fixed prices and purchases the desired rates for \(k_j,z_i\) are
\[
         (Ay)_j,\qquad \frac{1}{c_i}\sum_j A_{ji}w_jh_j ,
\]
respectively. The key identity is that the sum of the coverage rates
weighted by \(w_jh_j\) equals the sum of the payment rates weighted by
\(c_i y_i\). Both sums count \(A_{ji}y_iw_jh_j\) once for each entry.
We choose a potential whose derivatives give these two weights with
opposite signs.

Computing all rates at every step would cost too much. Instead, we
sample nonzero entries and update just their rows and columns. Rows
that have reached the final coverage target need no further attention.
We use two groups of samples at each step, first to predict the new
weights and then to perform the update with those weights. This
permits a group size logarithmic in \(N\), which is large enough to
pay for exact sampling with fair bits.

\subsection{Rates and potential}\label{sec:rates}

Let \(\eta\) be the scale for the accumulated loads, \(H\) the cutoff
in the column rate, and \(\xi\) the ratio of the two dimension bounds.
Set
\[
       \eta=T^{-1/2},\qquad H=T^{1/4},\qquad \xi=M/N .
\]
The first two choices balance the error terms at the end of the process
and are powers of two by the assumption on \(T\). The ratio \(\xi\)
accounts for the possibly much larger number of rows. Let \(B\) be the
smallest power of two at least \(\log_2 N\). We use
\begin{equation}\label{eq:params}
 B\xi\le\sqrt M,\qquad B\xi\sqrt\eta\le1/1000,\qquad B^3\xi\eta\le 1 .
\end{equation}
For the first bound, rounding gives \(B\le2\log_2 N\) since consecutive
powers differ by a factor of two. For \(a\) equal to one or
three and real \(x\) at least \(256\), the function \((\log_2 x)^a/x\) decreases
by differentiation. Thus \(B^a\xi\le(2\log_2 M)^a\)
by the ordering of the dimensions. Now \(2\log_2 M\le\sqrt M\), since
the ratio decreases from one at \(256\). For the second bound, the
ratio \((\log_2 M)/M^{1/4}\) likewise decreases from two, and \(H\)
is at least \(2^{21}M^{1/4}\). For the third, the maximum of
\((\log_2 x)^3/\sqrt x\) on this range occurs at \(e^6\) and is less
than \(40\), by differentiation. Divide eight times this bound by
\(2^{42}\) using the lower bound on \(\sqrt T\).

\paragraph{Preprocessing.}
Set the purchases of columns of cost above one to zero and delete
them. Each unit of such a purchase can save at most one in penalties
because the entries are at most one and the weights sum to one.
Raise costs below \(\eta/M\) to \(\eta/M\). This increases the cost
of every vector in the box by at most \(\eta\). Split each positive
row weight into pieces of size at most \(1/N\), copying the row, with
at most one smaller piece per original row. Delete zero weights. The
total mass bounds the number of full pieces by \(N\) and there are at
most \(N\) remainders. The penalty function is unchanged for every
vector, even though the copies will have different random histories.

Use the same symbols for the modified data. Let \(u\) be a fixed
minimizer of the modified objective, which exists by compactness.
Its purchase cost satisfies \(c^\top u\le1\), by comparison with
the all-zero vector. We use \(u\) only in the proof.

\paragraph{Choice of rates.}
For a real argument \(v\) and ordered endpoints \(a,b\), write
\([v]_a^b=\min\{b,\max\{a,v\}\}\) for clipping to this interval.
For each remaining column let \(e_i\) be the smallest power of two
for which \(Mc_i e_i^2\) is at least one. At time \(t\) define the
column deficit \(b_i\), denominator \(\rho_i\), purchase \(y_i\),
purchase cost \(p_i\), and row price \(h_j\) by
\begin{align}
 b_i&=1+\eta(t-z_i), & \rho_i&=e_i+[b_i]_0^H, &
 y_i&=\frac{e_i^2}{\rho_i^2}, & p_i&=c_i y_i,\label{eq:rates}\\
 h_j&=[\eta(t-k_j)]_0^1. \nonumber
\end{align}
The first two definitions scale the deficit and add a positive lower
bound. The inverse square then gives a purchase in the unit interval,
whose cost is \(p_i\). The last definition prices only uncovered
demand relative to the clock. The inverse square has a bounded
integral away from zero. This will make the terminal error summable
over columns without a logarithm.

The rates satisfy
\begin{equation}\label{eq:bounds}
 M^{-1/2}\le e_i\le2H,\qquad
 M^{-1/2}\le\rho_i\le3H,\qquad
 \frac{1}{M\rho_i^2}\le p_i\le\frac{4}{M\rho_i^2}.
\end{equation}
The bounds on \(e_i\) use the cost interval from \(\eta/M\) to one
and a loss of at most two in rounding up. The bounds on \(\rho_i\)
add a quantity between zero and \(H\). The last pair follows because
\(Mc_i e_i^2\) lies between one and four by the choice of \(e_i\).

\paragraph{Terminal comparison.}
For real \(s\), define primitives \(G_i,J\) that vanish at zero by
\[
 G_i'(s)=\frac{c_i e_i^2}{(e_i+[1-\eta s]_0^H)^2},\qquad
 J'(s)=[\eta s]_0^1 .
\]
The first derivative is the column cost as a function of payments
minus time. The second is the price as a function of time minus
coverage. Both are nondecreasing, so their primitives are convex.
For the load vectors \(z,k\) define
\[
 \Phi(t,z,k)=\sum_i G_i(z_i-t)+\sum_j w_jJ(t-k_j).
\]
This potential sums the contributions of the columns and the weighted
rows. Its gradient in the loads is \((p,-w h)\), with the product
taken entrywise. For nonnegative final loads,
\begin{equation}\label{eq:terminal}
 \Phi(T,z,k)\ge
 \sum_i c_i u_i(z_i-T)+\sum_j w_j(T-k_j)_+-10/\eta .
\end{equation}
To see this, the primitive \(J\) loses at most \(1/(2\eta)\) against
the positive part by integrating the triangular deficit in its slope.
On \([-T,0]\) each \(G_i\) loses at most \(8/(\eta M)\) against zero.
Until clipping at \(H\), set \(b=1-\eta s\).
Integrating \(4/(M b^2)\) from one to \(H\)
costs at most \(4/(\eta M)\) after the change of variables. The
remaining part costs at most \(4T/(MH^2)\), also \(4/(\eta M)\)
by the choice of \(H\). The comparator term is nonpositive on this
interval. For nonnegative \(s\), the derivative of \(G_i\) equals \(c_i\)
past \(1/\eta\), so the loss against \(c_i u_i s\) is at most
\(c_i u_i/\eta\) by the box constraint. Summing uses at most \(M\)
columns, the comparator cost at most one and row weights of total one.
The three losses together are at most \(9.5/\eta\).

\subsection{The two groups of samples}\label{sec:two-groups}

Divide time into \(T\) unit rounds. A round consists of batches,
each with one advance of the clock and two groups of \(B\) samples.
Let \(r\) be the integer start time of the current round. At the start
of a batch the current time \(t\) is in \([r,r+1)\). A row is
\emph{active} until its committed coverage reaches \(T\). Its price
is zero thereafter because the time never exceeds \(T\).

\paragraph{Data fixed during a batch.}
For column \(i\), define its proposal \(y_i^0\) by \eqref{eq:rates}
at time \(r\) using the \emph{current} load \(z_i\). Write \(d_i\)
for the number of active rows with a positive entry in column \(i\).
Let \(R\) denote the total rate including a fixed allowance of \(N\),
and let \(W\) be the power of two supplied by the construction in
\cref{sec:sampling}. They satisfy
\[
 R=N+\sum_i d_i y_i^0,\qquad R\le W\le 4R .
\]
The definition counts each active nonzero with its column's proposal.
The two bounds allow rounding the rates and their sum to powers of
two, as proved in \cref{sec:sampling}. The fixed allowance bounds
the time advance even when few entries are active. Take
\[
            \Delta=\min\{B/W,r+1-t\}.
\]
This chooses a full batch unless the next integer boundary intervenes.
Advance the clock by \(\Delta\) with the loads fixed. In the rest of
this batch, \(t\) denotes the advanced time. Use undecorated symbols
for the rates at this time before any jumps. For column \(i\), use \(s\) for time along this interval,
with differential \(ds\). Write
\[
 I_i=\int_{t-\Delta}^t y_i(s,z_i)\,ds,\qquad
                 y_i^0/4\le y_i\le y_i^0 .
\]
The integral records the purchase while the clock advances.
At fixed load the denominator
can increase by at most \(\eta\) from round start to the advanced time.
Its lower bound \(M^{-1/2}\) is at least \(\eta\), so the denominator
at most doubles. Taking inverse squares proves both purchase bounds.

\paragraph{One group.}
For an active nonzero at row \(j\), column \(i\), set
\(\lambda_{ij}=\Delta A_{ji}y_i^0\) as its expected count in one group.
Set all other counts to zero. Each of \(B\) pairwise independent
samples hits this entry with probability \(\lambda_{ij}/B\) and is
idle with the remaining probability after all entries are included.
The sum of the expected counts is at most \(\Delta R\), hence at most
\(B\), by the definition of the rates and time advance.

Let \(\sigma_i\) be the smallest power of two at least
\(1/(Nc_i y_i^0)\). A group takes as input a purchase vector
\(\widetilde{y}\) and a price vector \(\widetilde{h}\), both in their respective unit boxes.
We verify below that each call satisfies \(\widetilde{y}_i\le2y_i^0\). On a hit use two
independent Bernoulli trials private to that sample. For each coordinate
the probability of success is the specified mean divided by the jump
size, and failure contributes zero.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Load & Jump size & Mean given the hit\\
\midrule
\(k_j\)& \(2\)& \(\widetilde{y}_i/y_i^0\)\\[2pt]
\(z_i\)& \(\sigma_i\)& \(w_j\widetilde{h}_j/(c_i y_i^0)\)\\
\bottomrule
\end{tabular}
\end{center}
Return the sum of the jumps. The rates in a group stay fixed until
all its samples have been drawn. We verify the probabilities below.

\paragraph{Prediction and correction.}
Let \(U\) denote the group drawn at \((y,h)\). A load increment has
a column part and a row part, with coordinates denoted, for example,
by \(U_{z_i}\) and \(U_{k_j}\). Use stars for the rates at the
predicted state \((z,k)+U\) at the same advanced time. Let the fresh
group \(V\) be drawn at \((y^*,h^*)\). Both groups use the same proposals,
entry probabilities, jump sizes and active lists. Only \(V\) is added
to the loads. In particular, predicted crossings of \(T\) do not
remove rows. \Cref{fig:predict} shows how the two increments enter the
proof.

\begin{figure}[!hbp]
\centering
\begin{tikzpicture}[>=Stealth, every node/.style={font=\small}]
\node[align=center] (a) at (0,0) {advanced state\\[2pt]\((z,k)\)};
\node[align=center] (b) at (5.35,1.05) {predicted state\\[2pt]\((z,k)+U\)};
\node[align=center] (c) at (5.35,-1.05) {committed state\\[2pt]\((z,k)+V\)};
\draw[->,inkblue,thick] (a.east) -- node[above,sloped]{sample at \((y,h)\)} (b.west);
\draw[->,inkblue,thick] (a.east) -- node[below,sloped]{sample at \((y^*,h^*)\)} (c.west);
\draw[->,densely dashed] ([xshift=4pt]b.east) to[out=0,in=0,looseness=1.7]
 node[right,align=left,xshift=2pt] {evaluate new rates\\for the second group} ([xshift=4pt]c.east);
\end{tikzpicture}
\caption{Both updates start from the same loads. The dashed arrow
transmits the predicted prices and purchases. The error estimate
depends on the difference between the increments.}
\label{fig:predict}
\end{figure}

Let \(Y\) be an accumulator for the returned purchases.
Each batch contributes to coordinate \(i\) the amount
\begin{equation}\label{eq:output}
                     I_i+\Delta(y_i^*-y_i).
\end{equation}
The integral is convenient for the potential estimate. The correction
ensures that the output covers all the purchases used to update the
row loads. Both terms use data from before \(V\) is committed.

\begin{procedure}{Minimizing the cost of purchases and shortfalls}{alg:cover}
\textbf{Input.} The matrix, costs, weights and time horizon of
\cref{thm:cover}.
\begin{enumerate}
\item Apply the preprocessing in \cref{sec:rates}. Initialize
\(t,z,k,Y\) to zero, with every retained row active.
\item For integer round starts \(r\) from zero through \(T-1\), repeat
the following until time reaches \(r+1\).
\begin{enumerate}
\item At the current loads compute proposals using the round's
start time \(r\). Fix the active lists and jump sizes, determine \(W\)
and \(\Delta\), and freeze the entry probabilities for both groups.
Advance by \(\Delta\) and evaluate the rates with unchanged loads.
\item Draw \(U\) at these rates. Evaluate the starred rates with the
predicted loads. Draw \(V\) at the starred rates with fresh randomness.
\item Add \eqref{eq:output} to the accumulator. Add \(V\) to the loads.
Retire every row whose coverage has reached or exceeded \(T\).
\end{enumerate}
\item Return \(\widehat{y}_i=\min\{1,Y_i/T\}\) for retained columns.
This averages the purchases and enforces the box constraint. Set
deleted columns to zero.
\end{enumerate}
\end{procedure}

Only touched entries have to be evaluated during a batch. The exact
integration for the other columns is deferred as explained in
\cref{sec:sampling}.

\subsection{Cancellation and the number of samples}

Let \(\E_0\) denote expectation conditional on the history up to the
first group in a batch, including its time advance. Write \(\E_*\)
for expectation conditional also on the entire prediction. Use the
same subscripts on \(\operatorname{Var}\) for conditional variance.

\begin{lemma}[Changes within a batch]\label[lemma]{lem:predict}
All trials in Algorithm~\ref{alg:cover} have valid probabilities. The predicted
rates satisfy
\begin{equation}\label{eq:movement}
  0\le y_i^*/y_i-1\le 8B\xi\eta\rho_i,\qquad
  y_i^*\le 2y_i,\qquad
  0\le h_j-h_j^*\le 2B\eta .
\end{equation}
The bounds use the largest possible changes in one group, including
repeated hits on the same entry.
\end{lemma}
\begin{proof}
The first group's mean row jump is at most one because \(y_i\) is
at most its proposal. In either group the mean column jump is at most
\(\sigma_i\) by the weight bound and the unit price cap. The sum of
the jumps at column \(i\) is at most
\[
             B\sigma_i\le 2B\xi\rho_i^2 .
\]
Indeed the dyadic rounding costs at most a factor of two, and the
proposal times \(c_i\) is at least \(1/(M\rho_i^2)\) by
\eqref{eq:bounds}. Thus the relative decrease of the denominator is
at most \(2B\xi\eta\rho_i\), which is at most \(6B\xi\sqrt\eta\)
by the upper bound \(3H\) on the denominator. This is at most
\(0.006\) by \eqref{eq:params}. The inverse square increases by a
relative amount at most four times the relative decrease of its
argument in this range, by expanding the square. It can only increase
since column jumps are nonnegative. These facts prove the first two
bounds in \eqref{eq:movement} and validate the mean row jump in the
second group, which can be at most two. Row jumps are nonnegative
and total at most \(2B\), so the Lipschitz bound on the price gives
the last two inequalities.
\end{proof}

Write \(\one\) for an indicator. The conditional means satisfy
\begin{align}
 \E_* V_{z_i}&=\frac{\Delta}{c_i}\sum_j A_{ji}w_j h_j^*,&
 \E_* V_{k_j}&=\Delta (Ay^*)_j\,\one_{\{j\ \text{active}\}},\label{eq:means}\\
 \big\langle\nabla_{z,k}\Phi(t,(z,k)+U),\E_* V\big\rangle&=0 .\nonumber
\end{align}
The first line multiplies the mean jumps in the table by the expected
counts, canceling each proposal. The column sum includes retired rows
because their prices vanish. For the second line, the column contribution
is \(\Delta\sum_{ij}y_i^* A_{ji}w_j h_j^*\) and the row contribution
is its negative. The first group has the analogous means with the
unstarred rates.

Let \(\lambda_i,\lambda'_j,\Lambda\) be the column sums, row sums and
grand total of the expected counts \(\lambda_{ij}\), respectively.
Write \(\sum_{\mathrm{bat}}\) for a sum over executed batches, evaluating
each summand in its own batch. There is a deterministic polynomial
bound on their number. Indeed \(W\) is at most \(4(N+2MN)\) by the
active row count and the unit box. Each full batch advances by
\(B/W\), and each round has at most one shorter batch. For expectations
we pad shorter executions with zero increments.

Write \(k_j(T),z_i(T)\) for the respective terminal loads.
\begin{lemma}[Coverage and work]\label[lemma]{lem:coverage}
Each row has expected final load at most \(2T\).
The expected number of samples is \(O(NT)\). The returned vector
satisfies
\begin{equation}\label{eq:coverage}
 T\E\sum_j w_j(1-(A\widehat{y})_j)_+
 \le \E\sum_j w_j(T-k_j(T))_+ + 2\sqrt T .
\end{equation}
The last term accounts for the deviation of each load from the sum of its
conditional means.
\end{lemma}
\begin{proof}
For row \(j\) define the centered increment \(D_j\) in a batch
and its sum \(S_j\) over batches by
\[
 D_j=V_{k_j}-\E_*V_{k_j},\qquad S_j=\sum_{\mathrm{bat}}D_j .
\]
The definition centers only the second group because these are
the jumps committed by the algorithm. Each row jump is zero or two,
so its second moment is twice its mean. Pairwise independence within
the second group makes the variance of its sum the sum of its
variances. Across batches the centered increments are martingale
differences by iterated conditional expectation. It follows that
\begin{equation}\label{eq:mart}
 \E S_j^2=\E\sum_{\mathrm{bat}}D_j^2\le 2\E k_j(T).
\end{equation}
The equality drops cross terms by the martingale property. The
inequality applies the variance bound to each batch and adds the
expected committed increments.

A single batch can contribute up to \(2B\) to the load, and \(B\)
can exceed \(T\) when the row count is very large. We control the
overshoot without conditioning on which batch is last. In every batch,
\[
                  \E_* V_{k_j}\le\Delta M\le B\xi .
\]
The first inequality follows from \eqref{eq:means} and the unit bounds
on matrix entries and purchases. The second uses \(W\) at least \(N\).
The last active batch starts below \(T\). Therefore, pathwise,
\[
     k_j(T)\le T+B\xi+\left(\sum_{\mathrm{bat}}D_j^2\right)^{1/2}.
\]
The last term dominates the absolute centered increment of any single
batch. Let \(x\) denote the expected final load. Then
\[
                 x\le T+\sqrt M+\sqrt{2x}\quad\Longrightarrow\quad x\le2T .
\]
The inequality uses \eqref{eq:params}, concavity of the square root
and \eqref{eq:mart}. For real \(v\) at least \(2T\), the function
\(v\mapsto v-\sqrt{2v}\) increases, and its value at \(2T\) already exceeds \(T+\sqrt M\) by the horizon bound.

Since \(y_i^*\) is at least a quarter of \(y_i^0\), the mean in
\eqref{eq:means} is at least \(\lambda'_j/4\) for each row. Thus
\begin{equation}\label{eq:samples}
    \E\sum_{\mathrm{bat}}\Lambda\le4\sum_j\E k_j(T)\le16 NT .
\end{equation}
The first bound sums the conditional means, and the second uses at
most \(2N\) rows each of expected load at most \(2T\). Each full batch
satisfies
\[
             B=W\Delta\le4N\Delta+16\Lambda .
\]
The identity is the definition of a full batch. The inequality uses
\(W\) at most \(4R\) and the lower bound of \(1/4\) on every active
entry in the lists. The time advances sum to \(T\), and at most
\(T\) shorter batches cost another \(B\) samples each per group.
Since \(B\) is at most \(N\), the claimed sample bound follows.

Finally \(T\widehat{y}_i\ge\sum_{\mathrm{bat}}\Delta y_i^*\), because the
integral \(I_i\) in \eqref{eq:output} dominates \(\Delta y_i\)
by monotonicity during the clock advance. Capping the total at \(T\)
preserves this bound since the starred purchases never exceed one.
Multiplying by \(A\) shows that the resulting scaled coverage of
each row dominates the sum of its conditional means in \eqref{eq:means},
including any extra nonnegative coverage after retirement.
The positive part is 1-Lipschitz. Hence the expected shortfall for
row \(j\) increases over the load shortfall by at most \(\E|S_j|\).
This is at most \(2\sqrt T\) by Cauchy--Schwarz, \eqref{eq:mart} and
the bound on the expected final load. The weights sum to one, proving
\eqref{eq:coverage}.
\end{proof}

\subsection{Controlling the error of a batch}

We show that the total expected increase of \(\Phi\) from the jumps alone, with time held fixed in each batch, is \(O(\eta T)\). The comparison is between the two groups. An estimate based on the second moment of the entire corrected jump alone could lose a factor \(B\).

\begin{lemma}[Changes at fixed time]\label[lemma]{lem:jump}
Over all batches, the expected sum of the changes in the potential
due to the committed jumps is at most \(58128\eta T\).
\end{lemma}
\begin{proof}
For a vector \(a\) of load increments at the advanced time define
\(f(a)=\Phi(t,(z,k)+a)\), so this function includes no change in
the clock. Then
\[
 f(V)-f(0)\le \langle\nabla f(U),V\rangle+
    \bigl(f(V)-f(U)-\langle\nabla f(U),V-U\rangle\bigr).
\]
To obtain this inequality, bound \(f(0)\) below by the affine tangent
to \(f\) at \(U\) and rearrange. The linear term has zero conditional
expectation by \eqref{eq:means}. The parenthesis is at most
\begin{equation}\label{eq:div}
 \frac{32\eta}{M}\sum_{i:b_i>0}\frac{(V_{z_i}-U_{z_i})^2}{\rho_i^3}
       +\frac{\eta}{2}\sum_j w_j(V_{k_j}-U_{k_j})^2.
\end{equation}
Indeed throughout these intervals the column denominator is at least \(\rho_i/2\), by the bound \(B\sigma_i\le2B\xi\rho_i^2\) in
the proof of \cref{lem:predict}, valid for both groups because
their jump sizes are the same. The derivative of \(p_i\) wherever it exists is at most \(2\eta c_i e_i^2/(\rho_i/2)^3\le64\eta/(M\rho_i^3)\). When \(b_i\le 0\), the primitive is linear for all nonnegative jumps. For the rows, \(J'\) is \(\eta\)-Lipschitz. Integrating these derivative bounds gives the factors of \(1/2\), and continuity across the clipping points suffices.

Fix a coordinate and use \(U,V\) locally for its two jumps. Write
\(\mu=\E_0 U\) and \(\nu=\E_* V\) for the conditional means before
and after the prediction. In particular \(\nu\) can depend on \(U\).
The conditional expectation \(\E_0[(V-U)^2]\) is at most
\begin{equation}\label{eq:noise}
 3\left(\operatorname{Var}_0 U+\E_0\operatorname{Var}_* V
                    +\E_0[(\nu-\mu)^2]\right).
\end{equation}
This follows by subtracting and adding the two means and bounding the square of a three-term sum. Conditional variances are bounded by the jump size times the corresponding mean, by pairwise independence.

\paragraph{Row coordinates.}
For row \(j\), the bounds are
\[
 \mu\le\lambda'_j,\qquad \nu\le2\lambda'_j,\qquad
 0\le\nu-\mu\le24B\xi\sqrt\eta\,\lambda'_j .
\]
The first two use the purchase and prediction bounds relative to the
proposal. The difference is nonnegative because the predicted purchase
can only increase. Its upper bound uses \eqref{eq:movement} and the
bound \(3H\) on the denominator. The sum of the variances in
\eqref{eq:noise} is at most \(6\lambda'_j\), since row jumps have
size two on success. As the expected number \(\lambda'_j\) of hits on this row
in one group is at most \(B\),
the full bound in \eqref{eq:noise} is at most
\[
  3(6+576B^3\xi^2\eta)\lambda'_j\le1746\lambda'_j.
\]
Here \(576\) is the square of \(24\), and the inequality uses
\eqref{eq:params} and \(\xi\) at most one. With each row weight
at most \(1/N\), the expected sum of the row terms in \eqref{eq:div}
is at most \(13968\eta T\), by multiplying \(1746\) by half the
coefficient in \eqref{eq:samples}.

\paragraph{Column coordinates.}
For column \(i\), we have
\[
   0\le\nu\le\mu\le\xi\rho_i^2\lambda_i,\qquad
   \mu-\nu\le 2B\eta\xi\rho_i^2\lambda_i .
\]
The corrected mean is nonnegative and no larger than the first
mean since all predicted row prices decrease or remain fixed. The
upper bound on the first mean uses the unit price cap and
\eqref{eq:bounds}. The difference estimate uses \(0\le h_j-h_j^*\le 2B\eta\) and \(w_j/(c_i y_i^0)\le \xi\rho_i^2\). Dividing \eqref{eq:noise} by \(\rho_i^3\) and using \(\sigma_i\le 2\xi\rho_i^2,\ \lambda_i\le B\), we obtain
\begin{align}
 \frac{\E_0[(V_{z_i}-U_{z_i})^2]}{\rho_i^3}
 &\le \frac{6\xi(\mu+\E_0\nu)}{\rho_i}
             +12B^3\eta^2\xi^2\rho_i\lambda_i \nonumber\\
 &\le \xi\left(12\frac{\E_0 V_{z_i}}{\rho_i}+72\lambda_i\right).\label{eq:columnerror}
\end{align}
The first inequality uses the size times mean bound on the variances
and squares the estimate for the change in mean. The last factor of
\(\lambda_i\) in the square is bounded by \(B\). For the second line,
upper bound \(\mu\) by \(\E_0\nu+2B\eta\xi\rho_i^2\lambda_i\).
The extra coefficient of \(\xi\lambda_i\) is at most
\(12B\eta\xi\rho_i+12B^3\eta^2\xi\rho_i\).
Each summand is at most \(36\) by \eqref{eq:params}, the bound \(3H\)
on the denominator and the definition of \(H\).

If \(\rho_i\) is at most one, the quotient
\(\E_0 V_{z_i}/\rho_i\) is at most \(\lambda_i\) by the upper bound
on the mean. For larger \(\rho_i\) use the pathwise bound
\[
    \sum_{{\mathrm{bat}}:\ b_i>0} V_{z_i}
       \le T+1/\eta+18B\xi H^2\le3T.
\]
Every counted jump begins with \(z_i<t+1/\eta\le T+1/\eta\), the jump is at most \(2B\xi\rho_i^2\), and the column load only increases. Taking expectations is valid because the restriction uses the state before sampling. Thus the expected sum of the quotients over \(b_i>0\) is at most \(16NT+3MT\le19NT\). By \(\xi/M=1/N\) and \eqref{eq:samples}, the total expected column term in \eqref{eq:div} is at most \(32(12\cdot19+72\cdot16)\eta T=44160\eta T\).
The estimate \(3T\) follows from \eqref{eq:params}, the choice of
\(H\) and \(\sqrt T\) at least \(2^{42}\sqrt M\). Adding the row
contribution gives \(58128\eta T\).
\end{proof}
\subsection{The objective inequality}

\begin{proof}[Objective guarantee in \cref{thm:cover}]
At fixed loads, the time derivative of each column term is the
negative purchase cost. The clock advance changes the potential by at most
\[
    -\sum_i c_i I_i +\Delta\sum_j w_j h_j,
\]
since row prices increase with time at fixed load. We may replace \(h\) by \(h^*\) and \(I_i\) by the entire output increment in \eqref{eq:output}, at small total expected cost. For the row replacement, \(h_j-h_j^*\le\eta U_{k_j}\), and \(\E_0 U_{k_j}\le\lambda'_j\). Use \(\Delta\le 1\), \(w_j\le 1/N\) and \eqref{eq:samples} to get a total at most \(16\eta T\). For the column replacement,
\[
 \Delta\,\E_0(p_i^*-p_i)
 \le \frac{64\Delta\eta}{M\rho_i^3}\E_0 U_{z_i}
 \le \frac{64\eta}{N}\,\frac{\Delta}{\rho_i}\lambda_i .
\]
The first inequality uses the derivative bound from \eqref{eq:div}. The second uses \(\E_0 U_{z_i}\le\xi\rho_i^2\lambda_i\). Since \(\Delta/\rho_i\le B\sqrt M/N\le1\), \eqref{eq:samples} bounds this total by \(1024\eta T\).

Summing the drift and jump estimates from \(\Phi(0,0,0)=0\) gives
\[
 \E\bigl[\Phi(T,z,k)+c^\top Y\bigr]
 \le \E\sum_{\mathrm{bat}}\Delta\sum_j w_j h_j^*+60000\eta T,
\]
since \(13968+44160+16+1024<60000\). Apply \eqref{eq:terminal} and \eqref{eq:coverage}. The terminal column term satisfies
\[
   \E \sum_i c_i u_i z_i(T)=\E\sum_{\mathrm{bat}}\Delta\sum_j w_j h_j^*(Au)_j
\]
by \eqref{eq:means}. Using \(T\widehat{y}\le Y\) and \(1/\eta=\eta T=\sqrt T\) gives
\begin{align*}
 T\E P(\widehat{y})
 &\le T c^\top u+\E\sum_{\mathrm{bat}}\Delta\sum_j w_j h_j^*(1-(Au)_j)+60012\sqrt T\\
 &\le T P(u)+60012\sqrt T.
\end{align*}
For the first line, sum the terminal penalty and opening estimates,
move the terminal comparator term to the other side, and substitute
the displayed conditional-mean identity. The constant adds \(10\)
from \eqref{eq:terminal} and two from \eqref{eq:coverage} to the
drift and jump bound. The second line uses \(0\le h^*\le 1\) and \(\sum_{\mathrm{bat}}\Delta=T\). Divide by \(T\) and restore the costs. Even with the additional error of \(\eta\), the total error is below \(10^5/\sqrt T\).

\end{proof}

\subsection{Implementation and random bits}\label{sec:sampling}

Maintain for each \(i\) its list of active positive entries. Cross pointers and swapping with the last entry allow a retirement to remove its incidences in constant time each. Let \(a_i=d_i y_i^0\). Store \(i\) in class zero if \(a_i\le 1\), and otherwise choose the positive integer class \(\ell\) satisfying \(2^{\ell-1}<a_i\le 2^\ell\). Use \(\ell\) as the class index, including zero, for the counts below. There are \(O(\log N)\) classes. Let \(n_\ell\) denote their sizes. Take \(W\) to be the smallest power of two at least
\[
 N+\sum_\ell n_\ell 2^\ell.
\]
Each term represents an upper bound for its class. The class-zero
term is at most \(M\), hence at most \(N\). Every positive class
contributes at most twice its original mass. The displayed sum thus
lies between \(R\) and \(2R\), and rounding up gives \(R\le W\le4R\).
Find \(W\) by doubling in \(O(\log N)\) time per batch, using the
polynomial upper bound on \(W\). Rebuild a sampling table each batch with masses \(n_\ell 2^\ell/W\) for classes and the remaining probability assigned to an idle outcome.

A sample selects a class, then a uniform column \(i\) in it. Accept with probability \(a_i/2^\ell\). Reject a zero-degree column before requesting an index. For an accepted column choose a uniform entry in its active list, then accept with probability \(A_{ji}\Delta W/B\). Rejections are idle. The resulting probability of \(ij\) is
\[
 \frac{n_\ell 2^\ell}{W}\cdot\frac1{n_\ell}\cdot
 \frac{d_i y_i^0}{2^\ell}\cdot\frac1{d_i}\cdot
 A_{ji}\frac{\Delta W}{B}
 =\frac{\lambda_{ij}}B .
\]

Cancellation of the class size, degree, rounding factor and power
of two gives the desired probability. The final acceptance probability
is at most one by the choice of time advance.

We describe explicitly how to generate each group using \(O(B)\) expected operations and fair bits. For an integer \(D\) at least one, an alias table~\cite{Walker77,Vose91} for a distribution on at most \(D\) outcomes uses \(D\) equally likely slots with a private Bernoulli choice between at most two outcomes in each. To construct it, pad by zeros and scale the masses to sum \(D\). Assign a unit mass its own slot. Otherwise choose a mass \(a<1\) and a mass \(b>1\), fill a slot using \(a\) and \(1-a\) respectively and replace \(b\) by \(b-(1-a)\). Keeping lists of small and large masses gives linear construction time. For the class table take one slot per class plus one for the idle
outcome. This is at most \(4N\) slots since a column has at most
\(2N\) active entries. Freeze this table and the order of both
types of lists throughout the two groups, changing them only after
committing the second group.

For any positive integer \(D\le 4N\), we also need uniform indices in lists of length \(D\). Take a prime \(q\) between \(4\lceil\sqrt N\rceil\) and \(8\lceil\sqrt N\rceil\), using Bertrand's postulate and a sieve. The square-root ceiling can be found by successive comparisons of squares. Sieving by marking successive multiples through this range costs at
most \(O(\sqrt N\log N)\) time by the harmonic sum, hence \(O(N)\).
Precompute a \(q\)-slot alias table for each uniform distribution of length at most \(q\). For each \(D\le 4N\), let \(a\) and \(b\) be the integer quotient and remainder when dividing it by \(q\). Store the pair by incrementing a counter and resetting it at \(q\). This preprocessing costs \(O(N)\) time and space since the tables
have \(q^2=O(N)\) slots in total and the counters take one pass.
The number of full blocks is less than \(q\) since \(4N<q^2\). Select the final partial block of length \(b\) with probability \(b/D\), otherwise choose a uniform one of the \(a\) full blocks. Then choose a uniform index inside the selected block. This uses at most two uniform keys from \(\{0,\ldots,q-1\}\) and a constant number of private coins. It also works when only one type of block is present.

For each of the three uniform choices (a slot in the class table, a column in the class, and a row in the column list), generate two independent arrays of \(B\) keys, independently across all six arrays. We use the standard construction of pairwise independent
samples~\cite{ChorGoldreich89}. For one array choose independent uniform \(a,b\) modulo \(q\) and for each integer \(s\) with \(0\le s<B\) take
\(a+s b\bmod q\). We have \(B\le2\log_2 N\le\sqrt N<q\), using the argument for
\eqref{eq:params} at \(N\) and the prime range. Hence any two keys are independent by invertibility of the two corresponding linear equations modulo \(q\). Consecutive keys require just addition and possibly one subtraction. The seeds cost \(O(\log N)\) expected bits and operations by binary rejection. The data used for any one sample are its own keys and its private independent coins. Even when the list lengths depend on earlier selections in the same sample, any two complete samples are independent conditional on the frozen state. An exact rational coin can be drawn by comparing successive fair bits with the binary expansion of the parameter, generated by doubling and subtracting one when needed. Its expected cost is constant. Thus each group costs \(O(B+\log N)=O(B)\) in expectation.

No full scan of the coordinates is required at every clock advance. The integrals \(I_i\) telescope while \(z_i\) is fixed. Accumulate them when \(z_i\) changes and at the end. The primitive is rational and piecewise affine or a constant plus a reciprocal of an affine function, so each evaluation costs \(O(1)\). The extra term in \eqref{eq:output} is zero off the predictor's column support. Maintain sparse lists of touched coordinates, evaluating prices only as needed. Refresh all proposal rates once per unit round and otherwise only at touched columns.

Class changes use arrays with swap deletion and comparisons to successive powers of two from the previous class. Initial classification costs \(O(M\log N)\). Within each round \(y_i^0\) is nondecreasing. Each unit decrease in \(d_i\) lowers the class by at most one. At a round boundary, the proposal can decrease by at most a factor four since \(e_i\ge\eta\). Thus downward class moves total \(O(MN+MT)\), and the upward moves are bounded by this plus \(O(M\log N)\) by telescoping. For the jump sizes \(\sigma_i\), the directions reverse and the
degree no longer matters. Upward changes of the exponent cost at
most two per column per round boundary. Its total range is
\(O(\log(NT))\) per column by the size bounds below, so telescoping
bounds all downward changes by \(O(MT+M\log(NT))\). Their initial exponents and the \(e_i\)'s take \(O(M\log(NT))\) operations by doubling or halving. To obtain \(B\), first count doublings from one until reaching or
passing \(N\), then round that count up to a power of two, again by
doubling. This costs \(O(\log N)\). We obtain the two roots of \(T\)
by counting powers of sixteen, in \(O(\log T)\) operations. Repeatedly
subtract \(1/N\) from each weight while possible to obtain the row
copies. The total number of subtractions is at most \(N\), so building
the copies and incidence lists costs \(O(MN)\). Together with \eqref{eq:samples} and the resulting sample bound, these costs are \(O(NT)\) in expectation.

All times and committed loads are dyadic numbers of magnitude polynomial in \(NT\) with \(O(\log(NT))\) bits. This follows from the polynomial bound on the number of batches, the power-of-two choices of \(B,W,\sigma_i\), and the bounds on the rates. In detail, \(W\) is polynomially bounded and at least one. The
jumps \(\sigma_i\) are between \(1/N\) and \(18\xi H^2\) by
\eqref{eq:bounds} and the bounds on the proposals. The largest
dyadic denominator in a sum of such jumps is still a common
denominator. Every contribution to \(Y_i\) uses a constant number of rational operations on such values and the fixed data. A sum of polynomially many such rationals has encoding length polynomial in \(NT\) and the input size. The output sum is never fed back into the rates. This proves Theorem~\ref{thm:cover}.

\section{Choice of parameters and the quadratic algorithm}\label{sec:combine}

We prove the randomized part of \cref{thm:main-upper}. Only the
number of facilities determines the accuracy we need. The number
\(r\) of rows in \eqref{eq:grid-objective} can be arbitrarily large
relative to \(m\). In \cref{thm:cover} set
\begin{equation}\label{eq:final-size}
 M=\max\{256,m\},\qquad N=\max\{M,r\}.
\end{equation}
These choices meet the dimension requirements. As in \cref{sec:solver},
\(T\) denotes time, distinct from the assignment statistic in
\cref{sec:common-augmentation}. Taking the smallest power of sixteen at least
\(2^{84}M\) as our horizon \(T\) gives
\begin{equation}\label{eq:final-cover-cost}
 \frac{10^5}{\sqrt T}
 \le \frac{10^5}{2^{42}\sqrt M}
 \le \frac{1}{10^7 L}.
\end{equation}
The first bound takes square roots of the defining lower bound for \(T\).
The second uses \(L\) at most twice \(\sqrt M\) by rounding up, and
\(2^{42}\) greater than \(2\cdot 10^{12}\).

\begin{procedure}{Metric facility location in quadratic expected time}{alg:quadratic-total}
\textbf{Input.} Facility opening costs and access to the common metric.
\begin{enumerate}
\item Merge co-located facilities, keeping a cheapest representative
of each class. Retain the original number of facilities for
\eqref{eq:final-parameters} and \eqref{eq:final-size}.
\item Construct \(A,w,\wtotal\) by Algorithm~\ref{alg:grid}. If the total weight
vanishes, return all free facilities with assignments at distance zero.
\item For the optimization call only, divide the opening costs and
row weights by \(\wtotal\).
Use Algorithm~\ref{alg:cover} with the parameters above to obtain a vector
\(\widehat y\) in the unit box.
\item Repair \(\widehat y\) and compute cheapest assignments at the
original distances by Algorithm~\ref{alg:repair}. Run Algorithm~\ref{alg:augment} with
fresh randomness and return its open facilities and nearest assignments.
\end{enumerate}
\end{procedure}

\begin{proof}[Proof of the quadratic bound in \cref{thm:main-upper}]
If there are no positive scales, every client has a free facility at
distance zero. This is precisely the zero-weight branch because a client
of positive scale would contribute a positive final grid level.
Otherwise every positive entry in \(A\) is at least \(1/2\) by
\cref{thm:grid}, and the normalized weights sum to one. Thus the
hypotheses of \cref{thm:cover} hold. In the original units,
\begin{equation}\label{eq:final-obj}
 \E\pref(\widehat y)
 \le \min_y\pref(y)+\frac{\wtotal}{10^7L}
 \le \left(1+\frac{15}{10^7 L}\right)\LP(I).
\end{equation}
The first inequality multiplies the covering guarantee by \(\wtotal\)
and uses \eqref{eq:final-cover-cost}. The second substitutes the two
comparisons in \eqref{eq:grid-compare}. Conditional on \(\widehat y\),
\cref{thm:grid} applies to the final step. Taking expectations gives
\begin{align}
 \E\cost(S)
 &\le \left(\alpha_*-\frac1{500L}\right)\E\pref(\widehat y)
 \le \left(\alpha_*-\frac1{510L}\right)\LP(I).
 \label{eq:final-round}
\end{align}
The first inequality is \eqref{eq:grid-round} averaged over the covering
algorithm. For the second, substitute \eqref{eq:final-obj} and bound
the extra coefficient by \(1.5\cdot15/(10^7L)\) since the threshold
is less than \(1.5\). The difference between \(1/500\) and \(1/510\)
is \(1/25500\), which exceeds \(22.5/10^7\).

The conversion from \(L\) to the original facility count uses
\begin{equation}\label{eq:ceil-sqrt}
 2m\ge 2(L-1)^2+2=L^2+(L-2)^2\ge L^2 .
\end{equation}
The first inequality uses integrality of \(m\) and the strict lower
bound \((L-1)^2\) from the ceiling definition. The equality expands
the squares and the last bound drops a square. Thus \(510L\) is at
most \(750\sqrt m\), since twice the square of \(510\) is smaller
than the square of \(750\). This proves \eqref{eq:target}.

For time, the grid has at most \(1700n\) rows by \cref{thm:grid}.
Rounding up to a power of sixteen multiplies the horizon by less
than sixteen compared with \(2^{84}M\). Consequently
\[
                  NT=O\bigl((m+n)m\bigr)=O(m^2+mn).
\]
Indeed \(N=O(m+n)\) by the row bound and \(T=O(m)\) by the
choice of \(M\). Expanding the product gives the second expression. The other steps satisfy the
same time bound by \cref{thm:grid} and the initial facility scan.
The expectation includes all fair bits. The large universal constant
comes primarily from the horizon, which we chose to make the error
analysis uniform.
\end{proof}

\section{Deterministic algorithms and the integrality gap}
\label{sec:combining}

We now combine the components and prove the theorems of the
introduction.

\subsection{The threshold from one LP solution}

Let
\[
        s_*:=e^{\alpha_*-1},\qquad\text{so that}\qquad
        \beta-1=(\alpha_*-1)s_*.
\]

\begin{pseudocode}{LP solver, Rounding~1, and greedy augmentation}
\label{alg:threshold}
\begin{enumerate}
\item Solve the LP \eqref{eq:standard-lp}.  Retain an optimal
      rational solution $(x^*,y^*)$ and its costs $F^*,C^*$.
      If $C^*=0$, open a cheapest facility with $y_i^*>0$ in each
      zero-distance class containing a client, assign each client within
      its class and return.
\item Compute $\eta$ for $(x^*,y^*)$ by \cref{thm:rounding-bound} and choose a rational $s$ satisfying
      \begin{equation}
                 1<s<s_*,\qquad s_*-s\le\eta/2.
       \label{eq:scaling-factor-conditions}
      \end{equation}
\item Omit facilities with $y_i^*=0$ for this step only. Run
      Rounding~1 (Algorithm~\ref{alg:rounding}) on the restricted
      $(x^*,y^*)$ with opening costs $sf_i$ and the original distances.
      Call the returned set $S_0$.
\item Restore facilities and costs. Greedily augment $S_0$ and return it with nearest assignments.
\end{enumerate}
\end{pseudocode}

The LP is solved once, with the original opening costs.  The scaling
factor depends on $\eta$, and hence on the LP solution. The
guarantee of Rounding~1 for the costs $sf_i$ is relative to the same
solution $(x^*,y^*)$, as \cref{thm:greedy-augmentation} requires.
\Cref{sec:scaling-factor-choice} constructs $s$ in time polynomial in
the encoding length of $\eta$.

\begin{proof}[Proof of \cref{thm:main-simple}]
If $C^*=0$, the zero-distance construction costs at most $F^*$.
Otherwise, \cref{thm:rounding-bound} applied to $(x^*,y^*)$ with
opening costs $sf_i$ gives
\[
                  sF_0+C_0
                  \le sF^*+(\beta-\eta)C^*,
\]
where $F_0,C_0$ are the costs of $S_0$ in the original instance.
\Cref{thm:greedy-augmentation} with
$(\gamma_f,\gamma_c)=(1,\beta-\eta)$ gives
\[
 \cost(S)
 \le(1+\log s)F^*
          +\left(1+\frac{\beta-\eta-1}{s}\right)C^* .
\]
We bound the two coefficients separately.
\begin{equation}
 \begin{split}
 1+\log s&<1+\log s_*=\alpha_*,\\
 1+\frac{\beta-\eta-1}{s}
 &=\alpha_*+\frac{(\alpha_*-1)(s_*-s)-\eta}{s}
 \le\alpha_*-\frac{3\eta}{4s}<\alpha_*.
 \end{split}
 \label{eq:approximation-coefficients}
\end{equation}
The second bound uses $\alpha_*-1<1/2$ and
\eqref{eq:scaling-factor-conditions}.  Hence
$\cost(S)\le\alpha_*(F^*+C^*)=\alpha_*\LP$.

A polynomial-time LP algorithm returns an optimal solution of
polynomial encoding length.  Hence $\log(1/\xi)$ and
$\log(1/\eta)$ are polynomially bounded in the input length, and the
construction of $s$ and Rounding~1 run in polynomial time.  Greedy
augmentation makes at most $m$ additions and uses $O(m^2n)$
operations.
\end{proof}

The strict improvement $\eta$ depends on the fractional solution and
is not bounded away from zero across instances.

\subsection{The deterministic combinatorial algorithm}\label{sec:det-combine}

\begin{procedure}{Deterministic facility location without an LP solver}{alg:complete-algorithm}
\textbf{Input.} The same metric instance as in Algorithm~\ref{alg:quadratic-total}.
\begin{enumerate}
\item Run Algorithm~\ref{alg:capped-combinatorial-initializer} at accuracy
\(\gamma\) from \eqref{eq:final-parameters}. If the cost is zero, open
all free facilities, assign each client at distance zero and return.
\item Otherwise merge co-located facilities as in
\cref{sec:quadratic-rounding}. Apply Algorithm~\ref{alg:det-augment} to the
merged fractional solution and return the result.
\end{enumerate}
\end{procedure}

\begin{proof}[Deterministic part of \cref{thm:main-upper}]
Zero total cost means that each positive assignment uses a free facility
at distance zero. In the other case
\cref{thm:capped-combinatorial-initializer} gives fractional cost at
most \((1+6\gamma)\LP(I)\) and merging can only reduce it. By the
deterministic bound in \cref{thm:round}, the final ratio is bounded by
\[
 \left(\alpha_*-\frac1{500L}\right)(1+6\gamma)
       \le\alpha_*-\frac1{510L}
       \le\alpha_*-\frac1{750\sqrt m}.
\]
The first inequality bounds the increase by \(9\gamma\), less than
\(1/(25500L)\) by \eqref{eq:final-parameters}. The second uses
\eqref{eq:ceil-sqrt}. The fractional computation takes \(O(m^2n)\)
time since the inverse squared accuracy is \(O(m)\).
The remaining work takes \(O(m^2(m+n)l^{p-2})\) time by
\cref{thm:round}. This dominates the cost of computing the fractional
solution because \(p>2\) and \(l\ge1\), proving \eqref{eq:det-time}.
\end{proof}

\subsection{The integrality gap}

\begin{proof}[Upper bound in \cref{thm:main-finite-gap}]
Apply \cref{thm:round} after merging to an optimal fractional solution.
Some integral outcome costs at most its expectation.
For any instance with at most \(m\) facilities, its ceiling parameter
is at most \(\lceil\sqrt m\rceil\) by monotonicity. Thus
\[
              G(m)\le\alpha_*-\frac{1}{500\lceil\sqrt m\rceil}
                    \le\alpha_*-\frac{1}{710\sqrt m}.
\]
The first inequality drops the three nonnegative savings and takes
the supremum over instances. The second uses \eqref{eq:ceil-sqrt}
and the fact that twice the square of \(500\) is smaller than the
square of \(710\). The lower bound is in \cref{sec:finite-gap-order}.
\end{proof}

\section{Proof of the comparison inequality}
\label{sec:general-comparison-proof}

One charging argument proves three bounds. We give a self-contained
proof of the comparison theorem of OpenAI~\cite[Theorem~4.1]{OAI26},
stated as \cref{thm:core-finite-comparison}. The same argument proves
the first-iteration improvement of \cref{lem:first-iteration-improvement}
from the first version of this paper. For the new deterministic algorithm
we show that the argument works even when the positive part is taken
after averaging, as in \cref{lem:after-averaging}.

We use an affine upper bound for each summand and a convex function
to account for the total charge. We separate the common proof from
the two choices of scalar parameters. The ordinary and averaged
comparisons use the same parameters. The notation in this section
is local to it and \cref{sec:scalar-verification}.

\subsection{Four sufficient inequalities}

Fix $\ybar,y\in[0,1]$, and put
\[
 P=P(\ybar),\quad \mu_0=A(\ybar)-1-2\ybar P\ge0,\qquad a=1+\mu_0+2Py.
\]
We subtract $\varepsilon(r)D+B$ from a summand with distance $D$
and mean $r=\mathbb E_tq_{ti}$.  Here $B$ is constant in $r$, and
\begin{equation}
 B\ge0,\qquad \varepsilon(r)\le B\quad(0\le r\le1).
 \label{eq:general-correction-order}
\end{equation}
For the general comparison, the correction is nonnegative and bounds
the error due to the difference between $\ybar$ and $y$.  At $\ybar=y=1$,
we take $\varepsilon(r)=-cr^2$ and $B=0$; a negative correction gives
the desired improvement.  The argument treats these choices identically.
For $s\in\{0,1\}$, write
\[
 C_s=1-sP,\qquad b_s=(2-s)Py,\qquad
 \kappa_s(q)=\frac{P(1-q)(q-s)}{1-Pq}.
\]
Choose $k\ge0$ satisfying
\begin{equation}
                         P(1+k)^2\le4k,
 \label{eq:kappa-upper-bound}
\end{equation}
and set $k_s=(1-s)k$.  Then $\kappa_s(q)\le k_s$.
Indeed, $q-s\le(1-s)q$, and clearing the positive denominator gives
\[
 k(1-Pq)-Pq(1-q)
   =P\left(q-\frac{1+k}{2}\right)^2
                     +k-\frac{P(1+k)^2}{4}\ge0.
\]
We use this bound on $\kappa_s(q)$ in both applications.
Define
\begin{align}
 L_s(r)&=(C_s-\mu_0-b_s)r+\varepsilon(r),\notag\\
 K_s(r)&=C_s-k_s-b_sr+B,\label{eq:general-affine-functions}\\
 G(r)&=a(1-r).\notag
\end{align}
Inequality~\eqref{eq:scalar-inequality-one} below, together with
Jensen's inequality, gives the same coefficient $G(r)$ of $D$ for
$s=0$ and $s=1$.  We will average $K_s(r)$ over the indices $t$,
so $K_s$ must be affine in $r$; this is why $B$ is
constant.  No affineness of $L_s$ is required.

We will choose nonnegative parameters $d_0,d_1,H_0,H_1$
such that
\begin{equation}
 0\le H_0,H_1\le H_*:=\max(H_0,H_1)\le\min(d_0,d_1).
 \label{eq:parameter-order}
\end{equation}
The following four conditions are sufficient:
\begin{gather}
 L_s(r)\ge\frac{C_sPr(1-r)}{1-Pr}
              \qquad(0\le r\le1),\label{eq:scalar-inequality-one}\\
 K_s(r)\ge d_sG(r)
              \qquad(0\le r\le1),\label{eq:scalar-inequality-two}\\
 K_s(r)L_s(r)+\{(C_sH_s-b_s)r+B\}G(r)\ge0
              \qquad(0<r<1),\label{eq:scalar-inequality-three}\\
 K_s(q)+d_t\{k_s-\kappa_s(q)\}\ge H_t
              \qquad(0\le q\le1,\ t\in\{0,1\}).
 \label{eq:scalar-inequality-four}
\end{gather}
Each inequality holds for both choices of $s$.

\paragraph{Roadmap.}
The comparison is an inequality on average: an individual summand may
be positive.  After subtracting its correction, call the summand
$F_i$.  Inequalities \eqref{eq:scalar-inequality-one} and
\eqref{eq:scalar-inequality-two} show that $F_i>0$ is possible only if
$D_i>d_{s_i}$.  Inequality \eqref{eq:scalar-inequality-three} bounds
such a summand by $\mathbb E_t(H_{s_i}-D_t)_+$.  Inequalities
\eqref{eq:scalar-inequality-four} and \eqref{eq:scalar-inequality-two}
show that the summands with small $D_i$ are negative enough to pay for
this; the two bounds cancel after averaging, by interchanging the two
independent indices.

\subsection{Bounding the summands}

\begin{lemma}[The charging argument]
\label[lemma]{lem:general-charging}
For admissible data (\cref{def:comparison-expression}),
suppose $s_i\in\{0,1\}$ for every index $i$.
Parameters satisfying the preceding scalar conditions give
\[
              \mathcal E_{\ybar,y}
                 \le B+\mathbb E_i[\varepsilon(\rho_i)D_i].
\]
\end{lemma}

\begin{proof}
Subtract $\varepsilon(\rho_i)D_i+B$ from the summand indexed by $i$
in $\mathcal E_{\ybar,y}$, and call the result $F_i$.
It remains to prove $\mathbb E_iF_i\le0$.

\paragraph{An affine upper bound.}
Fix an index $i$ and omit it from the notation.  Write $D=D_i$, $R=\mathcal R_i$,
$Z=D_t$, $q=q_{ti}$, $r=\mathbb E_tq$, and $s=s_i$.
Use $C,b,k,L,K$ for the quantities with subscript $s$, and put
$\delta(q)=k-\kappa_s(q)\ge0$.
In particular, $\mathbb E_tZ=1$.
The corrected summand is
\begin{align*}
 F={}&C(1-r)R+r\{\mu_0 D+b(D+1)\}-C(D+1)\\
    &-\mathbb E_t(1-q)(Z-aD)_+-\varepsilon(r)D-B.
\end{align*}
For $q<1$ multiply the admissibility condition
$R(1-Pq)\le D+Z$ by $1-q$. At $q=1$ the resulting inequality is
$0\le0$ since both sides vanish.  Apply it and the inequality
$(Z-aD)_+\ge Z-aD$.
The coefficient of $Z$ is
\[
 \frac{C(1-q)}{1-Pq}-(1-q)=\kappa_s(q).
\]
Writing this coefficient as $k-\delta(q)$ and using
$\mathbb E_tZ=1$ changes the constant $-C+br-B$ to $-K(r)$.
The remaining coefficient of $D$ is
\[
 a(1-r)-L(r)+C\{\mathbb E_t\psi(q)-(1-r)\},
 \qquad \psi(q)=\frac{1-q}{1-Pq}.
\]
The function $\psi$ is concave:
$\psi''(q)=-2P(1-P)/(1-Pq)^3<0$.
Jensen's inequality and \eqref{eq:scalar-inequality-one} therefore give
\[
 C\{\mathbb E_t\psi(q)-(1-r)\}
 \le\frac{CPr(1-r)}{1-Pr}\le L(r).
\]
Thus the coefficient of $D$ is at most $a(1-r)=G(r)$, and
\begin{equation}
 F\le V(D):=DG(r)-K(r)-\mathbb E_t[\delta(q)Z].
 \label{eq:affine-upper-bound}
\end{equation}

At $r=1$, this bound is nonpositive because $G(1)=0$ and $K(1)\ge0$.
At $r=0$, every index $t$ with positive probability has $q=0$, so $R\le D+1$.
Also $\varepsilon(0)=L_s(0)\ge0$ by \eqref{eq:scalar-inequality-one}, and
$B\ge0$; the corrected summand is again nonpositive.
Consequently, $F>0$ implies $0<r<1$ and
\begin{equation}
                           D>K(r)/G(r)\ge d_s.
 \label{eq:positive-summand-distance}
\end{equation}
This proves the required implication.

\paragraph{The case $D>d_s$.}
We show that every summand with $D>d_s$ satisfies
\begin{equation}
                         F\le\mathbb E_t(H_s-Z)_+.
 \label{eq:bound-for-large-distance}
\end{equation}
It suffices to consider $F>0$.  Define
\[
                   U=D+\frac{br-B-L(r)D}{Cr}.
\]
By the definition of $L$, this rewrites the corrected summand as
\[
 F=C\{(1-r)R+rU-D-1\}
             -\mathbb E_t(1-q)(Z-aD)_+.
\]
The choice of $U$ makes comparisons with $q<1$ nonpositive; the
third scalar inequality will bound the remaining comparisons, where
$q=1$.  Indeed, since $Cr-L(r)-br+B=\mu_0 r+B-\varepsilon(r)\ge0$, inequality
\eqref{eq:scalar-inequality-one} gives
\[
 U\le(D+1)\left(1-\frac{L(r)}{Cr}\right)
                  \le\frac{(D+1)(1-P)}{1-Pr}.
\]
Since $F>0$ and $(Z-aD)_+\ge0$,
\[
 R>\frac{D+1-rU}{1-r}\ge\frac{U}{1-P}.
\]
The second inequality is the preceding bound on $U$, rearranged.
Thus $U<(1-P)R$.

For an index $t$ with $q<1$, this strict inequality and the radius
condition imply
\[
                    (1-q)R+qU\le R(1-Pq)\le D+Z.
\]
These indices contribute at most zero.  Only indices with $q=1$ can
make a positive contribution, and hence
\[
                          F\le C\mathbb E_t(U-D-Z)_+.
\]
Finally,
\[
 U-D\le\frac{br-B-L(r)K(r)/G(r)}{Cr}\le H_s.
\]
Here we used \eqref{eq:positive-summand-distance}, the nonnegativity of
$L$ from \eqref{eq:scalar-inequality-one}, and \eqref{eq:scalar-inequality-three}, in
that order.
Because $C\le1$, this proves \eqref{eq:bound-for-large-distance}.

\paragraph{The remaining terms.}
Let
\[
 \mathcal T=\{i:D_i>d_{s_i}\},\qquad
 W(D)=\mathbb E_t\!\left[
       \mathbf1_{\{t\in\mathcal T\}}(H_{s_t}-D)_+\right].
\]
For each $i\in\mathcal T$, the preceding bound gives
$F_i\le\mathbb E_t(H_{s_i}-D_t)_+$.
The function $W$ collects these quantities with the indices interchanged.
It is convex and vanishes for $D\ge H_*$.
In particular, $W(D_i)=0$ for every $i\in\mathcal T$.
See Figure~\ref{fig:convex-function}.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
  % Schematic coordinates: the labels, not the spacing, specify the order.
  \path[use as bounding box] (-.55,-.48) rectangle (9.15,2.25);
  \draw[->,black!65,line width=.45pt] (0,0) -- (8.85,0);
  \draw[->,black!65,line width=.45pt] (0,0) -- (0,2.02);
  \node[anchor=south] at (0,2.05) {$W(D)$};
  \node[anchor=west] at (8.93,0) {$D$};
  \node[anchor=north east,inner sep=2pt] at (0,0) {$0$};

  \draw[densely dashed,inkblue!35,line width=.45pt]
       (1.9,0) -- (1.9,.66);
  \draw[inkblue,line width=1.15pt,line join=round]
       (0,1.76) -- (1.9,.66) -- (4.05,0) -- (8.42,0);

  \foreach \x in {1.9,4.05,5.25,6.5}
    \draw[black!65,line width=.45pt] (\x,.065) -- (\x,-.065);
  \node[anchor=north,inner sep=2.5pt] at (1.9,-.065) {$H_1$};
  \node[anchor=north,inner sep=2.5pt] at (4.05,-.065) {$H_0=H_*$};
  \node[anchor=north,inner sep=2.5pt] at (5.25,-.065) {$d_1$};
  \node[anchor=north,inner sep=2.5pt] at (6.5,-.065) {$d_0$};

  \node[align=center,text=inkblue,text width=3.8cm]
       at (6.65,1.32) {$W(D_i)=0$\\for every $i\in\mathcal T$};
  \draw[->,inkblue!75,line width=.55pt]
       (7.48,.94) -- (7.48,.14);
\end{tikzpicture}
\caption{The function $W(D)$, shown schematically for
$H_1<H_0=H_*<d_1<d_0$, with both values of $s_t$ represented in
$\mathcal T$.  It is convex, and $W(D_i)=0$ for every
$i\in\mathcal T$.  Equal values of $H_0,H_1$, or the absence of one
value of $s_t$ from $\mathcal T$, remove a bend.}
\label{fig:convex-function}
\end{figure}

For a summand with $D\in[0,H_*]$, we prove
\begin{equation}
                                  F\le-W(D).
 \label{eq:bound-for-small-distance}
\end{equation}
Hold the data $(q,Z)$, the value of $s$, and the set $\mathcal T$ fixed.
Then $V+W$ is convex in its argument, so its values at $0$ and $H_*$
suffice.  These endpoint evaluations are purely algebraic;
\eqref{eq:affine-upper-bound} is used only at the given distance $D$.

At $D=H_*$, we have $W(H_*)=0$ and
\[
                         V(H_*)\le H_*G(r)-K(r)\le0.
\]
Here $G(r)\ge0$, $H_*\le d_s$, and $K(r)\ge d_sG(r)$.
At $D=0$, affineness gives $K_s(r)=\mathbb E_tK_s(q)$.
Also $Z>d_{s_t}$ for $t\in\mathcal T$.  Thus
\begin{align*}
 V(0)+W(0)
 &\le-\mathbb E_tK_s(q)
       +\mathbb E_t\!\left[\mathbf1_{\{t\in\mathcal T\}}
                 \{H_{s_t}-d_{s_t}\delta(q)\}\right]\\
 &\le-\mathbb E_t\!\left[
            \mathbf1_{\{t\notin\mathcal T\}}K_s(q)\right]\le0,
\end{align*}
by \eqref{eq:scalar-inequality-four} and $K_s(q)\ge0$.
Convexity proves \eqref{eq:bound-for-small-distance}.
For $i\notin\mathcal T$ with $D_i>H_*$, we have $F_i\le0$ by
\eqref{eq:positive-summand-distance} and $W(D_i)=0$.
Thus \eqref{eq:bound-for-small-distance} holds for every $i\notin\mathcal T$.

\paragraph{Summing the inequalities.}
Sum the bounds for $i\in\mathcal T$ and $i\notin\mathcal T$.
Since $W(D_i)=0$ for $i\in\mathcal T$, the result is
\begin{align*}
 \mathbb E_iF_i
 &\le\mathbb E_i\!\left[
       \mathbf1_{\{i\in\mathcal T\}}
                    \mathbb E_t(H_{s_i}-D_t)_+\right]
                         -\mathbb E_iW(D_i)\\
 &=\mathbb E_tW(D_t)-\mathbb E_iW(D_i)=0.
\end{align*}
This proves the lemma.
\end{proof}

\paragraph{Why averaging first suffices.}
The argument also proves \cref{lem:general-charging} with
\(\widetilde{\mathcal E}_{\ybar,y}\) from
\cref{lem:after-averaging} in place of \(\mathcal E_{\ybar,y}\).
Indeed the only two lower bounds we used on the subtracted term were
\[
   \bigl(\E_t[(1-q)(Z-aD)]\bigr)_+
         \ge \E_t[(1-q)(Z-aD)], \qquad
   \bigl(\E_t[(1-q)(Z-aD)]\bigr)_+\ge0 .
\]
The first is the defining bound by the argument of the positive
part and yields \eqref{eq:affine-upper-bound}. The second is
nonnegativity, used when \(r=0\) and in the large-distance estimate.
There we may drop the entire subtraction before distinguishing
\(q=1\) from \(q<1\). All subsequent bounds and the cancellation
between the two indices are unchanged.

\subsection{Recovering the stated comparison theorem}

The general comparison uses a constant correction in $r$.
The following scalar statement supplies its parameters.

\begin{lemma}[Scalar choices for the general comparison]
\label[lemma]{lem:general-scalar-choices}
For $0\le \ybar\le1$, $0\le w\le1-\ybar$, $y=\ybar+w$, and $z=Pw^2$,
there are $\lambda\in[0,1]$, $\nu=2-\lambda$, and parameters
$k,d_s,H_s$, with $k_s=(1-s)k$, satisfying all the preceding scalar conditions with
\[
                    \varepsilon(r)=\lambda z,\qquad B=\nu z.
\]
\end{lemma}

The explicit choices appear in \cref{sec:comparison-parameter-values},
and \cref{sec:scalar-verification} verifies their constraints.
The choices of $\lambda,\nu,k,d_s,H_s$ use only $\ybar$.
The correction terms also use $w$ through $z$. These choices are
common to all summands and independent of the comparison matrix.

\begin{proof}[Proof of \cref{thm:core-finite-comparison,lem:after-averaging}]
For fixed distances, radii, and comparison matrix, the expression
$\mathcal E_{\ybar,y}$ is affine in each $s_i$.
It is therefore enough to prove the claim when every $s_i$ is zero
or one.
The expression is also nondecreasing in $y$: its explicit
$y$-dependent term increases, and the subtracted term involving
$(D_t-(1+\mu_0+2Py)D_i)_+$ decreases.

The same statements hold for the expression with averaging first.
The new subtraction is independent of $s_i$, and its argument is
nonincreasing in $y$ because $a$ is nondecreasing in $y$. Thus the
following calculation applies to both expressions.

If $y\le \ybar$, apply Lemmas~\ref{lem:general-scalar-choices}
and~\ref{lem:general-charging} at $w=0$ to obtain
$\mathcal E_{\ybar,y}\le\mathcal E_{\ybar,\ybar}\le0$.
If $y\ge \ybar$, put $w=y-\ybar$.  Since the distances have mean one,
the correction has average $(\lambda+\nu)z=2Pw^2$.
The same lemmas therefore give
\[
          \mathcal E_{\ybar,y}\le2Pw^2
                  \le\frac{2P(y-\ybar)^2}{y},
\]
because $y\le1$.
These are the required bounds in both cases.
\end{proof}

\subsection{The improved inequality at the initial state}
\label{sec:first-iteration-inequality}

At $\ybar=y=1$, the same charging argument gives the additional
term $-c\,\mathbb E_i[\rho_i^2D_i]$ in the comparison bound.  We prove
Lemma~\ref{lem:first-iteration-improvement} by applying
Lemma~\ref{lem:general-charging} with a negative correction term.
We use $d_0=d_1=H_0=H_1=h$ and verify the four inequalities directly.

Abbreviate the initial coefficients by
\[
 P=P(1)=1-2/e,\qquad a=A(1)=2-P,\qquad \mu_0=\mu_0(1)=1-3P.
\]
Without a correction, $L_s(r)=Pr$ for $s=0$ and $s=1$.
Inequality~\eqref{eq:scalar-inequality-one} is stronger when $s=0$; in that case,
the difference between its two sides is
\[
 Pr-\frac{Pr(1-r)}{1-Pr}=\frac{P(1-P)r^2}{1-Pr}.
\]
This quadratic slack suggests the correction $\varepsilon(r)=-cr^2$.
Under $k\le P$, the smaller of $K_0(0),K_1(0)$ is $1-P$.
We therefore choose $h$ so that $ah=1-P$:
\begin{equation}
 h=\frac{1-P}{2-P},\qquad ah=1-P.
 \label{eq:common-parameter}
\end{equation}
Here $0<P<1/3$, so $0<h<1$.  Choose $c,k$ satisfying
\begin{gather}
 0<c\le P/2,\qquad 0<k\le P,\qquad P(1+k)^2\le4k,
 \label{eq:first-iteration-parameter-order}\\
 2P\le h(1+P-c),
 \label{eq:first-iteration-condition-one}\\
 2P\le(1-h)(1-k).
 \label{eq:first-iteration-condition-two}
\end{gather}
The paragraph on explicit constants below verifies these conditions for
absolute rational choices of $c,k$.

For Lemma~\ref{lem:general-charging}, take
\[
 \varepsilon(r)=-cr^2,\qquad B=0,\qquad
 d_0=d_1=H_0=H_1=h,\qquad k_s=(1-s)k.
\]
Then $B\ge0$ and $\varepsilon\le B$.
Affineness in each $s_i$ allows us to restrict to $s_i\in\{0,1\}$;
the inequalities below in fact hold for all $0\le s\le1$.
Put $C=1-sP$ and $b=(2-s)P$.
Since $\mu_0+b=C-P$, the functions in that lemma become
\begin{equation}
 L(r)=r(P-cr),\quad K(r)=C-k_s-br,\quad
 G(r)=a(1-r).
 \label{eq:first-iteration-functions}
\end{equation}
We verify its four conditions directly.

\paragraph{The first inequality.}
Inequality~\eqref{eq:kappa-upper-bound} is included in
\eqref{eq:first-iteration-parameter-order}, so $\kappa_s(q)\le k_s$.
For \eqref{eq:scalar-inequality-one}, the displayed slack dominates $cr^2$
because $c\le P/2\le P(1-P)$.  Hence
\[
 L(r)=Pr-cr^2
 \ge\frac{Pr(1-r)}{1-Pr}
 \ge\frac{CPr(1-r)}{1-Pr}.
\]

\paragraph{The second and third inequalities.}
The definition of $G$ gives the exact identity
\[
 K(r)-hG(r)=(1-s)(P-k)+r(1-P-b)\ge0,
\]
because $k\le P$, $b\le2P$, and $P<1/3$.
This proves \eqref{eq:scalar-inequality-two}.

For \eqref{eq:scalar-inequality-three}, put $T(r)=(Ch-b)r$.  The identity
\[
 KL+TG=L(K-hG)+G(T+hL)
\]
reduces \eqref{eq:scalar-inequality-three} to $T+hL\ge0$, since
$L,G\ge0$ and $K-hG\ge0$.  In fact,
\begin{align*}
 T+hL
 &=r\{h(C+P-cr)-b\}\\
 &=r\bigl[\{h(1+P-c)-2P\}
                  +sP(1-h)+hc(1-r)\bigr]\ge0.
\end{align*}

\paragraph{The fourth inequality.}
Since $h\le1-P$ and $b\ge P$,
\[
 h\kappa_s(q)
 \le\frac{hP(1-q)}{1-P}
 \le b(1-q).
\]
Consequently,
\begin{align*}
 K_s(q)+h\{k_s-\kappa_s(q)\}
 &\ge C-b-(1-h)k_s\\
 &\ge1-2P-(1-h)k\ge h,
\end{align*}
where the last step is \eqref{eq:first-iteration-condition-two}.
This is \eqref{eq:scalar-inequality-four} for both values of $t$.

All hypotheses of Lemma~\ref{lem:general-charging} hold.  Its conclusion
with $\varepsilon(r)=-cr^2$ is exactly
\[
                 \mathcal E_{1,1}
                    \le-c\,\mathbb E_i[\rho_i^2D_i],
\]
which proves the stronger inequality at $\ybar=y=1$.

\paragraph{Explicit constants.}
\label{sec:first-iteration-parameters}
Here $P=P(1)=1-2/e$.  Choose
\[
 c=\frac1{100},\qquad k=\frac2{25},\qquad
                         h=\frac{1-P}{2-P}.
\]
The parameter $h$ satisfies $h(2-P)=1-P$ by definition.
It is used only in the proof; the algorithm needs the
rational constant $c$.

Summing the exponential series through degree three and bounding the
remaining tail geometrically gives
\[
 \frac83<e<\frac83+\frac{1/4!}{1-1/5}=\frac{87}{32},
       \qquad \frac14<P<\frac{23}{87}<\frac{53}{200}.
\]
Thus $0<c<P/2$, $0<h<1$, and $0<k<P$.  To verify
\eqref{eq:kappa-upper-bound}, compute
\[
 4k-P(1+k)^2
    \ge\frac8{25}-\frac{53}{200}\left(\frac{27}{25}\right)^2
    =\frac{1363}{125000}>0.
\]

Substituting $h$ into the two remaining scalar inequalities
leaves quadratic numerators:
\begin{align*}
 (2-P)\{h(1+P-c)-2P\}
      &=1-4P+P^2-c(1-P),\\
 (2-P)\{(1-h)(1-k)-2P\}
      &=1-k-4P+2P^2.
\end{align*}
Both right sides decrease on $[1/4,53/200]$.  At $P=53/200$ they
equal $23/8000$ and $9/20000$, respectively, and hence are positive
throughout the interval.  This verifies
\eqref{eq:first-iteration-parameter-order} and
\eqref{eq:common-parameter}--
\eqref{eq:first-iteration-condition-two}.

\paragraph{AI Use Statement.}
The first version of this work resulted from extensive interaction
between the authors and OpenAI Astra and Gemini 4 Argon and Carbon
models, with the authors providing suggestions and critically checking
model responses through iterative exchanges. These models were also used
for writing through detailed prompts from the authors. Throughout that
process, the authors directed the work and evaluated the proposed ideas
and arguments. The \href{https://github.com/hajiaghayi/Facility}{Lean
formalization} produced with the Gemini models concerns the main
theorem of the first version.

\begingroup
\small
\raggedright
\setlength{\bibsep}{3pt}
\interlinepenalty=10000
\bibliographystyle{plainnat}
\bibliography{FacilityLocation}

@inproceedings{STA97,
  author = {David B. Shmoys and {\'E}va Tardos and Karen Aardal},
  title = {Approximation Algorithms for Facility Location Problems (Extended Abstract)},
  booktitle = {Proceedings of the 29th Annual ACM Symposium on Theory of Computing},
  pages = {265--274},
  year = {1997},
  doi = {10.1145/258533.258600}
}

@inproceedings{GK98,
  author = {Sudipto Guha and Samir Khuller},
  title = {Greedy Strikes Back: Improved Facility Location Algorithms},
  booktitle = {Proceedings of the 9th Annual ACM-SIAM Symposium on Discrete Algorithms},
  pages = {649--657},
  year = {1998},
  url = {https://www.cs.umd.edu/users/samir/grant/gk98.ps},
  note = {Journal version in Journal of Algorithms 31(1), 1999}
}

@article{GK99,
  author = {Sudipto Guha and Samir Khuller},
  title = {Greedy Strikes Back: Improved Facility Location Algorithms},
  journal = {Journal of Algorithms},
  volume = {31},
  number = {1},
  pages = {228--248},
  year = {1999},
  doi = {10.1006/jagm.1998.0993},
  note = {Preliminary version in SODA 1998},
  url = {https://www.cs.umd.edu/users/samir/grant/gk98.ps}
}

@article{CS03,
  author = {Fabi{\'a}n A. Chudak and David B. Shmoys},
  title = {Improved Approximation Algorithms for the Uncapacitated Facility Location Problem},
  journal = {SIAM Journal on Computing},
  volume = {33},
  number = {1},
  pages = {1--25},
  year = {2003},
  doi = {10.1137/S0097539703405754}
}

@article{CG05,
  author = {Moses Charikar and Sudipto Guha},
  title = {Improved Combinatorial Algorithms for Facility Location Problems},
  journal = {SIAM Journal on Computing},
  volume = {34},
  number = {4},
  pages = {803--824},
  year = {2005},
  doi = {10.1137/S0097539701398594},
  note = {Preliminary version in FOCS 1999}
}

@article{JV01,
  author = {Kamal Jain and Vijay V. Vazirani},
  title = {Approximation Algorithms for Metric Facility Location and {$k$}-Median Problems Using the Primal-Dual Schema and {Lagrangian} Relaxation},
  journal = {Journal of the ACM},
  volume = {48},
  number = {2},
  pages = {274--296},
  year = {2001},
  doi = {10.1145/375827.375845}
}

@inproceedings{JMS02,
  author = {Kamal Jain and Mohammad Mahdian and Amin Saberi},
  title = {A New Greedy Approach for Facility Location Problems},
  booktitle = {Proceedings of the 34th Annual ACM Symposium on Theory of Computing},
  pages = {731--740},
  year = {2002},
  doi = {10.1145/509907.510012}
}

@article{JMM03,
  author = {Kamal Jain and Mohammad Mahdian and Evangelos Markakis and Amin Saberi and Vijay V. Vazirani},
  title = {Greedy Facility Location Algorithms Analyzed Using Dual Fitting with Factor-Revealing {LP}},
  journal = {Journal of the ACM},
  volume = {50},
  number = {6},
  pages = {795--824},
  year = {2003},
  doi = {10.1145/950620.950621},
  eprint = {cs/0207028},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/cs/0207028}
}

@inproceedings{Sviridenko2002,
  author = {Maxim Sviridenko},
  title = {An Improved Approximation Algorithm for the Metric Uncapacitated Facility Location Problem},
  booktitle = {Integer Programming and Combinatorial Optimization (IPCO 2002)},
  series = {Lecture Notes in Computer Science},
  volume = {2337},
  pages = {240--257},
  year = {2002},
  doi = {10.1007/3-540-47867-1_18},
  publisher = {Springer}
}

@article{MYZ06,
  author = {Mohammad Mahdian and Yinyu Ye and Jiawei Zhang},
  title = {Approximation Algorithms for Metric Facility Location Problems},
  journal = {SIAM Journal on Computing},
  volume = {36},
  number = {2},
  pages = {411--432},
  year = {2006},
  doi = {10.1137/S0097539703435716},
  url = {https://web.stanford.edu/~yyye/myz-final.pdf}
}

@article{BA10,
  author = {Jaros{\l}aw Byrka and Karen Aardal},
  title = {An Optimal Bifactor Approximation Algorithm for the Metric Uncapacitated Facility Location Problem},
  journal = {SIAM Journal on Computing},
  volume = {39},
  number = {6},
  pages = {2212--2231},
  year = {2010},
  doi = {10.1137/070708901},
  eprint = {cs/0703010},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/cs/0703010},
  note = {Preliminary version by Byrka in APPROX 2007}
}

@article{Li13,
  author = {Shi Li},
  title = {A 1.488 Approximation Algorithm for the Uncapacitated Facility Location Problem},
  journal = {Information and Computation},
  volume = {222},
  pages = {45--58},
  year = {2013},
  doi = {10.1016/j.ic.2012.01.007},
  url = {https://tcs.nju.edu.cn/shili/papers/UFL-IC2013.pdf},
  note = {Preliminary version in ICALP 2011}
}

@techreport{Vygen05,
  author = {Jens Vygen},
  title = {Approximation Algorithms for Facility Location Problems (Lecture Notes)},
  institution = {Research Institute for Discrete Mathematics, University of Bonn},
  number = {05950},
  year = {2005},
  url = {https://www.or.uni-bonn.de/~vygen/files/fl.pdf}
}

@inproceedings{DinurSteurer14,
  author = {Irit Dinur and David Steurer},
  title = {Analytical Approach to Parallel Repetition},
  booktitle = {Proceedings of the 46th Annual ACM Symposium on Theory of Computing},
  pages = {624--633},
  year = {2014},
  doi = {10.1145/2591796.2591884},
  eprint = {1305.1979},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1305.1979}
}

@article{LiSvensson2016,
  author = {Shi Li and Ola Svensson},
  title = {Approximating {$k$}-Median via Pseudo-Approximation},
  journal = {SIAM Journal on Computing},
  volume = {45},
  number = {2},
  pages = {530--547},
  year = {2016},
  doi = {10.1137/130938645},
  note = {Preliminary version in STOC 2013}
}

@inproceedings{CohenAddadEtAl2023LMP,
  author = {Vincent Cohen-Addad and Fabrizio Grandoni and Euiwoong Lee and Chris Schwiegelshohn},
  title = {Breaching the 2 {LMP} Approximation Barrier for Facility Location with Applications to {$k$}-Median},
  booktitle = {Proceedings of the 2023 Annual ACM-SIAM Symposium on Discrete Algorithms},
  pages = {940--986},
  year = {2023},
  doi = {10.1137/1.9781611977554.ch37},
  eprint = {2207.05150},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2207.05150},
  note = {Revised full version arXiv:2207.05150v2, 28 January 2026}
}

@inproceedings{CohenAddadEtAl2025KMedian,
  author = {Vincent Cohen-Addad and Fabrizio Grandoni and Euiwoong Lee and Chris Schwiegelshohn and Ola Svensson},
  title = {A {$(2+\varepsilon)$}-Approximation Algorithm for Metric {$k$}-Median},
  booktitle = {Proceedings of the 57th Annual ACM Symposium on Theory of Computing},
  pages = {615--624},
  year = {2025},
  doi = {10.1145/3717823.3718299},
  eprint = {2503.10972},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/2503.10972}
}

@inproceedings{BGH26Clustering,
  author = {Jaros{\l}aw Byrka and Yuhao Guo and Yang Hu and Shi Li and Chengzhang Wan and Zaixuan Wang},
  title = {{$k$}-Clustering via Iterative Randomized Rounding},
  booktitle = {Proceedings of the 67th IEEE Symposium on Foundations of Computer Science},
  year = {2026},
  eprint = {2604.06046},
  archivePrefix = {arXiv},
  primaryClass = {cs.DS},
  url = {https://arxiv.org/abs/2604.06046}
}

@misc{OAI26,
  author = {{OpenAI}},
  title = {The Approximation Threshold for Metric {$k$}-Median},
  year = {2026},
  month = sep,
  howpublished = {OpenAI Math Release preprint},
  note = {Manuscript dated 24 September 2026},
  url = {https://github.com/openai/math/blob/main/preprints/The-Approximation-Threshold-for-Metric-k-Median-September-24-2026/main.pdf}
}

@misc{BGH26,
  author = {Jaros{\l}aw Byrka and Yuhao Guo and Yang S. Hu and Shi Li and Yongho Shin and Phanu Vajanopath and Chengzhang Wan and Zaixuan Wang},
  title = {Iterative Randomized Rounding for {$k$}-Median in General and {Euclidean} Metrics},
  year = {2026},
  month = nov,
  eprint = {2610.31229},
  archivePrefix = {arXiv},
  primaryClass = {cs.DS},
  doi = {10.48550/arXiv.2610.31229},
  url = {https://arxiv.org/abs/2610.31229v2},
  note = {Version 2, 5 November 2026}
}

@article{GandhiKhullerParthasarathySrinivasan2006,
  author = {Rajiv Gandhi and Samir Khuller and Srinivasan Parthasarathy and Aravind Srinivasan},
  title = {Dependent Rounding and Its Applications to Approximation Algorithms},
  journal = {Journal of the ACM},
  volume = {53},
  number = {3},
  pages = {324--360},
  year = {2006},
  doi = {10.1145/1147954.1147956},
  url = {https://www.cs.umd.edu/~srin/PDF/2005/depround-dec05.pdf}
}

@inproceedings{Thorup03,
  author = {Mikkel Thorup},
  title = {Quick and Good Facility Location},
  booktitle = {Proceedings of the Fourteenth Annual ACM--SIAM Symposium on Discrete Algorithms},
  year = {2003},
  pages = {178--185}
}

@misc{Young15Nearly,
  author = {Neal E. Young},
  title = {Nearly Linear-Work Algorithms for Mixed Packing/Covering and Facility-Location Linear Programs},
  year = {2016},
  note = {Working paper; arXiv:1407.3015},
  eprint = {1407.3015},
  archivePrefix = {arXiv},
  url = {https://www.cs.ucr.edu/~neal/publication/Young15Nearly.pdf}
}

@article{KoufogiannakisYoung2014,
  author = {Christos Koufogiannakis and Neal E. Young},
  title = {A Nearly Linear-Time {PTAS} for Explicit Fractional Packing and Covering Linear Programs},
  journal = {Algorithmica},
  volume = {70},
  number = {4},
  pages = {648--674},
  year = {2014},
  doi = {10.1007/s00453-013-9771-6},
  url = {https://www.cs.ucr.edu/~neal/publication/Koufogiannakis13Nearly.pdf}
}

@article{LunEtAl06,
  author = {Desmond S. Lun and Niranjan Ratnakar and Muriel M{\'e}dard and Ralf Koetter and David R. Karger and Tracey Ho and Ebad Ahmed and Fang Zhao},
  title = {Minimum-Cost Multicast over Coded Packet Networks},
  journal = {IEEE Transactions on Information Theory},
  volume = {52},
  number = {6},
  pages = {2608--2623},
  year = {2006},
  doi = {10.1109/TIT.2006.874523},
  url = {https://www.mit.edu/~medard/papers/mcm_coded_netw_final.pdf}
}

@article{MettuPlaxton03,
  author = {Ramgopal R. Mettu and C. Greg Plaxton},
  title = {The Online Median Problem},
  journal = {SIAM Journal on Computing},
  volume = {32},
  number = {3},
  pages = {816--832},
  year = {2003},
  doi = {10.1137/S0097539701383443},
  url = {https://www.math.uwaterloo.ca/~cswamy/courses/co759/agt-material/mettup-ufl.pdf}
}

@inproceedings{BCIS05,
  author = {Mihai B{\u a}doiu and Artur Czumaj and Piotr Indyk and Christian Sohler},
  title = {Facility Location in Sublinear Time},
  booktitle = {Automata, Languages and Programming (ICALP 2005)},
  series = {Lecture Notes in Computer Science},
  volume = {3580},
  pages = {866--877},
  year = {2005},
  publisher = {Springer},
  doi = {10.1007/11523468_70},
  url = {https://people.csail.mit.edu/indyk/fl.pdf}
}

@article{Thorup05,
  author = {Mikkel Thorup},
  title = {Quick {$k$}-Median, {$k$}-Center, and Facility Location for Sparse Graphs},
  journal = {SIAM Journal on Computing},
  volume = {34},
  number = {2},
  pages = {405--432},
  year = {2005},
  doi = {10.1137/S0097539701388884},
  note = {Preliminary version in ICALP 2001}
}

@article{AllenZhuOrecchia19,
  author = {Zeyuan Allen-Zhu and Lorenzo Orecchia},
  title = {Nearly Linear-Time Packing and Covering {LP} Solvers},
  journal = {Mathematical Programming},
  volume = {175},
  number = {1--2},
  pages = {307--353},
  year = {2019},
  doi = {10.1007/s10107-018-1244-x},
  url = {https://arxiv.org/abs/1411.1124}
}

@article{JuditskyNemirovskiTauvel11,
  author = {Anatoli Juditsky and Arkadi Nemirovski and Claire Tauvel},
  title = {Solving Variational Inequalities with Stochastic {Mirror-Prox} Algorithm},
  journal = {Stochastic Systems},
  volume = {1},
  number = {1},
  pages = {17--58},
  year = {2011},
  doi = {10.1214/10-SSY011},
  url = {https://www2.isye.gatech.edu/~nemirovs/StochSystems2011.pdf}
}

@inproceedings{CarmonJinSidfordTian20,
  author = {Yair Carmon and Yujia Jin and Aaron Sidford and Kevin Tian},
  title = {Coordinate Methods for Matrix Games},
  booktitle = {61st IEEE Annual Symposium on Foundations of Computer Science (FOCS)},
  pages = {283--293},
  year = {2020},
  doi = {10.1109/FOCS46700.2020.00035},
  url = {https://arxiv.org/abs/2009.08447}
}

@article{Walker77,
  author = {Alastair J. Walker},
  title = {An Efficient Method for Generating Discrete Random Variables with General Distributions},
  journal = {ACM Transactions on Mathematical Software},
  volume = {3},
  number = {3},
  pages = {253--256},
  year = {1977},
  doi = {10.1145/355744.355749}
}

@article{Vose91,
  author = {Michael D. Vose},
  title = {A Linear Algorithm for Generating Random Numbers with a Given Distribution},
  journal = {IEEE Transactions on Software Engineering},
  volume = {17},
  number = {9},
  pages = {972--975},
  year = {1991},
  doi = {10.1109/32.92917}
}

@article{ChorGoldreich89,
  author = {Benny Chor and Oded Goldreich},
  title = {On the Power of Two-Point Based Sampling},
  journal = {Journal of Complexity},
  volume = {5},
  number = {1},
  pages = {96--106},
  year = {1989},
  doi = {10.1016/0885-064X(89)90015-0}
}

@inproceedings{AlmanEtAl25,
  author={Josh Alman and Ran Duan and Virginia {Vassilevska Williams} and Yinzhan Xu and Zixuan Xu and Renfei Zhou},
  title={More Asymmetry Yields Faster Matrix Multiplication},
  booktitle={Proceedings of the 2025 Annual ACM-SIAM Symposium on Discrete Algorithms (SODA)},
  year={2025},
  publisher={SIAM},
  doi={10.1137/1.9781611978322.63}
}
\endgroup

\appendix

\section{Greedy augmentation}
\label[appendix]{sec:greedy-augmentation}

This appendix proves \cref{thm:greedy-augmentation}.  The argument is
the classical one \cite{CG05,MYZ06,BA10}.  The exact transformation,
without an additive $\varepsilon$, is stated in
\cite[Lemma~2.1]{BA10}; we include the proof for an arbitrary feasible
fractional solution and claim no novelty.

\begin{pseudocode}{Greedy augmentation}
\label{alg:augmentation}
\textbf{Input:} A nonempty set $S_0$ of open facilities, opening costs $f_i$,
and distances.
\begin{enumerate}
\item Set $S=S_0\cup\{i:f_i=0\}$ and
      $D_j=\min_{i\in S}d(i,j)$.
\item Compute $G_i=\sum_j(D_j-d(i,j))_+$ for every $i\notin S$.
      If $G_i\le f_i$ for all such $i$, return $S$.
\item Choose $i\notin S$ of maximum $G_i/f_i$, breaking ties by a
      fixed facility order.  Add $i$ to $S$, replace each $D_j$ by
      $\min\{D_j,d(i,j)\}$, and repeat step~2.
\end{enumerate}
\end{pseudocode}

Each iteration decreases the total cost, and there are at most $m$
iterations.  Recomputing all gains in every iteration takes $O(m^2n)$
operations in total.

\begin{lemma}[Augmentation]
\label[lemma]{lem:greedy-augmentation}
Let $F_0,C_0$ be the costs of $S_0$.  For every feasible fractional
solution of costs $F^*,C^*$ and every $s\ge1$, the final solution
satisfies
\begin{equation}
 \operatorname{cost}(S)
 \le F_0+\frac{C_0}{s}+\left(1-\frac1s\right)C^*
                         +F^*\log s.
 \label{eq:greedy-augmentation}
\end{equation}
The algorithm does not use this fractional solution or $s$.
\end{lemma}

\begin{proof}
For a current total connection cost $D=\sum_jD_j$, feasibility gives
\begin{equation}
 \sum_i y_i^*G_i
 \ge\sum_{i,j}x_{ij}^*(D_j-d(i,j))_+
 \ge D-C^*.
 \label{eq:augmentation-ratio}
\end{equation}
An open facility has $G_i=0$.  After all facilities of opening cost zero are open,
some unopened facility therefore has ratio $G_i/f_i$ at least
$(D-C^*)/F^*$ whenever $F^*>0$ and $D>C^*$.

Suppose first that $F^*>0$.  Define the increasing concave function
\[
 H(u)=
 \begin{cases}
 u,&u\le F^*,\\
 F^*\bigl(1+\log(u/F^*)\bigr),&u>F^*.
 \end{cases}
\]
Use the potential function given by the current opening cost plus
$C^*+H(D-C^*)$.  If an addition costs $a$ and saves $v$, its excess
$u=D-C^*$ decreases to $u-v$.  When $u>F^*$, the bound on $G_i/f_i$ gives
$a\le F^*v/u$, and concavity gives
\[
                    H(u)-H(u-v)\ge H'(u)v=F^*v/u\ge a.
\]
When $u\le F^*$, the function $H$ is linear on $[u-v,u]$, so its
decrease is $v>a$.  Thus the potential function never increases.
At termination the bound on $G_i/f_i$ forces $D-C^*\le F^*$, where the
potential function equals the total cost.  Opening facilities of opening cost zero preserves
$F_0$ and cannot increase $C_0$, so
\[
                 \operatorname{cost}(S)
                 \le F_0+C^*+H(C_0-C^*).
\]
The tangent to $H$ at $sF^*$ is $u/s+F^*\log s$, which proves
\eqref{eq:greedy-augmentation}.

If $F^*=0$, every facility with a positive assignment variable in the
fractional solution has opening cost zero.  Opening all such facilities reduces the connection cost to
at most $\min\{C_0,C^*\}$, which is at most
$C_0/s+(1-1/s)C^*$.  Later additions only improve total cost.
\end{proof}

\begin{proof}[Proof of \cref{thm:greedy-augmentation}]
Apply \cref{lem:greedy-augmentation} with the fractional solution
$(x,y)$, so $F^*=F$ and $C^*=C$.  By \eqref{eq:scaled-bifactor},
\[
   F_0+\frac{C_0}{s}=\frac{sF_0+C_0}{s}
        \le\gamma_fF+\frac{\gamma_c}{s}\,C .
\]
Substituting in \eqref{eq:greedy-augmentation} gives
$\cost(S)\le(\gamma_f+\log s)F+\bigl(1+(\gamma_c-1)/s\bigr)C$.
\end{proof}

\section{Rational arithmetic and exact sampling}
\label[appendix]{sec:rational-precision}

This appendix collects the routine numerical details: the precision
of Rounding~1, the rational scaling factor, the running time of
Rounding~1, and the exact sampling used by the randomized algorithms.

\subsection{Precision of Rounding~1}

Assume $C>0$, and let $\xi$ be the least positive value among the
initial assignment variables.  Put $\eta=c\xi^2/(2N)$.
Choose an integer $D$ such that every $Dp_i$ and $D\theta_{ij}$ is an
integer; \cref{sec:running-time} gives an explicit
choice of polynomial encoding length.  Set
\begin{equation}
       \frac1\tau=D\left\lceil\frac{8N^2}{D\eta\xi}\right\rceil.
 \label{eq:precision-choices}
\end{equation}
All initial opening variables are multiples of $\tau$, and every opening
variable remains a multiple of $\tau$.  Thus rounding down leaves a
variable unchanged whenever the preceding update leaves it unchanged.

Since $\tau\le\eta\xi/(8N^2)$ and at most $N$ iterations occur,
the total numerical error is at most
\begin{equation}
                  N\cdot\frac{8N\tau C}{\xi}\le\eta C.
 \label{eq:rounding-error-verified}
\end{equation}
The stronger comparison at the first iteration decreases the bound by
$2\eta C$, leaving the claimed decrease of $\eta C$.  This verifies
\eqref{eq:rounding-error-condition}.
The same $\tau$ bounds the error in evaluating $P$ and the decrease in
each variable due to rounding down.
As $0<\xi\le1$, $N\ge1$, and $c\le1$, we have
$0<\tau\le1/16<1/4$.

\paragraph{A rational approximation to $P$.}
The definition of $q_{hi}$ uses a lower bound on $P$, which preserves
the hypothesis involving the radii in the comparison theorem.  The same evaluation
gives a rational upper bound on the contribution of client $j$ for every
choice of $S_j$.
At the current rational $\ybar\in[0,1]$, use an odd partial sum of
\[
                 P(\ybar)=\sum_{k=0}^{\infty}
                              \frac{(-\ybar)^k}{k!(k+2)}.
\]
Choose the least odd degree $r\ge1$ for which
$1/[(r+1)!(r+3)]\le\tau/2$, and call the partial sum
$\widehat P$.  The alternating-series bound gives
\begin{equation}
             0\le P(\ybar)-\widehat P\le\tau/2,
                    \qquad 0<\widehat P\le1/2.
 \label{eq:rational-lower-estimate}
\end{equation}
For positivity, odd partial sums increase from
$1/2-\ybar/3\ge1/6$.
The degree is $O(\log(1/\tau)+1)$.

Use \eqref{eq:rational-coefficients} to define
\[
 \widehat A=\frac{1+3\ybar-2\ybar\widehat P}{1+\ybar},\qquad
 a^+(y)=\widehat A+2\widehat P(y-\ybar)+\tau y.
\]
To verify the direction and size of the error, put
$\varepsilon=P(\ybar)-\widehat P\in[0,\tau/2]$.  For every
$y\in[0,1]$,
\[
 a^+(y)-a(\ybar,y)
   =2\varepsilon\left(\ybar+\frac{\ybar}{1+\ybar}\right)
                        +(\tau-2\varepsilon)y
   \in[0,3\tau/2].
\]
The two nonnegative coefficients sum to $\tau$, while the two
quantities they multiply are at most $3/2$ and one, respectively.
Thus, for a set $S_j$ with sum of assignment variables $y$,
fractional connection cost $V$, and auxiliary variable $b$, we obtain
the upper bound
\[
        \widehat\phi=a^+(y)V+(1-y)b,
                \qquad 0\le\widehat\phi-\phi\le2\tau V,
\]
where $\phi=a(\ybar,y)V+(1-y)b$ is the exact potential.
Every choice of $S_j$ and facility $h$ uses this same evaluation
at the current common parameter $\ybar$.  The algorithm evaluates $P$ only
once per iteration.

\subsection{A rational scaling factor}
\label{sec:scaling-factor-choice}

We construct the scaling factor in \eqref{eq:scaling-factor-conditions} with
one truncated exponential polynomial.  Put $\delta=\eta/16$ and
choose the least odd integer $r\ge3$ such that
\[
              \frac{2(3/2)^{r+1}}{(r+1)!}\le\delta.
\]
Define
\[
 E_r(t)=\sum_{k=0}^{r}\frac{t^k}{k!},\qquad
 g_r(t)=t-1-2E_r(-t),\qquad g(t)=t-1-2e^{-t}.
\]
The function $g$ has its unique zero at $\alpha_*$.  On
$[5/4,3/2]$, the alternating-series bound gives
\begin{equation}
                         g(t)<g_r(t)\le g(t)+\delta.
 \label{eq:scaling-polynomial-bounds}
\end{equation}
The initial polynomial signs are
\[
 g_r(5/4)\le\tfrac14-2E_3(-5/4)=-31/192<0,
             \qquad g_r(3/2)>g(3/2)>0.
\]
For the first inequality, group the terms added after degree three in
positive pairs.  The second uses
$e^{3/2}>1+3/2+(3/2)^2/2+(3/2)^3/6>4$.

Bisect $[L,U]=[5/4,3/2]$ until $U-L\le\delta$.
At a midpoint $t$, replace $L$ by $t$ if $g_r(t)\le0$, and replace
$U$ by $t$ otherwise.  Exact rational comparisons preserve
$g_r(L)\le0\le g_r(U)$.  Thus $g(L)<0$ and $g(U)\ge-\delta$.
Since $g'(t)>1$, the final endpoints satisfy
\[
                 L<\alpha_*\le U+\delta,
                    \qquad \alpha_*-L\le2\delta.
\]
Set
\begin{equation}
                             s=E_r(L-1).
 \label{eq:rational-scaling-factor}
\end{equation}
Since $1/4\le L-1<1/2$, the positive Taylor tail is at most twice
its first term.  The same choice of $r$ therefore gives
\[
                  1<s<e^{L-1},\qquad e^{L-1}-s\le\delta.
\]
Writing $s_*=e^{\alpha_*-1}<2$, the mean value theorem yields
\[
 0<s_*-s\le2(\alpha_*-L)+\delta
                       \le5\delta=5\eta/16<\eta/2.
\]
This proves \eqref{eq:scaling-factor-conditions}.

Both the degree and the number of bisection steps are
$O(\log(1/\eta)+1)$.  Bisection retains only dyadic endpoints;
polynomial evaluations select the next interval and do not become
later arguments.  Thus all operands have polynomial encoding length,
and the construction uses polynomially many rational operations.

\subsection{Running time of Rounding~1}
\label{sec:running-time}

Every iteration opens a previously unopened facility, so there are
at most $N$ iterations.  The remaining issue is the size of the
rational numbers used to update the opening variables.  Every opening
variable is initially a multiple of $\tau$ and remains so; hence its
denominator divides $1/\tau$.  Each retained assignment variable is a fixed
rational multiple of the corresponding opening variable.

The approximation algorithm solves the original rational LP once.  A
polynomial-time LP algorithm returns an optimum of polynomial encoding
length.  Discard facilities with zero opening variable; the remaining
$N\le m$ facilities retain their original opening and assignment
variables.  Each fixed ratio $\theta_{ij}$ is a quotient of two entries
of this solution.  Let $\ell$ be the total input length of the
original instance and its fractional solution; then $\ell$ is polynomial
in the original input length and $m,n,N=O(\ell)$.  For a standalone call
to the rounding algorithm, use the encoding length of its supplied data.  The
same argument applies without the LP computation.

For this analysis, scale the original opening costs and distances by a common
positive denominator, making them integers of magnitude $2^{O(\ell)}$.
This changes neither the algorithm's comparisons nor its guarantee.
In the approximation algorithm, the supplied opening costs are these integers
multiplied by the rational scaling factor $s$ constructed in
\cref{sec:scaling-factor-choice}.
For the integer $D$ used above,
take the product of the
numerators and denominators of the positive opening variables and the
denominators of the assignment variables, with each input number included
once.  Indeed, the denominator of
$\theta_{ij}=p_{ij}/p_i$ divides the denominator of $p_{ij}$ times
the numerator of $p_i$.  Consequently
\begin{equation}
            \log D=O(\ell),\qquad \log(1/\eta)=O(\ell).
 \label{eq:runtime-initial-encoding}
\end{equation}
The integer $1/\tau$ satisfies
\[
             \frac1\tau<\frac{8N^2}{\eta\xi}+D,
                  \qquad \log(1/\tau)=O(\ell).
\]
Thus $\eta$ and $\tau$ have numerator and denominator of length $O(\ell)$.

\subsection{Rational variables and function evaluations}

The opening variables have denominator dividing $1/\tau$; multiplying by
$\theta_{ij}$ introduces at most one factor of $D$.
Hence each assignment variable, each $y_j,V_j$, and $\sum_jV_j$ has
denominator dividing $D/\tau$, while $\sum_jy_jV_j$ has denominator
dividing $(D/\tau)^2$.
Their magnitudes are bounded by $2^{O(\ell)}$, so the common weighted
mean $\ybar$ has numerator and denominator of length $O(\ell)$ whenever
$\sum_jV_j>0$; otherwise $\ybar=0$.
The opening variables are rounded down before the sets $S_j$ are examined,
so the same bounds apply to every set considered by the algorithm.

The odd partial sum defining $\widehat P$ has degree $O(\ell)$.
For an argument $a/d$ with numerator and denominator of length $O(\ell)$, terms
through degree $r$ share a denominator dividing $d^r(r+2)!$.
Hence $\widehat P$, $\widehat A$, and the upper tangent coefficients
$a^+(y)$ have representations of length $O(\ell^2)$.
The scaling factor $s$ is computed in the same way from a polynomial of
degree $O(\ell)$ at rational bisection endpoints of length $O(\ell)$, and also
has representation of length $O(\ell^2)$.  Bisection carries only its endpoints
between iterations; values of the polynomial do not become new
arguments.

\subsection{Computing the coefficients and choosing the sets}

The coefficients $q_{hi}$ use only facilities in $\mathcal U$.
Fix a facility $i\in\mathcal U$.  The formula for $q_{hi}$ changes
only at radii $d(i,h)$ and
$d(i,h)/(1-\widehat P)$.  Between consecutive breakpoints, let $S_0$
be the sum of $z_h$ over facilities $h\in\mathcal U$ at distance at most
$(1-\widehat P)r$ from $i$, let $S_1$ be the sum of $z_h$ at distances
strictly between $(1-\widehat P)r$ and $r$, and let $S_2$ be the sum
of $z_hd(i,h)$ over the same facilities as $S_1$.
These three sums are fixed on the interval.
Put all facilities at distance zero in $S_0$ initially and skip
both of their breakpoints. If this mass is at least one, use the
prescribed rule at radius zero. Otherwise sweep the sorted positive
breakpoints, processing all events at an equal radius together.
At $d(i,h)$ add facility $h$ to the sums $S_1,S_2$. At
$d(i,h)/(1-\widehat P)$ move it from those sums to $S_0$.
Each event takes constant time. Test for equality at every breakpoint,
using continuity. This includes the left endpoint of every plateau
at the target. Between consecutive breakpoints the normalization is
\[
              S_0+\frac{S_1-S_2/r}{\widehat P}=1,
\]
by the formula for $q_{hi}$ in its three ranges. If the \emph{least}
solution lies in the interior of such an interval, the left side
must be increasing there. In particular $S_2>0$, and solving for
$r$ gives
\[
           r=\frac{S_2}{S_1-\widehat P(1-S_0)}.
\]
The denominator is positive since it equals $S_2/r$ at this solution.
The three sums have denominator dividing $1/\tau$ and
numerators of length $O(\ell)$, so every radius and coefficient $q_{hi}$ has
polynomial encoding length.  The updated opening variables are rounded
down to multiples of $\tau$ before being stored or used to compute
the sums for a set $S_j$.

For each client, sort the facilities with positive original assignment
by distance once, breaking ties by facility order.  The client stores
the largest position retained in this order; the algorithm also stores
the set $O$ of open facilities.  A facility can belong to $S_j$ only if
its opening variable is positive, it lies outside $O$, and its position
does not exceed the stored position.  An open facility, or a facility
with zero opening variable, cannot satisfy these conditions later.
Choosing $S_j$ only decreases the stored position.  After rounding down
the opening variables for a facility $h$ under consideration, scan the
remaining facilities in order and maintain the sum of assignment
variables and the fractional connection cost.  Evaluate the upper bound
on the contribution of that client for the set consisting of the first $k$
facilities, varying $k$ from zero to the number of remaining facilities.
Each evaluation requires $O(1)$ rational operations, so the scan uses
$O(N)$ operations per client.

The auxiliary variables $b_j$ are minima of original distances and
$5R_j$.  All upper bounds on the client contributions use the coefficients
from the single function evaluation in that iteration; the assignment
sums and fractional connection costs have the common denominators just
described.  Including the supplied opening costs, the quantity minimized
over the choices of $h$ therefore has representation of length $O(\ell^2)$.
Sorting and searching the breakpoints takes
$O(N\log(N+1))$ rational operations per facility $i$.
To round a tentative opening down, find the largest integer $k$
for which $k\tau$ does not exceed it. Try the binary digits of $k$
from highest to lowest, retaining a digit exactly when feasible.
Doubling until the next power exceeds $1/\tau$ supplies the starting
position. Thus each update takes $O(\ell)$ rational operations
by the bound on $\log(1/\tau)$. The same procedure with strict
comparison and a final increment computes the ceiling in
\eqref{eq:precision-choices}. For each of at most $N$ choices of $h$,
the updates and the client scans together cost $O(N(\ell+n))$.
The scalar evaluation takes $O(\ell)$ operations once per iteration.
Over at most $N$ iterations, rounding uses at most
\[
              O\bigl(N^3\{n+\log(N+1)+\ell\}+N\ell\bigr)
\]
rational operations on polynomial-length operands.  Computing the
scaling factor $s$ uses $O(\ell^2)$ further rational operations.  The initial
orders for the clients, the at most $N+1$ solutions considered in the final
step, and greedy augmentation
also take polynomial time.  Together with the initial LP computation,
this proves polynomial running time in the original input length.

\subsection{Sampling and scalar evaluations in the randomized algorithms}
\label{sec:sampling-details}

A Bernoulli variable with any rational parameter $r\in[0,1]$ uses
at most two fair bits and a constant number of rational arithmetic
operations in expectation.  Compare $r$ with $1/2$ and reveal the first
bit of a uniform binary expansion.  If that half lies entirely below
or above $r$, return the corresponding result.  Otherwise restrict
to the half containing $r$, rescale its parameter to $2r$ or $2r-1$,
and repeat.  Conditional on continuation, the unrevealed bits are still
independent fair bits.  Each stage continues with probability at most
$1/2$, so the procedure terminates almost surely and has the stated
expectation.  Equality with $1/2$ is decided by the next bit immediately.

To choose a current opening location, scan the locations and use
successive rational coins with parameters $z_h$ divided by the total
mass not yet passed.  This samples $z_h/Y$ exactly, using $O(m)$
expected arithmetic operations and fair bits.  The final randomized
choice is sampled in the same way, including a final outcome with
mass $1-Y$.

The lower estimate to $P$ can be evaluated from its alternating series
\[
                  P(\ybar)=\sum_{k\ge0}\frac{(-\ybar)^k}{k!(k+2)}.
\]
An odd partial sum of degree $O(\log(1/\delta_P))$ is a rational
lower bound with error at most $\delta_P$.  Take its maximum with
$1/4$.  Since $P(1)>1/4$ and $P(\ybar)\le1/2$,
\eqref{eq:quadratic-P-precision} holds.  The exact rational $\ybar$ and
its Taylor partial sum have polynomial-size representations.  Scalar
evaluations cost $O(m\log(m+1))$ arithmetic operations over all opening
iterations, which is $O(m^2)$.

\paragraph{Elementary bounds and the augmentation parameter.}
The elementary bounds $8/3<e<11/4$ imply
$1/4<P(\ybar)\le1/2$ and $5/3<\beta<7/4$.
Also $e^{3/2}>4$ from its first four Taylor terms, while
$e^{3/2}<(11/4)(7/4)=77/16$.
For the increasing function $v\mapsto ve^{1+v}$ these inequalities
give
\[
       \frac{41}{100}<t_*<\frac12.
\]
Indeed $(41/100)e^{141/100}<(41/100)(77/16)<2$, whereas
$(1/2)e^{3/2}>2$.
It follows that the rational parameter $t$ of
\eqref{eq:metric-t} can be chosen in $[2/5,1/2]$.
It is computed as follows.  Certified rational bisection on
$u e^{u+1}=2$, initially on $[2/5,1/2]$, locates $t_*$ in a rational
interval $[\ell,u]$ of width at most $1/(12000L)$.
Set $t=\ell-1/(500L)$. This shift gives the lower bound on
$t_*-t$ in \eqref{eq:metric-t}, and the width of the enclosing interval
gives the upper bound by adding $1/(12000L)$ to the shift. At a midpoint $v$, use Taylor bounds to
enclose $v e^{v+1}-2$ in a rational interval of width at most
$1/(10^6L)$.  They require $O(\log(L+1))$ terms on the specified
interval.  If this interval contains zero, the inequality
$(v e^{v+1})'>1$ localizes the root to
$[v-1/(10^6L),v+1/(10^6L)]$, whose width is less than
$1/(12000L)$, and the search stops.
Otherwise its certified sign determines the next bisection step.
Thus no arbitrarily precise sign comparison is required, and
$O(\log^2(L+1))$ rational arithmetic operations suffice.  This is
within the asserted quadratic bound.

\section{The integrality-gap instances}
\label[appendix]{sec:matching-lp-lower-bound}

We prove the lower bound in \cref{thm:main-finite-gap}.  The instances
are the classical ones of Guha and Khuller~\cite{GK98,GK99}; what is
added here is an estimate of their integrality gap that is uniform in
the number of open facilities and quantitative in the number of
facilities.

\subsection{The family and its exact costs}

Fix an integer $k\ge2$ and a rational $t\in(0,2)$.  There are
$m=k^2$ facilities and one client $j_A$ for each $k$-element subset
$A\subseteq[m]$.  Put
\[
               n=\binom mk,\qquad
               f_i=t\binom{m-1}{k-1}=\frac{tn}{k}.
\]
Client $j_A$ has distance one to facilities in $A$ and distance three
to the others.  Distances between distinct facilities or distinct
clients are two.  These distances satisfy the triangle inequality:
a path through a third vertex from a facility to a client has length
at least $2+1$, and such a path between two distinct facilities or
two distinct clients has length at least two.
Denote the instance by $I_{k,t}$.

The fractional solution $y_i=1/k$ and
$x_{iA}=\mathbf1_{\{i\in A\}}/k$ has cost $(1+t)n$.
To see that it is optimal, assign every client the dual value
$\alpha_A=1+t$.  For a fixed facility $i$, precisely
$\binom{m-1}{k-1}$ clients are at distance one.  Each contributes $t$
to its dual constraint; all other clients contribute zero because
$1+t<3$.  Thus
\[
 \sum_A(\alpha_A-d(i,j_A))_+
       =t\binom{m-1}{k-1}=f_i.
\]
The dual objective is $(1+t)n$, equal to the displayed fractional
cost.  Weak duality therefore gives
\begin{equation}
                      \operatorname{LP}(I_{k,t})=(1+t)n.
 \label{eq:lower-exact-lp}
\end{equation}

If exactly $s$ facilities open, precisely $\binom{m-s}{k}$ clients
have no open facility at distance one.  Hence every set of that cardinality
has cost
\begin{equation}
 n\bigl(1+tz+2q_k(s)\bigr),\qquad
 z=\frac{s}{k},\qquad
 q_k(s)=\frac{\binom{k^2-s}{k}}{\binom{k^2}{k}}.
 \label{eq:lower-exact-integral}
\end{equation}
A binomial coefficient is zero when its upper argument is below $k$.
The integral optimum minimizes this expression over all $1\le s\le k^2$.

\subsection{The limiting ratio}\label{sec:lower-constants}

For the remainder of this appendix let \(t\) lie in
\(J=[2/5,1/2]\), an interval containing \(t_*=\alpha_*-1\) in its
interior by the estimates in \cref{sec:augmentation}. We continue
to require rational \(t\) for the instances. First replace the
fraction \(q_k(s)\) of missed clients by \(e^{-z}\) and allow \(z\)
to vary continuously. For \(z\ge0\) define the resulting ratio
\(R_t(z)\), its minimizing argument \(z_t\) and minimum \(R(t)\) by
\[
  R_t(z)=\frac{1+tz+2e^{-z}}{1+t},\qquad
  z_t=\log(2/t),\qquad
  R(t)=1+\frac{t\log(2/t)}{1+t}.
\]
The first expression divides the cost from
\eqref{eq:lower-exact-integral} after the replacement by the LP value.
Its derivative in \(z\) changes sign from negative to positive at
\(z_t\), since the derivative has numerator \(t-2e^{-z}\).
Substitution gives the last formula. The threshold enters through
\[
                 \log(2/t_*)=1+t_*,\qquad R(t_*)=\alpha_* .
\]
The first identity rearranges \eqref{eq:threshold-definition},
and the second follows by substitution.

We need only compare the discrete and continuous costs up to \(z=3\).
Indeed, for \(t\in J\),
\begin{equation}\label{eq:lower-parameter-conditions}
   0<z_t\le\log 5<2,\qquad
   \frac{1+3t}{1+t}-R(t)=\frac{t(2-z_t)}{1+t}>0.
\end{equation}
The logarithmic bounds use \(1<2/t\le5\) and \(e^2>5\) by the positive
series. Subtraction gives the difference on the right, which is positive
by the bound on \(z_t\). Thus opening more than \(3k\) facilities gives
ratio above \(R(t)\) from the opening costs and a distance of at least
one per client alone.

\subsection{A bound for every number of openings}\label{sec:finite-gap-order}

Retaining the exponential factor in the error estimate keeps the
bound uniform without paying for the largest polynomial error
at the endpoint \(z=3\).

\begin{proof}[Lower bound in \cref{thm:main-finite-gap}]
For a facility bound \(m\) of at least \(64\), take
\(k=\lfloor\sqrt m\rfloor\). Thus \(k\) is at least eight and the
instance uses \(k^2\) of the allowed facilities. Fix a positive
opening count \(s\) with \(z=s/k\) at most three. Then
\[
              q_k(s)=\prod_{r=0}^{k-1}
                       \left(1-\frac{s}{k^2-r}\right).
\]
This is the probability that \(k\) draws without replacement miss
all \(s\) open facilities. The index \(r\) counts earlier misses.

Put \(u=z/k\), the fraction of all facilities opened. For each
integer \(r\) from zero through \(k-1\), let \(u_r=s/(k^2-r)\),
the opening fraction after \(r\) misses in sampling without replacement.
These fractions lie between \(u\) and one since \(s\) is at most
\(3k\) and \(k\) is at least eight. Define the relative loss
\(\delta_r=1-e^u(1-u_r)\). This compares a factor of the product
with \(e^{-u}\), and lies in the unit interval by the exponential
tangent bound. Thus
\[
 e^{-z}-q_k(s)
 =e^{-z}\left(1-\prod_{r=0}^{k-1}(1-\delta_r)\right)
 \le e^{-z}\sum_{r=0}^{k-1}\delta_r .
\]
The identity substitutes the relative losses in the product for
\(q_k(s)\), using \(k\) copies of \(e^{-u}\). The inequality is the
union bound for independent events of these probabilities.

We separate the common opening fraction from its increase after misses.
Summing over the same indices gives
\[
 \sum_r (u_r-u)=u\sum_r\frac{r}{k^2-r}
       \le \frac{u}{k(k-1)}\frac{k(k-1)}2
       =\frac{z}{2k}.
\]
The identity subtracts the two fractions. The bound replaces every
denominator by \(k(k-1)\) and sums the first \(k\) nonnegative
integers. The last equality cancels common factors and uses the
definition of \(u\). For a real integration variable \(v\),
\[
 1-e^u(1-u)=\int_0^u v e^v\,dv\le \tfrac12 u^2 e^u .
\]
The integral follows by differentiation at a zero initial value.
The upper bound replaces the exponential by its endpoint value.
Consequently
\[
 e^{-z}-q_k(s)
 \le \frac{(z^2+z)e^{-(1-1/k)z}}{2k}
 \le \frac{57}{98k}.
\]
For the first bound, the common term in the sum of the relative losses
is at most \(ku^2e^u/2\) and the rest is at most \(e^uz/(2k)\).
For the second, put \(a=1-1/k\), the exponential rate in the first
bound. By differentiation the maxima of \(ze^{-az}\) and
\(z^2e^{-az}\) on the nonnegative axis are \(1/(ae)\) and
\(4/(ae)^2\). The first is at most \(3/7\) since \(a\) is at least
\(7/8\) and \(e\) exceeds \(8/3\) by its positive series. The sum of
the two maxima is therefore at most \(3/7+36/49\), giving the stated
constant.

Combining \eqref{eq:lower-exact-lp} and \eqref{eq:lower-exact-integral}
with the estimate on \(q_k(s)\) gives
\begin{equation}\label{eq:lower-finite-ratio}
 G(m)\ge \frac{\OPT(I_{k,t})}{\LP(I_{k,t})}
       \ge R(t)-\frac{57}{49k(1+t)} .
\end{equation}
The first inequality uses the instance size. For the second, the
ratio with any number of openings up to \(3k\) is at least the
continuous minimum minus twice the product error divided by \(1+t\).
Larger counts satisfy the same estimate by
\eqref{eq:lower-parameter-conditions}. Let rational \(t\) approach
\(t_*\) inside \(J\). Continuity of the lower bound and the definition
of the supremum give
\[
 G(m)\ge\alpha_*-\frac{57}{49k\alpha_*}
      >\alpha_*-\frac1{\sqrt m}.
\]
The first inequality substitutes the value at \(t_*\). For the second,
use \(\alpha_*>7/5\) from \cref{sec:augmentation} and
\(\sqrt m/k<(k+1)/k\le9/8\), the latter by the choice of \(k\)
and its lower bound of eight. The product of \(57/49\),
\(5/7\) and \(9/8\) is \(2565/2744\), less than one.
\end{proof}

This calculation also gives the limiting ratio for fixed rational
\(t\in J\). Open \(\lceil k z_t\rceil\) facilities. Then \(z\) tends
to \(z_t\), and the product estimate shows that \(q_k(s)\) tends to
\(e^{-z_t}\). These feasible solutions have cost ratio tending to
\(R(t)\). By \eqref{eq:lower-finite-ratio} the optimal ratio has
the same limit. Consequently finite rational instances approach
\(\alpha_*\) arbitrarily closely, by first choosing \(t\) close to
\(t_*\) and then choosing \(k\) sufficiently large.

\section{Verification of the scalar inequalities}
\label[appendix]{sec:scalar-verification}

\subsection{The parameters}
\label{sec:comparison-parameter-values}

For $0\le \ybar\le1$ and $0\le w\le1-\ybar$, put $y=\ybar+w$ and
$z=P(\ybar)w^2$.  The choices in
\cref{lem:general-scalar-choices} are
\begin{equation}
\begin{gathered}
 \lambda=\frac12-\frac \ybar3,\qquad \nu=\frac32+\frac \ybar3,\qquad
 k(P)=\frac{5P}{20-11P},\qquad k_s=(1-s)k(P),\\
 d_0=\frac{13}{25},\qquad d_1=\frac25,\qquad
 H_0=\frac25-\frac45\ybar^2(1-\ybar)^2,\qquad H_1=\frac4{15}.
\end{gathered}
\label{eq:general-parameter-values}
\end{equation}
For the correction in \cref{lem:general-charging}, take
$\varepsilon(r)=\lambda z$ and $B=\nu z$.
These choices satisfy the four scalar inequalities in
\cref{sec:general-comparison-proof}.  The verification consists of
rational inequalities and one polynomial coefficient calculation;
we give all details in \cref{sec:scalar-verification}.

\subsection{Elementary bounds}
\label{sec:general-scalar-choices}

We now verify Lemma~\ref{lem:general-scalar-choices}.  Throughout this
subsection, $0\le \ybar\le1$, $0\le w\le1-\ybar$, $y=\ybar+w$, and $z=Pw^2$.
The remaining notation $P,A,\mu_0,a,C_s,b_s,L_s,K_s,G$ is as in
\cref{sec:general-comparison-proof}.
Use the explicit values in \eqref{eq:general-parameter-values}.

The parameters $\lambda,\nu$ determine the two terms of the correction
$\varepsilon D+B$.  The parameters $d_s,H_s$ appear in the bounds
for indices in $\mathcal T$ and its complement, while $k$ bounds
$\kappa_s(q)$.  These parameters are used only in the proof of the
comparison inequality.  The rounding algorithm evaluates $P$ once per
iteration, as specified in
\cref{sec:quadratic-rounding}.
For the common correction in the charging lemma, take
$\varepsilon=\lambda z$ and $B=\nu z$.
Then $0\le\varepsilon\le B$.
Since $\ybar(1-\ybar)\le1/4$, we have
\[
 \frac16\le\lambda\le\frac12,\quad \lambda+\nu=2,\qquad
 \frac4{15}<\frac7{20}\le H_0\le\frac25
                                      =d_1<d_0.
\]
Thus the ordering in \eqref{eq:parameter-order} holds.  We prove
\eqref{eq:scalar-inequality-one}, \eqref{eq:scalar-inequality-two}, and
\eqref{eq:scalar-inequality-four} here.  Inequality~\eqref{eq:scalar-inequality-three}
also has a short proof for $s=1$; its proof for $s=0$ appears in the
next subsection.

\paragraph{Bounds for the analytic coefficients.}
The even Taylor bound for the exponential, integrated against $t$, gives
\begin{equation}
 P(\ybar)\le U(\ybar):=\frac12-\frac \ybar3+\frac{\ybar^2}{8}
                           -\frac{\ybar^3}{30}+\frac{\ybar^4}{144}
              \le\frac3{\ybar^2+4\ybar+6}.
 \label{eq:general-rational-upper}
\end{equation}
Indeed, integrate
$e^{-\ybar t}\le1-\ybar t+(\ybar t)^2/2-(\ybar t)^3/6+(\ybar t)^4/24$
for $0\le t\le1$ after multiplying by $t$.
For the second inequality, put $d=\ybar^2+4\ybar+6$ and observe that
\[
 3-dU(\ybar)=\frac{\ybar^2}{720}
       \{60-\ybar^4+24\ybar(1-\ybar)+4\ybar^3(1-\ybar)\}\ge0.
\]

The function $P$ decreases from $P(0)=1/2$, and
$P(1)=1-2/e>1/4$ because $e>1+1+1/2+1/6=8/3$.
Thus
\[
                       \frac14<P(\ybar)\le\frac12.
\]
Directly from the integral definitions, $A\ge1$, $A-1\le \ybar$,
and $\mu_0\ge0$.
The identity $(1+\ybar)A+2\ybar P=1+3\ybar$ gives
\begin{equation}
 A+P=2-\frac{(1-\ybar)(1-P)}{1+\ybar}\le2.
\label{eq:general-coefficient-range}
\end{equation}
Two consequences of the coarse upper bound in
\eqref{eq:general-rational-upper} are
\begin{equation}
 g:=\frac{1-P}{P(1+\ybar)}\ge1+\frac \ybar3,\qquad
                         1-P\ge\frac12+\frac \ybar6.
\label{eq:general-g-bound}
\end{equation}
Indeed, the first is equivalent to $P\le3/(\ybar^2+4\ybar+6)$; for the
second, subtract $3/(\ybar^2+4\ybar+6)$ from $(3-\ybar)/6$.

\paragraph{Bounding $\kappa_s(q)$.}
On $1/4\le P\le1/2$,
\begin{equation}
 \frac{k(P)}P\le\frac{10}{29},\qquad
 k(P)\le\frac5{29}.
\label{eq:general-k-bounds}
\end{equation}
Moreover,
\[
 4k-P(1+k)^2=
                  \frac{4P^2(5-9P)}{(20-11P)^2}>0.
\]
Thus \eqref{eq:kappa-upper-bound} applies and gives
$\kappa_s(q)\le k_s$ for $s=0$ and $s=1$.

\paragraph{The first inequality.}
Since $a-1=A-1+2Pw\le \ybar+w=y$, the identity
\[
                  \mu_0+b_s=C_s(a-1)+sP(a-1-y)
\]
gives
\begin{equation}
             \frac{\mu_0+b_s}{C_s}\le a-1\le y\le1.
\label{eq:common-linear-coefficient}
\end{equation}
Writing $X=1-\ybar$ and $t=1-\ybar/3$, the coefficient identity gives
\[
 a-1=1-P+P(2w-gX)
          \le1-P+Ptw,
\]
where we used $w\le X$ and \eqref{eq:general-g-bound}.
Using \eqref{eq:common-linear-coefficient}, $C_s\le1$, and
$(1-Pr)^{-1}\ge1$, we obtain
\begin{align*}
 L_s(r)-\frac{C_sPr(1-r)}{1-Pr}
 &\ge C_sP\left\{\frac{(1-P)r^2}{1-Pr}-twr+\lambda w^2\right\}\\
 &\ge C_sP\{(1-P)r^2-twr+\lambda w^2\}.
\end{align*}
The quadratic on the right is nonnegative by the
arithmetic--geometric mean inequality, since
\[
 4\lambda(1-P)
 \ge4\left(\frac12-\frac \ybar3\right)
         \left(\frac12+\frac \ybar6\right)
 =t^2+\frac{\ybar(1-\ybar)}3\ge t^2.
\]
This proves \eqref{eq:scalar-inequality-one}, including $r=0$.

\paragraph{A lower bound on $K_s(r)$.}
We next show
\begin{equation}
                        K_s(r)>H_1=\frac4{15}
                  \qquad(0\le r\le1).
\label{eq:positive-constant}
\end{equation}
Put $d=\ybar^2+4\ybar+6<15$ and
\[
 T_0=2\ybar+2w-\frac32w^2+\frac{10}{29},\qquad
 T_1=1+\ybar+w-\frac32w^2.
\]
Both are nonnegative.  Since $K_s$ decreases in $r$ and
$\nu\ge3/2$, the bounds on $P$ and $k/P$ imply
$K_s(r)\ge K_s(1)\ge1-3T_s/d$.
Using $\ybar\le1-w$, we obtain
\begin{align*}
 d-4T_0&\ge7\left(w-\frac37\right)^2+\frac{68}{203}
                                                        >\frac13,\\
 d-4T_1&=\ybar^2+6\left(w-\frac13\right)^2+\frac43
                                                        >\frac13.
\end{align*}
For the first inequality, expand $d-4T_0$ as
$\ybar^2-4\ybar+6w^2-8w+134/29$, which decreases in $\ybar\in[0,1]$,
and substitute $\ybar=1-w$.
It follows that
\[
 K_s(r)\ge\frac14+\frac{3(d-4T_s)}{4d}
                    >\frac14+\frac1{60}=\frac4{15}.
\]
Since $k_s-\kappa_s(q)\ge0$, this also proves
\eqref{eq:scalar-inequality-four} with $t=1$.

\paragraph{The second inequality.}
Both $K_s(r)$ and $G(r)=a(1-r)$ are affine in $r$.
At $r=1$, inequality~\eqref{eq:scalar-inequality-two} follows from $G(1)=0$ and
$K_s(1)>0$.  It remains to check $r=0$.
The bound $g\ge1$ and $w\le1-\ybar$ give
\[
                     a\le2-P+Pw.
\]
For $s=0$, using $\nu\ge3/2$, we obtain
\begin{align*}
 K_0(0)-d_0a
 &\ge-\frac1{25}
      +P\left(\frac{13}{25}-\frac{13}{25}w+\frac32w^2\right)-k(P)\\
 &\ge-\frac1{25}+\frac{47}{100}P-k(P)>0.
\end{align*}
The second inequality follows from
\[
 150w^2-52w+5=150(w-13/75)^2+37/75>0.
\]
For the last, $k$ is convex, so the expression is concave in $P$;
its values at $P=1/4,1/2$ are $139/27600$ and $131/5800$, respectively.

For $s=1$, it suffices to show
\[
                     1-P-\frac25a+\frac32Pw^2>0.
\]
Substitute $A=(1+3\ybar-2\ybar P)/(1+\ybar)$ and regard this expression as affine
in $P\in[0,3/d]$, where $d=\ybar^2+4\ybar+6$.
At $P=0$, it is $(3-\ybar)/[5(1+\ybar)]>0$.
At $P=3/d$, it equals
\[
 \frac{45w^2-24w-2\ybar^2+6}{10d}
 \ge\frac{43(w-10/43)^2+72/43}{10d}>0,
\]
using $\ybar\le1-w$.
Affineness in $P$ and then in $r$ proves
\eqref{eq:scalar-inequality-two} for both values of $s$.

\paragraph{The third inequality for $s=1$.}
Put $C=1-P$, $b=Py$, $\ell=C-\mu_0-b\ge0$, and
$T(r)=(CH_1-b)r+\nu z$.
The needed margin is
\begin{equation}
 S_1=\frac4{15}C-b+\frac25\ell+\frac{17}{10}z>0.
 \label{eq:scalar-margin-s1}
\end{equation}
It is affine in $P\in[0,3/d]$.
At $P=0$, it is at least $4/15$; at $P=3/d$, it equals
\[
 \frac{153w^2-126w-4\ybar^2-46\ybar+60}{30d}
 \ge\frac{149(w-36/149)^2+194/149}{30d}>0,
\]
again using $\ybar\le1-w$.
Since $\nu+d_1\lambda=17/10+\ybar/5\ge17/10$, we have
\[
 T(r)+d_1L_1(r)
 =r\{CH_1-b+d_1\ell+(\nu+d_1\lambda)z\}
                 +(1-r)(\nu+d_1\lambda)z\ge0.
\]
Inequality~\eqref{eq:scalar-inequality-two} and $L_1,G\ge0$ now give
\[
 K_1L_1+TG
       =L_1(K_1-d_1G)+G(T+d_1L_1)\ge0.
\]
This is \eqref{eq:scalar-inequality-three} for $s=1$.

It remains to prove \eqref{eq:scalar-inequality-four} for $t=0$.
For both values of $s$, we use the following positive quantity.  Put
\[
 d=\ybar^2+4\ybar+6,\qquad \omega=\ybar(1-\ybar),\qquad
 M=1-H_0-P(\ybar+7/6).
\]
Since $P\le3/d$ and $d\ge6$,
\begin{align*}
 dM
 &\ge d(1-H_0)-3(\ybar+7/6)
   =\frac1{10}-\frac35\omega+\frac45d\omega^2\\
 &\ge3(\omega-1/10)^2+\frac7{100}>0.
\end{align*}

\paragraph{The fourth inequality for $s=1,t=0$.}
Here $k_1=0$ and $\kappa_1(q)\le0$.
Dropping the nonnegative term $-d_0\kappa_1(q)$ and using $q\le1$
gives
\[
 K_1(q)+d_0\{-\kappa_1(q)\}
 \ge1-P\{1+\ybar+w-\nu w^2\}
 \ge1-P(\ybar+7/6)=H_0+M>H_0.
\]
The second inequality uses
$w-\nu w^2\le1/(4\nu)\le1/6$.

\paragraph{The fourth inequality for $s=t=0$.}
It suffices to prove
\begin{equation}
 1-\frac{12}{25}k
  -P\left[2\ybar+\max_{0\le v\le1-\ybar}(2v-\nu v^2)\right]
                                                    \ge H_0.
\label{eq:remaining-scalar-inequality}
\end{equation}
For $0\le q\le1$,
\[
 \kappa_0(q)\le\frac{P(1-q^2)}{2(1-P)};
\]
after clearing denominators, this follows from
$(1-q)(1+Pq)\ge0$.
Put $\chi=d_0/[2(1-P)]\le13/25$, so
$\nu\chi\le143/150<1$.
We therefore have
\[
 K_0(q)+d_0\{k-\kappa_0(q)\}
                  \ge1-\frac{12}{25}k-Pf(q),
\]
where
\[
 f(q)=2\ybar q+\max_{0\le v\le1-\ybar}(2vq-\nu v^2)+\chi(1-q^2).
\]
The maximum occurs at $v=\min(q/\nu,1-\ybar)$.
On the first branch, $f'(q)=2\ybar+2q(1/\nu-\chi)\ge0$;
on the second, $f'(q)=2(1-\chi q)>0$.
Thus the largest loss occurs at $q=1$, proving the reduction.

To prove \eqref{eq:remaining-scalar-inequality}, put $X=1-\ybar$ and consider
the quadratic
\[
 J(w)=1-\frac{12}{25}k-P(2\ybar+2w-\nu w^2)-H_0,
                    \qquad 0\le w\le X.
\]
Its middle coefficient on $[0,X]$ is
\[
 J_{\rm mid}=1-\frac{12}{25}k-P(1+\ybar)-H_0,
\]
so
\[
 J(Xu)=(1-u)^2J(0)+2u(1-u)J_{\rm mid}+u^2J(X)
                         \qquad(0\le u\le1).
\]
Since $k\le10P/29$ and $24/145<1/6$,
\[
 J_{\rm mid}\ge1-H_0-P(1+\ybar+24/145)>M>0.
\]
Also $J(0)=J_{\rm mid}+PX>0$.  Only the endpoint $J(X)$ remains.

The quantity $J(X)$ decreases in $P$: both $k(P)$ and
$P\{2-\nu(1-\ybar)^2\}$ increase.  We may therefore replace $P$ by
$U(\ybar)$ from \eqref{eq:general-rational-upper}.
Define
\begin{equation}
 \begin{split}
 T(\ybar)={}&\{20-11U(\ybar)\}
 \bigl[1-H_0(\ybar)-U(\ybar)\{2-\nu(1-\ybar)^2\}\bigr]\\
 &-\tfrac{12}{5}U(\ybar).
 \end{split}
 \label{eq:scalar-polynomial}
\end{equation}
This polynomial is $J(X)$ after substituting $P=U(\ybar)$ and multiplying by
$20-11U(\ybar)>0$, with the denominator in $k(U(\ybar))$ canceled.
It has degree eleven.  It remains to show $T>0$ on $[0,1]$.

One Taylor expansion suffices.  Write
\[
                       T(3/4+t)=\sum_{i=0}^{11}c_it^i.
\]
Direct expansion of \eqref{eq:scalar-polynomial} gives
\[
\begin{gathered}
 c_0>\frac1{160},\qquad -\frac38<c_1<0,\qquad c_2>6,\\
 0<c_3<11,\qquad c_4>14,\qquad
                         \sum_{i=5}^{11}|c_i|<3.
\end{gathered}
\]
These bounds are specified entirely by $T$: if
$T(\ybar)=\sum_{j=0}^{11}a_j\ybar^j$, then
$c_i=\sum_{j=i}^{11}\binom ji a_j(3/4)^{j-i}$.
For $|t|\le3/4$, the higher terms satisfy the single bound
\[
 \sum_{i=4}^{11}c_it^i
 \ge t^4\left(c_4-\frac34\sum_{i=5}^{11}|c_i|\right)
 \ge11t^4.
\]
If $0\le t\le1/4$, dropping this nonnegative remainder and the cubic term gives
\[
 T(3/4+t)>
 \frac1{160}-\frac38t+6t^2
       =6(t-1/32)^2+\frac1{2560}>0.
\]
If $-3/4\le t\le0$, then $c_1t\ge0$ and $c_3t\ge11t$, so
\begin{align*}
 T(3/4+t)
 &\ge c_0+t^2(6+11t+11t^2)\\
 &=c_0+t^2\{11(t+1/2)^2+13/4\}>0.
\end{align*}
Thus $T$ is positive throughout $[0,1]$, and hence $J(X)>0$.
All three coefficients in the displayed expansion of $J(Xu)$ are
positive.  This proves \eqref{eq:remaining-scalar-inequality} and hence
\eqref{eq:scalar-inequality-four} for every $s,t\in\{0,1\}$.

\subsection{The third inequality for \texorpdfstring{$s=0$}{s=0}}
\label{sec:third-inequality-s0}

We verify \eqref{eq:scalar-inequality-three} for $s=0$.  Fix $\ybar\in[0,1]$,
put $X=1-\ybar$, and retain the choices of
Section~\ref{sec:general-scalar-choices}.  Write
\[
 \zeta=1-k,\qquad H=H_0,\qquad
 a=A+2Pw,\qquad b=2P(\ybar+w),\qquad z=Pw^2.
\]
For $0\le w\le X$ and $0\le r\le1$, the relevant functions are
\[
 L=(2-a)r+\lambda z,\qquad K=\zeta-br+\nu z,\qquad
 G=a(1-r),\qquad T=(H-b)r+\nu z.
\]
Thus the left side of \eqref{eq:scalar-inequality-three} is a quadratic in $r$:
\begin{equation}
 Q(w,r)=KL+TG=B_0(w)+B_1(w)r+B_2(w)r^2,
 \label{eq:quadratic-in-r}
\end{equation}
where
\begin{align}
 B_0&=z(\nu a+\lambda\zeta)+\lambda\nu z^2,\nonumber\\
 B_1&=(H-b)a+\zeta(2-a)
                  +z\{2\nu(1-a)-\lambda b\},
                  \label{eq:quadratic-coefficients}\\
 B_2&=2b(a-1)-aH.\nonumber
\end{align}
We prove $Q\ge0$ on the whole rectangle.  Its endpoint values are
already nonnegative:
\[
 Q(w,0)=B_0(w)\ge0,\qquad Q(w,1)=K(1)L(1)\ge0.
\]
Here $\zeta=1-k>0$, and the preceding subsection proved $K,L\ge0$.
A split of the $r$ interval reduces the interior to two polynomial
inequalities, verified together below.

\paragraph{Splitting the quadratic.}
We use a split proportional to $w$, so that the left middle
coefficient has a factor $w$.  Choose
\[
 \gamma(\ybar)=(1+\ybar)\left(1+\frac{\ybar^2}{6}\right),\qquad
                         t=w\gamma(\ybar).
\]
Then $0\le t\le X\gamma(\ybar)\le1$, since
\[
                  1-X\gamma(\ybar)=\frac{\ybar^2(5+\ybar^2)}6\ge0.
\]
Put
\[
 M_\ell=B_0+\frac t2B_1,\qquad
 M_r=B_0+\frac{1+t}{2}B_1+tB_2.
\]
We will show $M_\ell\ge0$ and $M_r>0$.
These are the middle coefficients of the quadratic on $[0,t]$ and
$[t,1]$.  To see why they suffice, first note that
\[
                         Q(w,t)=(1-t)M_\ell+tM_r.
\]
For $0\le\theta\le1$, the two interval expansions are
\begin{align*}
 Q(w,t\theta)
   &=(1-\theta)^2Q(w,0)
             +2\theta(1-\theta)M_\ell+\theta^2Q(w,t),\\
 Q(w,t+(1-t)\theta)
   &=(1-\theta)^2Q(w,t)
             +2\theta(1-\theta)M_r+\theta^2Q(w,1).
\end{align*}
All weights are nonnegative.  The identities remain valid when
$t=0$ or $t=1$, so no endpoint case is lost.

\paragraph{One coefficient calculation for both middle terms.}
For this calculation replace $P$ by an independent variable $p$ in
\eqref{eq:quadratic-coefficients}, and write
\[
 A=\frac{1+3\ybar-2\ybar p}{1+\ybar},\qquad k=\frac{5p}{20-11p}.
\]
Use the polynomial upper bound $U(\ybar)$ from
\eqref{eq:general-rational-upper}.  Parameterize
$1/4\le p\le U(\ybar)$ and $0\le w\le X$ by
\[
 p(\ybar,v)=\frac14+\left(U(\ybar)-\frac14\right)v,\qquad
 w=Xu,\qquad 0\le u,v\le1.
\]
Every admissible pair $(P(\ybar),w)$ has this form.
Put $\Omega=(1+\ybar)(20-11p)$ and define
\begin{equation}
 \begin{split}
 F_\ell(\ybar,u,v)
   &=\left.\Omega\frac{M_\ell}{w}
                              \right|_{p=p(\ybar,v),\ w=Xu},\\
 F_r(\ybar,u,v)
   &=\left.\Omega M_r
                              \right|_{p=p(\ybar,v),\ w=Xu}.
 \end{split}
 \label{eq:coefficient-polynomials}
\end{equation}
The factor $w$ in the first line is canceled before the substitution:
$B_0$ is divisible by $w^2$ and $t=w\gamma(\ybar)$.
Thus the definition is valid also at $w=0$.
The factor $\Omega$ clears the variable denominators.
Thus $F_\ell,F_r$ are polynomials with rational coefficients and degrees at most
$(21,3,3)$ and $(21,4,3)$ in $(\ybar,u,v)$.

For completeness, the one-variable coefficient identity is
\begin{equation}
 \sum_{a=0}^d c_a z^a
  =\sum_{i=0}^d
       \left(\sum_{a=0}^i\binom{d-a}{i-a}c_a\right)
                              z^i(1-z)^{d-i}.
 \label{eq:general-homogeneous-coefficients}
\end{equation}
To verify it, insert $1=(z+(1-z))^{d-a}$ into each monomial $z^a$,
apply the binomial theorem, and then sum with coefficients $c_a$.

\paragraph{Reproducing the coefficient calculation.}
Here is an explicit polynomial form of the calculation.  It avoids
division by $w$ and specifies the coefficients using rational
arithmetic alone.  Before substituting $p=p(\ybar,v)$ and $w=(1-\ybar)u$, put
\[
 D=1+\ybar,\qquad E=20-11p,\qquad Z=20-16p,\qquad
 N=1+3\ybar-2\ybar p+2pwD.
\]
Thus $a=N/D$, $\zeta=Z/E$, and $\Omega=DE$.
With the previously defined $b=2p(\ybar+w)$, let
\begin{align*}
 \widetilde B_0={}&pw^2(\nu EN+\lambda DZ)+\lambda\nu p^2w^4DE,\\
 \widetilde B_1={}&(H-b)EN+Z(2D-N)
                 +pw^2\{2\nu E(D-N)-\lambda bDE\},\\
 \widetilde B_2={}&2bE(N-D)-HEN.
\end{align*}
These are exactly $\Omega B_0$, $\Omega B_1$, and $\Omega B_2$.
Consequently the two polynomials are obtained by the substitutions
$p=p(\ybar,v)$ and $w=(1-\ybar)u$ in
\begin{align*}
 F_\ell={}&pw(\nu EN+\lambda DZ)+\lambda\nu p^2w^3DE
                                             +\frac\gamma2\widetilde B_1,\\
 F_r={}&\widetilde B_0+\frac{1+w\gamma}{2}\widetilde B_1+w\gamma \widetilde B_2.
\end{align*}
Every expression on the right is a polynomial; in particular, the
formula for $F_\ell$ is valid at $w=0$.

For either resulting polynomial, write
\[
 F(\ybar,u,v)=\sum_{a=0}^{d}\sum_{i=0}^{q}\sum_{j=0}^{3}
                         c_{aij}\ybar^au^iv^j,
\]
where coefficients outside the actual degree are zero.  The coefficient
of $\ybar^a(1-\ybar)^{d-a}u^i(1-u)^{q-i}v^j(1-v)^{3-j}$ is
\begin{equation}
 h_{aij}=
 \sum_{b=0}^{a}\sum_{k=0}^{i}\sum_{\ell=0}^{j}
 \binom{d-b}{a-b}\binom{q-k}{i-k}\binom{3-\ell}{j-\ell}
                                      c_{bk\ell}.
 \label{eq:explicit-coefficient-conversion}
\end{equation}
This is the displayed one-variable identity applied in each variable.
Expansion of the explicit polynomials and this formula give
\[
\begin{array}{c|c|c|c}
 & (d,q,3)&\min h_{aij}&\text{an index attaining the minimum}\\\hline
 F_\ell&(21,3,3)&406176701/559872000&(21,0,3)\\
 F_r&(21,4,3)&58025243/186624000&(21,0,3)
\end{array}
\]
There are $22\cdot4\cdot4=352$ coefficients in the first line and
$22\cdot5\cdot4=440$ in the second.  The minima exceed $1/2$ and
$1/4$, respectively.  The formulas above specify each coefficient and
every entry of the table, so no additional data or program is needed
to reproduce the calculation.  This coefficient identity proves
positivity throughout the continuous cube: all basis factors are
nonnegative there, and at every point at least one is positive.

For the actual coefficient $p=P(\ybar)$, the factor $\Omega$ is
positive.  The coefficient table therefore gives
$M_\ell/w>0$ after polynomial cancellation and $M_r>0$.
Hence $M_\ell\ge0$, with equality when $w=0$.
The two interval expansions prove $Q(w,r)\ge0$ throughout the
rectangle, establishing \eqref{eq:scalar-inequality-three} for $s=0$.
Together with the preceding subsection, this completes the verification
of Lemma~\ref{lem:general-scalar-choices}.

\section{A flow formulation of the fractional problem}
\label[appendix]{sec:flow-formulation}

The fractional problem has a direct formulation by flow requirements.
The relevant capacities are reused separately for each client.  This is
the capacity model used for minimum-cost multicast with network
coding~\cite{LunEtAl06}.

Construct a directed graph with a root $r$, one vertex for every
facility, and one vertex for every client.  Its arcs are
$r\to i$ for every facility $i$ and $i\to j$ for every facility--client
pair.  Purchasing capacity $u_{ri}$ costs $f_i u_{ri}$, and purchasing
capacity $u_{ij}$ costs $d(i,j)u_{ij}$.  For every client $j$, require
a flow of value one from $r$ to $j$ under the purchased capacities.
Each requirement is tested separately: the flows of different clients
are not added on a shared arc.

\begin{lemma}
\label[lemma]{lem:separate-flow-equivalence}
The minimum capacity-purchasing cost in this graph equals the standard
fractional facility-location optimum.  Feasible solutions can be
converted in either direction in $O(mn)$ time.  For fixed capacities,
all flow requirements can also be tested in $O(mn)$ time.
\end{lemma}
\begin{proof}
Given a feasible fractional solution $(x,y)$, purchase $u_{ri}=y_i$
and $u_{ij}=x_{ij}$.  For the separate test of client $j$, send
$x_{ij}$ units along each path $r,i,j$.  The value is one, the
capacities are respected because $x_{ij}\le y_i$, and the total
purchasing cost is unchanged.

Conversely, the paths from $r$ to a fixed client $j$ have the form
$r,i,j$ and are otherwise arc-disjoint.  The maximum flow value is
therefore exactly
\[
                         \sum_i\min\{u_{ri},u_{ij}\}.
\]
When this sum is at least one, a scan chooses
$0\le x_{ij}\le\min\{u_{ri},u_{ij}\}$ with $\sum_i x_{ij}=1$.
Set $y_i=\min\{1,u_{ri}\}$.  Since each $x_{ij}\le1$, the standard
assignment bounds $x_{ij}\le y_i$ hold.  The resulting fractional
cost is no greater than the purchased-capacity cost.  The scans also
establish the running-time claims.
\end{proof}

Equivalently, the capacity constraints are
\[
 \sum_{i\notin S}u_{ri}+\sum_{i\in S}u_{ij}\ge1
 \qquad(j\in\mathcal C,\ S\subseteq\mathcal F).
\]
For a fixed client, the minimum cut chooses the cheaper of the two
arcs on each facility path.  Thus separation is particularly simple
on this graph.  Optimizing the capacities remains a coupled problem:
the capacity purchased on $r\to i$ can be used in every client's
separate flow test.  A feasible flow computation for fixed capacities
does not perform this capacity optimization.  Requiring a simultaneous
flow from the root to all clients would instead sum the client flows
on $r\to i$ and would describe a different relaxation.

\end{document}